\documentclass[10pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[letterpaper,textwidth=5.85in,textheight=8.65in,centering]{geometry}
\usepackage{microtype}
\UseMicrotypeSet[expansion]{basictext} 
\usepackage{booktabs,tabularx,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[nobysame,alphabetic]{amsrefs}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage[capitalize,noabbrev]{cleveref}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Tc}{\mathcal T}
\hypersetup{pdfauthor={Aleksey Lopez},pdftitle={Sierksma's conjecture in the plane for a large number of parts},
  pdfkeywords={Tverberg partitions, Sierksma's conjecture, discrete geometry}}
\title[Sierksma's conjecture in the plane for a large number of parts]{Sierksma's conjecture in the plane\\ for a large number of parts}
\author[Lopez]{Aleksey Lopez}
\address{University of Michigan, Ann Arbor, MI, United States}
\email{lopezag@umich.edu}
\date{December 28, 2026}
\keywords{Sierksma's conjecture, Tverberg partitions, Birch partitions, simplicial depth}
\subjclass[2020]{Primary 52A35; Secondary 52C10, 05A16}
\begin{document}
\flushbottom
\begin{abstract}
We prove that, for all sufficiently large integers $r$, every configuration $X$ of $3r-2$ points in the plane admits at least $((r-1)!)^2$ unordered partitions into $r$ parts whose convex hulls have a common point. This bound is sharp and settles the planar case of Sierksma's conjecture up to finitely many values of $r$. Our proof uses a weighted version of simplicial depth and a signed Sperner argument to find a coloring for which we can count partitions by inserting a single point.

We also prove a sharp stability result. Let $a(X)$ be the largest integer $m$ for which we can choose three disjoint sets of $m$ points each from $X$ so that all triangles with one vertex in each set have a common point. If $X$ admits at most $1+\varepsilon$ times the minimum number of partitions, then $a(X)\ge r-1-O(\varepsilon^{1/4}\sqrt{r-1})$ for sufficiently small $\varepsilon\ge 0$. For every sequence of positive integers $h=o(\sqrt{r-1})$, the minimum number of additional partitions among configurations with $a(X)=r-1-h$ is asymptotic to $h^2\binom{h+1}{2}((r-2)!)^2$.
\end{abstract}
\setcounter{tocdepth}{1}
\maketitle
\section{Introduction}

Tverberg's theorem \cite{Tve} states that any configuration of $(r-1)(d+1)+1$ points in $\R^d$ admits a partition into $r$ nonempty parts whose convex hulls have a common point. We call such a partition a \emph{Tverberg partition} and refer to its parts as blocks. Given a configuration $X$, let $\Tc_r(X)$ denote the collection of its unordered Tverberg partitions into $r$ parts. If two points happen to coincide, we still distinguish their labels.

How small can this collection be? In 1979, Sierksma proposed the following conjecture, also known as the Dutch cheese problem \cites{Sie,BS}.

\begin{conjecture}[Sierksma]
    Let $r\geq 2$ and $d\geq 1$. Every configuration $X$ of $(r-1)(d+1)+1$ points in $\R^d$ satisfies
    \[
        \lvert\Tc_r(X)\rvert\geq ((r-1)!)^d.
    \]
\end{conjecture}

For $r=2$ the conjectured lower bound is one, so Tverberg's theorem suffices. For $d=1$, order the points on the line and leave the median in a part by itself. Each of the $(r-1)!$ ways of pairing the first $r-1$ points with the last $r-1$ gives a Tverberg partition.

This leaves the nontrivial cases $d\geq 2$ and $r\geq 3$. In this paper we prove the conjecture in the plane for all sufficiently large $r$.

\begin{theorem}\label{thm:main}
    For all sufficiently large integers $r$, every configuration $X$ of $3r-2$ points in $\R^2$ satisfies
    \[
        \lvert\Tc_r(X)\rvert\geq ((r-1)!)^2.
    \]
    This bound is sharp.
\end{theorem}

To our knowledge, this is the first proof of Sierksma's conjecture for infinitely many nontrivial cases. In particular, only finitely many values of $r$ remain to be considered in the plane. Our argument gives no explicit threshold.

Consider two examples attaining the bound. For Sierksma's example \cites{Sie,BS}, place $r-1$ points at each vertex of a triangle and one point $p$ in its interior. In any Tverberg partition, the common point must be $p$. Indeed, for each vertex some block misses that vertex, and the three triangles spanned by $p$ and two of the vertices intersect only at $p$. Thus every block avoiding $p$ needs a point from each vertex. This leaves $p$ in a block by itself. We can match the points at the first vertex to those at each of the other two independently, giving exactly $((r-1)!)^2$ partitions.

In White's construction \cite{White} we can attain the same bound without a singleton in any partition. Place $r-1$ points on each of the positive $x$- and $y$-axes, forming classes $B$ and $C$, respectively. Place $p$ on the negative $x$-axis, $q$ on the negative $y$-axis and $r-2$ more points in the open third quadrant. Let $A$ consist of these last $r-2$ points together with $q$.

Each coordinate is positive on just $r-1$ points and negative on just $r-1$, forcing the common point to be the origin. Each block needs one point of $A\cup\{p\}$ and a partner on the corresponding positive ray for each negative coordinate. This uses all the points and suffices, since the partners balance the coordinates independently.

What do these two examples have in common? In both, after omitting $p$, we can divide the remaining points into three classes of size $r-1$ so that \emph{all} triangles with one vertex in each class have a common interior point. In the second example we can take $(\varepsilon,\varepsilon)$ for sufficiently small $\varepsilon>0$. Indeed, the triangles through $q$ have the origin on their vertical edge and their third vertex strictly to its right, and the other triangles contain the origin in their interiors. Match $A$ to $B$ and $C$ independently and split the triangle $qbc$ into $pb$ and $qc$. This gives each of the $((r-1)!)^2$ partitions once. In arbitrary dimension White's construction realizes every list of block sizes between $1$ and $d+1$ with the prescribed sum. B\'ar\'any and Kalai \cite{BK} ask for further examples attaining the conjectured bound.

How much of this structure persists if we allow slightly more Tverberg partitions?

For a configuration $X$ in the plane, let $a(X)$ denote the largest integer $m$ for which there are three disjoint classes of $m$ labels each and a point common to all $m^3$ triangles with one vertex in each class. Triangles are closed. For distinct points, $a(X)$ is the maximum of Schnider's \emph{enclosing depth} $\operatorname{ED}(X,q)$ over $q$ \cite{Sch}. In general position we may equivalently require a common interior point (\cref{sec:prelim}). For comparison, in Pach's selection theorem \cite{Pach} one starts with disjoint color classes of equal size in general position and finds a positive fraction of each with this common interior point property. Here we choose the classes and ask how close $a(X)$ is to its maximum of $r-1$ for $3r-2$ points.

\begin{theorem}\label{thm:stability}
    There is an absolute constant $c>0$ such that for all sufficiently large $r$, every configuration $X$ of $3r-2$ points in the plane with deficit $h=r-1-a(X)$ satisfies
    \[
        \lvert\Tc_r(X)\rvert\geq ((r-1)!)^2
             \left(1+c\min\left\{1,\frac{h^4}{(r-1)^2}\right\}\right).
    \]
\end{theorem}

In particular, for $0\leq\varepsilon\leq c/2$,
\[
 \lvert\Tc_r(X)\rvert\leq (1+\varepsilon)((r-1)!)^2
 \quad\Longrightarrow\quad
 a(X)\geq r-1-c^{-1/4}\varepsilon^{1/4}\sqrt{r-1}.
\]
If $\varepsilon<c/(r-1)^2$, integrality forces $a(X)=r-1$, so the three classes use all but one point. The omitted point need not be the common point. For sufficiently large $r$, equality in \cref{thm:main} holds precisely when we can choose these classes with a common \emph{interior} point so that no block of any Tverberg partition contains two points of the same class. This holds even for coincident points (\cref{cor:equality}).

How many additional partitions does a deficit of at least $h$ force?

\begin{theorem}\label{thm:sharp}
For every sequence of positive integers $h=o(\sqrt{r-1})$,
\[
      \min_{X:\,a(X)\le r-1-h}
           \left(\frac{|\Tc_r(X)|}{((r-1)!)^2}-1\right)
                 =(1+o(1))\frac{h^2\binom{h+1}{2}}{(r-1)^2}
              \qquad(r\to\infty).
\]
Here $X$ ranges over planar configurations of $3r-2$ points. We may impose equality in the constraint, restrict to general position with interior containment, or both.
\end{theorem}

For instance, at deficit one the minimum excess is asymptotic to $((r-2)!)^2$. For growing $h$, the numerator $h^2\binom{h+1}{2}$ is asymptotic to $h^4/2$. For the inverse bound see \cref{cor:sharp}.

\subsection{Related work.}

Much of the progress on Sierksma's conjecture has come from topological methods. Vu\v{c}i\'c and \v{Z}ivaljevi\'c \cite{VZ} treated odd primes and Hell \cite{HellPP} extended this approach to prime powers. Blagojevi\'c and Blagojevi\'c \cite{BB} obtained lower bounds for affine maps with arbitrary numbers of parts. More recently, Lopez and Sober\'on \cite{LS} proved the affine lower bound $((r-1)!)^d\exp(-O(dr))$. Even in the plane this leaves a possible exponential gap.

One can also fix the common point first. In the plane this leads to partitions into triangles containing a prescribed point, as in Birch's proof \cite{Birch}. Hell studied the number of such partitions and their colored variants \cites{HellBirch,HellColor}. He proved the seven-point case of Sierksma's conjecture \cite{Hell}*{Theorem 6}, for which Sober\'on \cite{Sob} recently gave an elementary geometric proof. Na \cite{Na}*{Theorem 1.2} gave a computer-assisted proof for $(d,r)=(3,3)$, and Correia \cite{Cor}*{Theorem 1} obtained the sharp bound of $36$ partitions for ten points in the plane.

Na \cite{NaPlane}*{Theorems 1.1--1.3} recently proved the planar conjecture for $2\le r\le9$. For $3\le r\le9$ his inequalities also show that equality in general position implies $a(X)=r-1$. The cases $4\le r\le9$ use computer assistance. For \emph{every} $r$, Na obtains the conjectured bound given three classes of size $r-1$ with a common interior point for all triangles using the three colors. The remaining label can be anywhere. In \cref{sec:feasible} we use his polygon construction and count with signs to allow some matchings to fail. Under his common interior point hypothesis in general position, giving the remaining label a fourth color yields exactly $((r-1)!)^2$ Tverberg partitions with distinct colors in every block (\cref{sec:positive}).

\subsection{Outline of the proof.}

Assume general position, as justified in \cref{sec:prelim}. Omit a point $p$ and divide the rest into three color classes of size $r-1$. Call a set \emph{rainbow} if all its points have different colors. As in our examples, there are $((r-1)!)^2$ ways to partition the remaining points into rainbow triangles. We call such a partition a \emph{matching} and its triples \emph{rows}. By the planar colored Tverberg theorem of B\'ar\'any and Larman \cite{BL}, for any such coloring some matching has a point common to all its triangles. We will need more. We call a matching \emph{feasible} if its triangles contain a common point in their interiors and all have a prescribed cyclic order of the colors about this point.

On a sufficiently separated planar stretched grid we can insert $p$ into each matching by the recursion of Bukh, Loh and Nivasch \cite{BLN}*{Lemmas 4.11, 4.14 and Theorem 4.15}. Take the $r-1$ highest points as $A$ and write the rest from left to right as $B,p,C$, with $r-1$ points on either side of $p$. Let $z$ be the highest remaining point. If $z=p$, add it as a singleton. Otherwise split the triple $abc$ containing $z$ into $ap$ and $bc$. In their setting this again gives every partition once.

Can we still put back $p$ reversibly when the points are arbitrary?

Write $E=\lvert\Tc_r(X)\rvert-((r-1)!)^2$. In \cref{sec:consequences} we show that for sufficiently large $r$ we can choose $p$ and the colors so that insertion pairs all but $O(E)$ matchings with all but $O(E)$ Tverberg partitions. Each insertion changes at most two triangles. Giving $p$ its own fourth color, we can even require every block in the resulting partitions to be rainbow.

\emph{How do we find the colors?} Assume there are at most $(1+o(1))((r-1)!)^2$ partitions. Suppose the colors occupy three disjoint short arcs about a point off all pair lines. A rainbow triangle surrounds it if all three successive angles are less than $\pi$. Call a pair making an angle greater than $\pi$ in cyclic order a failure.

Each pair of points of different colors occurs in the same row in a fraction $1/(r-1)$ of the matchings. Thus $o(r)$ failures would make almost every matching feasible. We reach this scale in two stages.
In \cref{sec:angular} we smooth the configuration and choose weights and a point
so that, conditioned on surrounding it, three independent draws use each label equally often. Measuring angles
by mass, we compare the rays to three alternating intervals on a
circle. Any substantial departure from this order spreads the probability
over many triangles. A permanent bound lets us choose them disjointly,
which would give too many partitions. In this way we find a coloring with $O(r\log^3 r)$ failures.

In \cref{sec:location} we move the point and allow recoloring. After accounting for triangles with a repetition, a signed Sperner count detects where the remaining classes balance. The main terms acquire a factor $e^{-\beta C_\Pi}$, where $C_\Pi$ measures failures for a partition $\Pi$. Comparing with actual partitions fixes the limiting sum for small positive $\beta$. Analyticity extends the identity to large $\beta$, where the weights pick out a coloring with only $o(r)$ failures.

\emph{How do we make up for the infeasible matchings?} In \cref{sec:feasible} we walk around the polygon of possible meeting
points of a feasible matching. Along each edge we look away from the
opposite vertex of its triangle. At each corner we turn through the shorter angle.
Whenever we face $p$ we can insert it. Counting turns with signs gives a lower bound on the number of rainbow partitions. We control the error by counting incompatible triples of tests and negatively oriented triangles. Almost every feasible matching yields a reversible insertion. We seek a fixed proportional surplus
of partitions with a repeated color over infeasible matchings. The error must be small relative to the number of infeasible matchings, even if only one is missing.

Where do the repetitions come from? In \cref{sec:expose} we show that after discarding a negligible fraction of the infeasible matchings we can remove a row containing a failed pair so that the other triangles have a common point. We push this point as far as possible toward the line through the pair. If $p$ is our original viewpoint, we can now count partitions in which $p$ belongs to a segment or a triangle.

In the other case we can omit any point $p$ of a class of size $r$. Why is this useful? Fix two points of the same color in one block. Giving $p$ a fourth color preserves this repetition for at least $r-2$ of the $r$ choices. Thus we can average the rainbow count over all omissions and still count almost all partitions with a repetition separately.

In \cref{sec:insert} we try adding $p$ to a block containing a point of its color. Unless we succeed immediately, we set aside the failed pair and obtain an interval of possible meeting points. One endpoint tells us how to complete a successful insertion and the other how to reverse it.

At a crossing there are two possible insertions, but both may fail. The difficulty comes from failed pairs sharing an endpoint. In \cref{sec:motion} we rotate a ray to prescribe how many pairs of each of two types fail. This gives a choice of the enlarged class that prevents concentration at a single label of a smaller class when both types occur often. In \cref{sec:recolor} we use the resulting spread of failures to count repetitions left unused by insertion.

\emph{Why the fourth power?} In \cref{sec:stability} we rank the two ends of each color arc. A deficit $h$ forces at least $h^2$ failures near equality. As we move the viewpoint, failures involving one pair of colors may disappear, but those involving the third color must then make up any shortfall. Counting each new failure against those still present gives the second square. Grouping the ranks into a staircase gives the triangular number in \cref{thm:sharp}. The construction in \cref{sec:example} realizes this count one strip of failures at a time.

\tableofcontents
\section{The counting argument and its ingredients}\label{sec:prelim}

Throughout the proof, $X$ consists of $3r-2$ labeled points in the plane. We say that $X$ is in \emph{general position} if its points are distinct, no three are collinear, no two distinct pair lines are parallel and no three lines spanned by disjoint pairs are concurrent. These conditions hold on a dense open set, since each excluded equality is a proper algebraic condition. 

Fix a family of sets of labels. The condition that their convex hulls have a common point is closed, since along any convergent sequence we may pass to a subsequence on which all the barycentric coefficients converge. There are only finitely many such families. Thus every Tverberg partition of a sufficiently small perturbation of $X$ is also a Tverberg partition of $X$. In particular, neither the partition count nor $a(X)$ can increase under a sufficiently small perturbation.

\emph{A common interior point.} In general position, even if we allow parallel lines, three classes witnessing $a(X)$ already have a common point in the interiors of their rainbow triangles. The assertion is clear for single-label classes. Otherwise let $y$ be a common point of the closed triangles. If $y$ is a chosen label, take another label $a'$ of its class and move the viewpoint slightly in the direction $y-a'$. Indeed, for each triangle $ybc$ the point $y$ is strictly inside $a'bc$, so this direction enters $ybc$. All other containments are strict.

If $y$ is not a chosen label, at most two distinct sides pass through $y$, by our assumptions on collinearity and concurrence. For such a side $ab$ every third label $c$ lies across the line $ab$ from a fixed classmate $a'$ of $a$, since $a'bc$ contains $y$. Thus the triangles with side $ab$ all impose the same open half-plane. A small displacement into the intersection of the at most two open half-planes gives a common interior point. Henceforth we impose all the general position assumptions above until we discuss limits.

\emph{Defining blocks.} We recall the two types of planar Tverberg partitions in general position \cite{HellBirch}*{Lemma 9}, following \cite{SZ}*{Lemma 2.7}. Choose a common point and in each block choose a minimal subset whose convex hull contains it. These subsets have size at most three, since an affine dependence would let us vary the coefficients of a convex combination until one of them vanished. Since there are only $3r-2$ labels, the sum of their deficits from three is at least two. A singleton excludes any further singleton or segment, and in the absence of a singleton at most two segments can meet. Thus the sum is exactly two and every label is used. The common point is unique. We call it the \emph{meeting point}. It is either a point of $X$, which we call a \emph{site}, or the proper crossing of two segments. The singleton or the two segments are the \emph{defining blocks}. We also call the two segments the \emph{supports}. All remaining blocks are triangles containing the meeting point in their interiors. In particular, one can recover the defining blocks from the unordered partition. When counting completions we use the word partition for a Tverberg partition.

The two types of partitions will occur repeatedly in our counts. We write
\[
    T=\lvert\Tc_r(X)\rvert,\qquad S=((r-1)!)^2,\qquad W=((r-2)!)^2=\frac S{(r-1)^2}.
\]
The quantities $S$ and $W$ count rainbow matchings of the labels left after fixing a singleton or two segments, respectively, when the remaining color classes have equal sizes. More precisely, a \emph{rainbow matching} of three classes of size $v$ is an unordered partition into triples with one label of each color. Indexing by the first class gives $(v!)^2$ matchings. We often call the triples of a matching its rows.

We write $a\ll b$ or $b\gg a$ if $|a|\le Cb$ for some absolute constant $C$. We write $a\asymp b$ if $a\ll b$ and $b\ll a$. Subscripts indicate dependence on other parameters. Along a fixed subsequence implicit constants may also depend on previously fixed positive margins. We use $o$ along sequences with $r\to\infty$. All logarithms are natural. A label, a coloring or a segment chosen along such a sequence may vary with the configuration.

\subsection{Cyclic order and half-planes.}

Fix three disjoint classes $A,B,C$ in that cyclic order. For a pair $uv$ on $AB,BC$ or $CA$, in the indicated order, put
\[
    \ell_{uv}(y)=\det(u-y,v-y)=\det(u,v)+\det(v-u,y).
\]
The test passes, ties or fails according as $y$ lies to the left of the directed line $uv$, on it or to its right, that is, as $\ell_{uv}(y)$ is positive, zero or negative. We call each of the three arrays of tests a \emph{board}, with rows and columns indexed by the two classes. A pair written in reverse order still denotes the same test in cyclic order. Reflecting the plane and reversing the cyclic order together preserve all signs. A rainbow triangle $abc$ with $a\in A$, $b\in B$, $c\in C$ passes at $y$ if all three tests pass there. Equivalently it is positively oriented and strictly contains $y$, by barycentric coordinates. We also say that a triangle \emph{covers} $y$ if $y$ lies in its interior. A matching is \emph{feasible} if its tests pass simultaneously at some point, which may depend on the matching.

The cost $D(y)$ counts nonpositive tests, including ties. In referring to a triangle by its colors we use, for instance, $ABB$ for a triple with one label in $A$ and two in $B$. The degree of a label on a board is the number of nonpositive tests incident to it on that board. A strict degree counts only failures. A \emph{generic viewpoint} avoids all pair lines of the labels under consideration. When a reference point $q$ is fixed, a pair failing there is called \emph{initial}, and a label incident to no initial pair is \emph{clean}. At other points we specify where cleanliness is tested, counting ties as well.

\subsection{Three steps in the proof.}\label{sec:plan}

A \emph{balanced omission} consists of a label $p$ and a coloring of $X\setminus\{p\}$ into three classes of size $r-1$. Use a generic reference point $q$ for these labels. When $q=p$ we call this a \emph{balanced site}. A \emph{full coloring} assigns all labels to $A,B,C$ with sizes $r,r-1,r-1$, with a generic reference $q$. In this case we may omit any $p\in A$ to get a balanced omission.

\emph{Find the colors.} We call a coloring \emph{sparse} along a sequence if $D(q)=o(r)$. Each interclass pair in a balanced omission occurs in a fraction $1/(r-1)$ of its matchings. Thus almost every matching passes at a sparse reference. The first step, proved in \cref{sec:angular,sec:location}, is the only one requiring an upper bound on $T$.

\begin{theorem}\label{thm:location}
On any sequence in general position with $r\to\infty$ and $T\le(1+o(1))S$, a subsequence admits a sparse balanced site or a sparse full coloring.
\end{theorem}

\emph{Insert the omitted point.} For a balanced omission let $H_p$ count infeasible matchings and give $p$ its own fourth color. Write $R_p$ for the number of partitions in which some block repeats a color, including possibly the block of $p$. Both counts are independent of the viewpoint. In \cref{sec:feasible} we first insert $p$ reversibly in almost all feasible matchings, changing at most two rows. A signed count then gives the following bound for rainbow partitions.

\begin{proposition}\label[proposition]{prop:feasible}
For a balanced omission with $s=o(r)$ failures at $q$,
\[
    T-R_p\ge S-(1+O((s+1)/r))H_p .
\]
The implied constant is uniform in the omission, coloring and reference.
\end{proposition}

\emph{Count the remaining partitions.} At a balanced site write $(R,H)=(R_p,H_p)$. In a full coloring put
$(R,H)=(N,\bar H)$, where $N$ counts partitions with some block repeating a
color in the full coloring and $\bar H$ is the mean of $H_p$ over $p\in A$. Write
$s=D(q)$, using all labels in the full case.
In either sparse case, \cref{prop:feasible} gives
\begin{equation}\label{eq:full}
 T-S\ge R-H-O\big((s+1)(R+H)/r\big).
\end{equation}
Indeed in the full case average over omissions. Fix two like-colored
labels in one block of each partition counted by $N$. They still agree
after giving $p$ its own color unless $p$ is one of the two, so the
mean of $R_p$ is at least $(1-2/r)N$.

It remains to find a proportional surplus of repetitions. We do this at a balanced site in \cref{sec:balanced} and in the full case in \cref{sec:insert,sec:motion,sec:recolor}. Both arguments start from the same construction in \cref{sec:highest,sec:partners}.

\begin{theorem}\label{thm:recovery}
Suppose a sequence in general position with $r\to\infty$ admits a sparse balanced site or a sparse full coloring. On a subsequence there is such a coloring with
\[
                            R\ge(1+\eta)H
\]
for some fixed $\eta>0$. We may use any sparse balanced site available on a subsequence. Otherwise it suffices to move at most one label out of the enlarged class of any given sparse full coloring.
\end{theorem}

\begin{proof}[Deduction of \cref{thm:main}]
Consider any sequence in general position with $r\to\infty$ and $T\le(1+o(1))S$.
Pass to the subsequence and use the colors given by
\cref{thm:location,thm:recovery}. By \eqref{eq:full},
\begin{equation}\label{eq:surplus}
        T-S\ge(1-o(1))(R-H)\ge c_\eta(R+H)
\end{equation}
for all sufficiently large $r$ along this subsequence. Indeed, $R-H\geq \eta(R+H)/(2+\eta)$, so we may take $c_\eta=\eta/(4+2\eta)$. In particular $T\geq S$, which rules out a sequence of counterexamples in general position.
Perturbation gives the bound for arbitrary configurations and the
examples in the introduction give equality.
\end{proof}

This completes the reduction. The last ingredient in the proof of \cref{thm:main} will be established in \cref{sec:recolor}.
In \cref{sec:stability} we will use the remaining repetitions to
measure how close the rainbow triangles are to having a common point.

\subsection{Angular order.}

By \emph{arc order} we mean that the rays from the viewpoint to the three classes lie in disjoint arcs of length less than $\pi$, in the given counterclockwise order. By the arc of a class we mean the shortest closed arc containing its rays. The corresponding sector consists of the rays in this arc. For the use of angular intervals at an enclosing point see also G\"artner, Rasiti and Schnider \cite{GRS}*{Lemmas 1--3}. We need the following observations even when some tests fail.

\begin{itemize}
\item \emph{Short arcs and signs.} If the cost is less than every class size, each class has a representative incident only to passing tests. The three representative rays occur in cyclic order with all successive gaps below $\pi$. Every $A$ ray lies strictly between the antipodes of the $B,C$ representatives on the corresponding short arc, and cyclically. The three arcs are disjoint, giving arc order. Under arc order alone, the three cyclic gaps of a rainbow triple sum to $2\pi$, so at most one test can be nonpositive. At a tie the two rays are opposite. A passing $AB$ segment spans a short sector missing the $C$ arc. Thus no ray can meet passing segments on all three boards. In a class arc it misses the opposite board, and in a gap it can meet only the board joining the adjacent classes.
\item \emph{Two-color triangles.} Whenever such a triangle covers the viewpoint, the tests of the single label against the two others have opposite strict signs, since the line through the viewpoint and the single label separates them. Thus the failed pair is recoverable even without arc order. Under arc order the converse holds too. Opposite signs put the antipode of the single ray strictly between the repeated rays on their short arc.
\item \emph{Nesting.} Under arc order the angle on $AB$ increases if the $A$ ray moves earlier or the $B$ ray later. Thus the failed cells on a board form a nested array, as do the nonpositive cells. At a tie $ab$, failing partners of $b$ precede $a$ and failing partners of $a$ follow $b$. Their Cartesian product consists of strict failures avoiding $a,b$.
\item \emph{Persistence along a segment.} Suppose there is arc order at a generic $q$. Let $t$ be the smallest class size and let $s<t$ bound either $D(q)$ or twice the largest board degree at $q$. Arc order persists along any segment from $q$ on which the arrival degrees are below $t-s$. Indeed, by affineness each nonpositive test en route is nonpositive at an endpoint, so degrees stay below $t$, excluding sites. While the classes remain cyclically separated, the first ray of each class has a passing partner in the next. In particular the length of each class arc plus the gap to the next arc is less than $\pi$. This sum cannot reach $\pi$ at a first contact, since then no test from the first ray of the class to the next class would pass.

It remains to rule out contact between consecutive classes. If $a,b$ on consecutive arcs meet on the same ray, $ab$ passed just before contact and hence at $q$ by affineness. At least $t-s$ labels $c$ pass against both $a,b$ at $q$, so all these triangles $abc$ are positive. At contact the same one of $bc,ca$ fails for all these $c$, according to which of $a,b$ is nearer. These failures persist to arrival by affineness, a contradiction. This also applies after deletion with the reduced minimum size.
\item \emph{Uniform list.} Join two labels on a board when their test is nonpositive. With at most $2(r-1)$ labels per side and cost at most $L(r-1)$, a vertex of degree at least $j>0$ has at least $j/2$ neighbors of degree at most $2L(r-1)/j$ by summing degrees on the other side. Viewed from a fixed neighbor, potential nonpositive partners are cut out by a closed semicircle. We use a simple observation about this circle. The union of closed semicircles containing at most $m$ partners has at most $3m$ labels. Fix one such semicircle and count at most the first or last $m$ positions in its complement. If the viewpoint is the neighbor itself, its degree is its entire opposite side, which in this application is already at most the cutoff. Each neighbor therefore serves at most $6L(r-1)/j$ candidates over all admissible viewpoints. Incidence counting gives $O(L(r-1)^2/j^2)$ candidates in total.
\end{itemize}

The last estimate holds even when the viewpoint is chosen after specifying the label. We refer to it as the degree list bound.

\subsection{Exchanging one label.}\label{sec:swap}

Fix a color in a rainbow matching. Erasing it leaves slots indexed by the pairs of the other two colors. When the omitted label has this color we may give it a slot of its own. One transposition, possibly the identity, puts any label of the erased color into a prescribed slot. Conversely, if the label already occupies that slot, we may exchange it with any slot. The result and the original slot-label pair recover the exchange by locating the label.

We first use this observation to count matchings avoiding forbidden pairs. Later the same transposition will let us keep a witness intact in \cref{sec:highest} and control the occupants of particular slots in \cref{sec:partners}. For a related approach via negative dependency see Lu and Sz\'ekely \cite{LuSz}*{Theorem 1} for random injections and Kam\v{c}ev, Sudakov and Volec \cite{KSV}*{Theorem 2.2} for products of injections.

\begin{lemma}\label[lemma]{lem:switch}
Suppose three classes of size $v$ have $F$ forbidden interclass pairs, with degree at most $\Delta$ on each board. If $v-4\Delta>1$, at least a proportion
\[
                    \left(1-\frac{1}{v-4\Delta}\right)^F
\]
of rainbow matchings avoid all the pairs.
\end{lemma}
\begin{proof}
Impose the prohibitions one at a time. For a matching lost when we forbid $ab$, exchange $b$ in its row $abc$ with $y$ in another row $xyz$, naming the colors correspondingly. Only $ay,yc,xb,bz$ can violate a previous prohibition, each excluding at most $\Delta$ choices. In the resulting matching, locate the rows of $a$ and $b$ and exchange their representatives of the color of $b$ to recover the original matching. Each lost matching thus gives at least $v-1-4\Delta$ distinct survivors, with disjoint images. Multiply the surviving fractions.
\end{proof}

\section{Finding the first coloring}\label{sec:angular}

\begin{proposition}\label[proposition]{prop:angular}
For all sufficiently large $r$, if $T\le 2S$, there is a generic viewpoint
$z_0$ and a coloring of all labels in arc order about $z_0$ such that
the three classes have size $r-1+O(\log^3 r)$ each and the number of
failures is $O(r\log^3 r)$.
\end{proposition}

How can the number of Tverberg partitions give information about the
angular order of the points? Suppose we have found a point surrounded
by many triangles. We would like to partition almost all the labels
into such triangles in many ways. One difficulty is that a few labels
might belong to very few of the triangles.

We first smooth the configuration and choose a point and a probability
distribution on the labels so that, conditioned on three independent
draws surrounding the point, the label in each draw is uniform.
We obtain a lower bound on the probability of surrounding the point
in terms of the number of failures in a suitable coloring. A gain
in this probability gives a better upper bound on the weight of any
one partition. We use a permanent estimate to turn this into a lower
bound on the number of partitions.

\subsection{Balancing angles and labels.}

Let $X=\{x_1,\ldots,x_n\}$, where $n=3r-2$. Fix $\sigma>0$.
Given a probability vector $\mathbf q=(q_1,\ldots,q_n)$, choose
label $i$ with probability $q_i$ and add to $x_i$ an independent
centered Gaussian vector with covariance matrix $\sigma^2 I_2$.
We call the resulting point a draw. For $y\in\R^2$ let $P_i$ be the
probability that three independent draws strictly surround $y$ when
we prescribe the first label to be $i$. This makes sense even for
$q_i=0$. The probabilities $P_i$ are positive and continuous in $y,\mathbf q$
by full support and the fact that the boundary events have probability
zero. Put
\[
             \mathbf R=(R_1,\ldots,R_n),\qquad R_i=\frac{1/P_i}{\sum_j1/P_j}.
\]

Let $\Theta$ be the angle of the ray from $y$ to a draw. We would
like to measure a turn by the mass swept out by the ray, while keeping
opposite rays opposite. For this we use the distribution on the circle
of \emph{lines} through $y$. To choose the origin continuously, let
$B_\theta$ be the representative of $\Theta\bmod\pi$ in
$(\theta-\pi,\theta]$ and put
\[
      u(\theta)=\pi/2+\mathbb E B_\theta,\qquad
      \xi=\mathbb E e^{\mathrm i u(\Theta)}.
\]
As $\theta$ increases by less than $\pi$, the representatives of the
lines swept out increase by $\pi$, and the others are unchanged.
Thus $u$ increases by $\pi$ times the mass swept out,
$u(\theta+\pi)=u(\theta)+\pi$, and $u(\Theta)$ is uniform modulo $\pi$.
The construction is continuous in $y,\mathbf q$ and commutes with rotations.
Up to rotation, $\xi$ is the normalized population analogue of the vector in
Blumen's bivariate sign test \cite{Blu}, as given in \cite{SAA}*{(2)}.

For large $|y|$, the vector $\xi$ points inward uniformly in $\mathbf q$.
Indeed, rotate so that $-y$ points to the right. Then $B_{\pi/2}$
is bounded and tends to zero in probability, so
$u(\pm\pi/2)\to\pm\pi/2$. Since the probability of the right
half-plane tends to one and $u(\Theta)$ is uniform modulo $\pi$,
we have $\xi\to\frac1\pi\int_{-\pi/2}^{\pi/2}e^{\mathrm i t}\,dt=2/\pi$.

On the product of a sufficiently large closed disk centered at the
origin and the probability simplex, apply Brouwer's fixed point theorem \cite{Mat}*{Section 2.1} to
\[
                   (y,\mathbf q)\longmapsto (\Pi(y+\xi),\mathbf R),
\]
where $\Pi$ is nearest-point projection to the disk. At a fixed point,
$y$ is in the interior by the inward direction. Thus $\xi=0$ and
$q_iP_i$ is independent of $i$. Write $E$ for the event that three
independent draws strictly surround $y$ and put
\[
        \Pr(E)=\tfrac29(1+\delta),\qquad
        \text{so that}\qquad q_iP_i=\frac{\Pr(E)}n.
\]
Consequently, conditioned on $E$, the label in each of the three
draws is uniform. For related marginal constraints in tensor scaling
see \cite{Fri}.

\subsection{Completing a prescribed ray.}

We want to relate the gain over the asymptotic Boros--F\"uredi
constant $2/9$ \cite{BF} to the angular order. For a set of
$n$ points, Fox et al.\ \cite{FGLNP}*{Proposition 2.1} find a point
from which every ray meets at least $n^2/9$ segments. At a generic
viewpoint, shooting a ray opposite a prescribed vertex counts the
pairs completing it to a surrounding triangle. Here we need the
ray-shooting bound at the same point at which we balanced the labels.

Use the rank $x=3u/\pi$ modulo six. Write $w(x)/3$ for its
probability density. Then $w(x+3)=1-w(x)$ and
$0<w<1$. Indeed, if $f$ is the smooth positive density of $\Theta$,
then
\[
 u'(\theta)=\pi\big(f(\theta)+f(\theta+\pi)\big),\qquad
 w(3u(\theta)/\pi)=\frac{f(\theta)}{f(\theta)+f(\theta+\pi)}.
\]
In these coordinates $\xi=0$ becomes
\begin{equation}\label{eq:first-harmonic}
              \int_0^3 (2w(x)-1)e^{\mathrm i\pi x/3}\,dx=0 .
\end{equation}

\begin{lemma}\label[lemma]{lem:direction}
For any fixed point other than $y$, the probability that it and two
independent draws form a triangle surrounding $y$ is at least $2/9$.
Moreover, we can color three consecutive arcs of rank length two
by $A,B,C$ in counterclockwise order so that the probability that
two independent draws have different colors and fail their test at
$y$ is $O(\delta)$.
\end{lemma}

\begin{proof}
Prescribe a ray of rank $t$. Starting at $t$, fold the second
half-turn onto the first by taking antipodes. For the three rays to
surround $y$, the other two must lie in different halves, with the
ray from the second half coming first in folded order. Indeed, this
says precisely that all three successive angular gaps are less than
$\pi$. Allowing either order of the draws, the completion probability
is $\tfrac29 J(t)$, where
\begin{align*}
 J(t)&=\int_{0<s<x<3}(1-w(t+s))w(t+x)\,ds\,dx\\
     &=\int_0^3 xw(t+x)\,dx-\tfrac12 A(t)^2,\qquad
                        A(t)=\int_0^3 w(t+x)\,dx .
\end{align*}
Since $A'(t)=1-2w(t)$, differentiation gives
\[
 J'(t)=3w(t+3)-A(t)-A(t)A'(t)=(3-2A(t))(1-w(t)).
\]
Take a minimizing ray as origin. This preserves \eqref{eq:first-harmonic},
since the integrand has period three and changing the origin only
rotates the integral. Since $w(0)<1$, we have $A(0)=3/2$.

\emph{The comparison order.} Let $g(x)=\mathbf1_{\cos(\pi x)>0}$,
the indicator of three alternating unit intervals around the circle.
Then $\int_0^3 g=3/2$ and $g$ satisfies \eqref{eq:first-harmonic}
by threefold symmetry. Replacing $w$ by $g$ gives $J(0)=1$, since
only $1/2<s<3/2<x<5/2$ contributes.

Thus $J(0)-1=\int_0^3 x(w-g)\,dx$. We may subtract a constant and
a first harmonic from $x$ without changing this integral. Choose
them so that the resulting coefficient vanishes at the three points
where $g$ changes value. This gives
\[
               K(x)=x-\tfrac32+\tfrac2{\sqrt3}\cos(\pi x/3).
\]
It is strictly concave on $[0,3/2]$, with zeros at $1/2,3/2$,
and antisymmetric about $3/2$. Thus all three zeros are simple
and $g=\mathbf1_{K<0}$ almost everywhere. See \cref{fig:comparison}.
Consequently
\begin{equation}\label{eq:rearrange}
 J(0)-1=\int_0^3 |K|\,|w-g|\,dx
     \gg\int_0^3 \operatorname{dist}(x,\tfrac12+\mathbb Z)|w-g|\,dx.
\end{equation}

This is the threshold comparison used in the bathtub principle
\cite{LL}*{Theorem 1.14}. Here we retain the distance to the threshold
to estimate the number of failures.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
 \begin{scope}[scale=.9]
 \foreach \a in {0,120,240} {
   \fill[black!12] (0,0)--(\a-30:1.62) arc (\a-30:\a+30:1.62)--cycle;
   \draw[very thick] (\a-30:1.62) arc (\a-30:\a+30:1.62);
   \draw[thin,gray] (\a-30:1.61)--(\a+150:1.61);
 }
 \draw[thin,gray] (0,0) circle (1.62);
 \foreach \a/\r in {0/0,120/2,240/4}
      \node at (\a:1.95) {$\r$};
 \draw[-{Stealth}] (0,0)--(1.62,0);
 \draw (0:1.62)--(120:1.62)--(240:1.62)--cycle;
 \fill (0,0) circle (1.6pt);
 \end{scope}
 \begin{scope}[shift={(2.9,0)},x=2.3cm,y=3.25cm]
  \foreach \a/\b in {0/.5,1.5/2.5}
    \fill[black!12] (\a,-.38) rectangle (\b,.38);
  \draw[gray] (0,0)--(3,0);
  \foreach \a/\b in {0/0,.5/{\frac12},1.5/{\frac32},2.5/{\frac52},3/3}
   {\draw[thin,gray] (\a,-.38)--(\a,.38);
    \node[below] at (\a,-.38) {$\b$};}
  \draw[thick] plot[domain=0:3,samples=121,smooth] (\x,{\x-1.5+2*cos(60*\x)/sqrt(3)});
  \node at (2.78,.27) {$K$};
  \foreach \a in {.5,1.5,2.5} \fill (\a,0) circle (1.2pt);
 \end{scope}
\end{tikzpicture}
\caption{The arcs centered at ranks $0,2,4$ give the comparison order.
On $[0,3]$ the intervals where $g=1$ coincide with those where $K<0$.}
\label{fig:comparison}
\end{figure}

\emph{Choosing the colors.} This proves the bound for every prescribed
ray. Averaging $J$ over the first draw gives $1+\delta$, so
$0\le J(0)-1\le\delta$. Add $1/2$ to all ranks so the three intervals
where $g=1$ become $(0,1),(2,3),(4,5)$. Each pair of antipodal ranks
has one member in these intervals, up to endpoints. Since the two
densities sum to one, the last integral in \eqref{eq:rearrange} is the
mass outside the three intervals weighted by distance to the nearest
endpoint.

Let $S_0,\ldots,S_5$ be the six successive unit sectors starting at
$-1/2$ in the shifted coordinates. Color $S_0,S_1$ by $A$, $S_2,S_3$ by $B$ and $S_4,S_5$ by $C$.
Each color occupies an arc shorter than a half-turn. Compare the
equal sectors in Bukh's argument \cite{Bukh}*{Figure 1}, using the
equipartition of Buck and Buck \cite{Buck} and Ceder \cite{Ced}.
Here each pair of opposite sectors has prescribed total mass.

For example, a failure on $AB$ has ranks $s,3+z$ with
$-1/2\le s<z\le1/2$. Assign the pair to the ray with the larger
absolute offset, breaking ties arbitrarily. If this is the first
ray then $s<0$, and if it is the second then $z>0$. In either case
the chosen ray is outside the three intervals. If its distance to
the nearest endpoint is $a$, the other offset lies in $[-a,a]$,
an interval of mass at most $2a$ since $w\le1$. The same argument
applies after cyclically permuting the colors. Integrating over
the chosen ray proves the claim by \eqref{eq:rearrange}.
\end{proof}

Averaging the first assertion of \cref{lem:direction} over a draw with
label $i$ gives $P_i\ge2/9$, so $q_i\asymp1/n$. A surrounding
triangle cannot be monochromatic, and a surrounding triangle with
two colors contains a failed pair by \cref{sec:prelim}. Since
$\Pr(E)\ge2/9$, the conditional probability of a repeated color
given $E$ is $O(\delta)$.

\subsection{Returning to the labels.}

Keep $X$ fixed and let $\sigma\downarrow0$. Since the three draws
stay in a fixed disk with probability tending to one, the lower bound
on $\Pr(E)$ keeps $y$ bounded. Pass to a subsequence along which
$y$, the six boundary directions, $\mathbf q,\delta$, the expected color
counts given $E$ and the law of the ordered labels given $E$ converge.
Write $y_0$ for the limiting point and $\mu$ for the limiting law.
We continue to write $\mathbf q,\delta$ for the limits. Each marginal of
$\mu$ is uniform. The convex hull of each tuple in its support
contains $y_0$, since otherwise the probability of $E$ for that
tuple would tend to zero.

\emph{Choosing the defining blocks.} Subdivide $\operatorname{conv}X$
by the segments joining pairs of labels. Take a vertex $x$ in the
closure of the relatively open face containing $y_0$, allowing faces
of any dimension. The convex hull of any subset of $X$ is a union of
faces, so every such hull containing $y_0$ contains $x$. Remove the
defining blocks at $x$, either a singleton or two crossing segments,
leaving a set $V$ of $3t$ labels, where $t=r-1$ or $r-2$, respectively.

No segment joining two labels of $V$ contains $x$. Thus any convex
hull of labels of $V$ containing $x$ contains it in its interior.
This interior meets the face of $y_0$ and hence contains the entire
face, since the boundary of the hull is also a union of faces.
Consequently these hulls contain $x$ if and only if they contain
$y_0$, strictly in either case. By finiteness we can take a generic
$z_0$ sufficiently near $y_0$ preserving all these containments and
noncontainments, as well as all pair signs strict at $y_0$.

Every closed half-plane through $x$ contains at least one entry of
every tuple in the support of $\mu$. By uniformity of the marginals
it therefore contains at least $\lceil n/3\rceil=r$ labels.
For a line through $x$ avoiding all other labels, each closed side
loses one label at a site or two at a crossing. Thus at least $t$
labels of $V$ remain on each side. The same depth bound holds at
$z_0$. Otherwise more than $2t$ labels of $V$ would have a convex
hull missing $z_0$ and hence $x$. Strict separation would put all
of them on one side of such a line through $x$.

\emph{Coloring all the labels.} At most six labels lie on the three
limiting lines through $y_0$. Every other label stays in its sector
with probability tending to one, even conditional on $E$. Each pair of
opposite sectors has total probability $1/3$, whereas the exceptional
labels have total probability $O(1/n)$. Thus the three limiting lines
are distinct for large $n$, since a shrinking pair of opposite sectors
could receive limiting mass only from labels on their common line.
Translate the lines to $z_0$ and rotate slightly to avoid all labels,
preserving the assignments of the nonexceptional labels. These sectors
give the required arc order.

For each color $D$ the limiting expected number of occurrences given
$E$ is $3|D|/n+O(1/n)$ by uniformity of the marginals. In a triangle
the number of occurrences differs from one only when a color is repeated, so
$\big||D|-(r-1)\big|\ll1+n\delta$. Let $I$ be the number of failures
at $z_0$. At most $O(n)$ involve an exceptional label or have a pair
line through $y_0$, since the latter pairs are disjoint if $y_0$ is
off the labels, and otherwise all contain $y_0$. Every other failure
persists in the limit and contributes
$\gg1/n^2$ to the failed-pair probability. Thus $I\ll n+n^2\delta$.

\subsection{Weights of disjoint triples.}

Call a triple in $V$ \emph{valid} if it surrounds $z_0$. We now use
both properties of $\mu$. Its marginals are uniform, and on valid
triples its weights have a particularly simple product form.

Restrict $\mu$ to tuples in $V$, forget their order and multiply
the resulting measure by $n/3$. A valid triple strictly surrounds
$y_0$, so the probability of $E$ given its labels tends to one.
Every other tuple in $V$ misses $y_0$, including any tuple with a
repeated label. Thus we obtain a fractional matching $\mathbf x=(x_e)$
on the valid triples, with
\[
  x_e=\frac{9n}{1+\delta}\prod_{i\in e}q_i\asymp t^{-2},\qquad
  \sum_{e\ni i}x_e\le1,\qquad t-4\le M=\sum_e x_e\le t .
\]
Indeed, there are six orders of $e$ and we condition on an event of
limiting probability $2(1+\delta)/9$. Before the restriction each
label had total incidence one, counting multiplicity, so removing at
most four labels costs at most four units of mass.

Put $\mathcal E=t\log(1+\delta)\asymp t\delta$. The bounds on class
sizes and failures give
\begin{equation}\label{eq:loss}
       \max_{D=A,B,C}\bigl||D|-(r-1)\bigr|+I/t\ll1+\mathcal E.
\end{equation}
On the other hand, for any collection of $t-u$ disjoint valid triples,
\begin{equation}\label{eq:product}
 \prod_e x_e
  =\left(\frac{(3/n)^2}{1+\delta}\right)^{t-u}
    \prod_{i\ \mathrm{used}}nq_i
 \le t^{-2t}e^{-\mathcal E}t^{O(u+1)}.
\end{equation}
Indeed $\prod_i nq_i\le1$ by the arithmetic-geometric mean inequality,
each factor is bounded below by an absolute positive constant and we
omit only $3u+O(1)$ labels. We will use \eqref{eq:product} to bound
the probability of obtaining any one partition.

\subsection{Choosing disjoint triangles.}

Let $Z$ count partitions of $V$ into valid triples. Each valid
triple surrounds $x$ as well as $z_0$. Adjoining the defining
blocks at $x$ thus gives $Z$ distinct Tverberg partitions.
For related estimates on perfect matchings under a Dirac degree condition see
\cite{KSW}*{Theorem 1.7}, and for complete or complete multipartite
hypergraphs with positive weights of bounded ratio summing to one at
each vertex see
\cite{BarSam}*{Theorem 1.3}. Here we use the circular order to group
the triples so as to choose their vertices independently within each
group.

A \emph{box} consists of three disjoint lists of labels of $V$, each
in angular order about $z_0$ within an open semicircle, such that
every choice of one label per list gives a valid triple. The weight
of a set of triples is the sum of their weights $x_e$.

\begin{lemma}[Rounding the boxes]\label[lemma]{lem:round}
Suppose $m$ boxes are pairwise disjoint as sets of triples and the
valid triples outside their union have total weight $D$. Then
\[
                  \log(Z/(t!)^2)\ge\mathcal E-O((m+D+1)\log t).
\]
\end{lemma}

\begin{proof}
For each box $B$ of weight $\omega_B>0$ take $b_B=\lfloor\omega_B\rfloor$
numbered copies. Each copy gives three rows of a matrix $P$ with
columns indexed by $V$. To form the rows, choose a triple $e$ in
the box with probability $x_e/\omega_B$ and take the marginal
distribution on each of the three lists. The sum in each column is
at most one, since we use a fraction $b_B/\omega_B$ of each box
and each label has total incidence at most one. We have room for
$3u$ more rows, where
\[
 u=t-\sum_B b_B=t-M+D+\sum_B(\omega_B-b_B)\le4+D+m.
\]
Lay out intervals of lengths equal to the column deficits consecutively
in circular order from a fixed cut. Divide the resulting interval of
length $3u$ into unit intervals. For each unit interval take its
lengths of overlap with the label intervals as an extra row. This
makes $P$ doubly stochastic.

\emph{Choosing the labels.} Draw one label independently from each row
of $P$. In a numbered copy of $B$, the probability of obtaining a
given triple $e$ is exactly $x_e/\omega_B$, since $x_e$ factors
over the three lists. By the van der Waerden theorem \cites{Ego,Fal}
the probability that all rows choose distinct labels is
\[
               \operatorname{per}P\ge(3t)!/(3t)^{3t}\ge e^{-3t}.
\]

\emph{Completing the partition.} Suppose the chosen labels are all
distinct. We have $t-u$ disjoint valid triangles. To complete the
partition we may have to give up some of them. We show that it
suffices to give up a bounded number per box.

Let $J$ be any semicircle with endpoints off the rays. The extra
rows select at least $u-6$ labels in $J$. Indeed, the unused
fractional matching has weight $M-(t-u)\ge u-4$ and every triangle
in it meets $J$. Thus the column deficits in $J$ sum to at least
$u-4$. In the circular order of the unit intervals only the two
ends of $J$ can cut through a row, even if $J$ contains the fixed cut.

For each box, mark the first and last six labels \emph{chosen by
its copies} in each of its lists, marking all if there are fewer
than twelve. Release every triangle with a marked label. If $v$
triangles are released, then $v\le36m$. We claim that at least
$u+v$ free labels lie in every $J$.

\noindent\begin{minipage}[c]{.295\linewidth}
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \def\rad{1.21}
 \fill[black!9] (0:\rad) arc (0:180:\rad) -- cycle;
 \draw[gray] (0,0) circle (\rad);
 \draw[gray,densely dashed] (-1.44,0)--(1.44,0);
 \node at (-.12,.37) {$J$};
 \fill (0,0) circle (1pt);
 \foreach \a in {5,125,245}{
    \draw[line width=5pt,black!40] (\a-25:\rad) arc ({\a-25}:{\a+25}:\rad);
    \draw[line width=5pt] (\a-13:\rad) arc ({\a-13}:{\a+13}:\rad);
 }
 \draw[thin] (10:\rad)--(122:\rad)--(248:\rad)--cycle;
 \foreach \a in {10,122,248}{
    \fill[white] (\a:\rad) circle (1.5pt);
 }
 \draw[->,thin] (1.65,1.03) node[above] {$\ge6$} -- (24:1.35);
\end{tikzpicture}%
%
\end{minipage}\hfill
\begin{minipage}[c]{.69\linewidth}
If each retained triangle meets $J$ once, this follows by subtracting
$t-u-v$ from the depth bound $t$. Otherwise take a retained triangle
meeting $J$ twice, indicated by the three white dots. Some entire list of its box lies
in $J$, since otherwise we could choose a triple missing $J$.
Another list meets $J$ in a prefix or suffix, possibly the whole list,
containing a retained choice. The six marked labels at that end,
shown in gray, give six distinct released triangles meeting $J$ twice.
\end{minipage}
\smallskip

Every other released triangle meets $J$ at least once. Thus in
this second case we have at least $(v+6)+(u-6)$ free labels in $J$,
including those chosen by the extra rows.

Complete the $3a$ free labels, where $a=u+v$, by Birch's construction
\cite{Birch}. See \cite{ABET}*{Lemma 11 and the following paragraph}
and, for an algorithmic version, \cite{HPZ}*{Theorem 7}. In circular
order group positions $j,j+a,j+2a$ for $1\le j\le a$. A gap larger
than $\pi$ between successive rays of one such triple would contain
a semicircle with at most $a-1$ free labels. Equality is excluded by
genericity.

\emph{Counting preimages.} Given the partition, record the row numbers
and chosen labels of the extra rows and the released copies. There
are at most $t^{O(u+m)}$ possibilities. This identifies the retained
triangles. Each belongs to a unique box, and its vertices determine
their lists. It remains to assign the triangles to the numbered copies,
which can be done in at most $\prod_B b_B!$ ways. Thus, using
\eqref{eq:product} for all $t-u$ originally chosen triangles and
bounding each extra row probability by one, the conditional probability
of any fixed partition given distinct labels is at most
\[
  e^{3t} t^{O(u+m+1)} t^{-2t}e^{-\mathcal E}
       \prod_{B:\,b_B>0}\frac{b_B!}{\omega_B^{b_B}}
  \le \frac{t^{O(u+m+1)}}{(t!)^2}e^{-\mathcal E}.
\]
Indeed, $b_B\le\omega_B$ and $\sum b_B=t-u$, so Stirling's formula
bounds the product by $e^{-t}t^{O(u+m)}$. The result follows by
summing over the $Z$ partitions.
\end{proof}

\subsection{Covering almost all the weight.}\label{sec:perm}

It remains to find a small collection of boxes covering most of the
weight. Return to the folded order, now at $z_0$. Starting at $S_0$,
fold the second half-turn onto the first by taking antipodes, keeping
a sign to distinguish the halves. Each pair of opposite sectors now
occupies a single interval. Of three rays in folded order, the middle
one is a positive linear combination of the outer two. Since the
linear dependence is unique up to scale, the original triple is valid
if and only if the signs alternate. See \cref{fig:fold}. For this
representation by alternating triples see Pach and Szegedy
\cite{PS}*{Section 3}, Agarwal, Sharir and Welzl \cite{ASW}*{Figure 8}
and Hell \cite{HellColor}*{Example 1}. For its use in counting planar
Tverberg partitions see Correia \cite{Cor}*{Section 2.1} and
Na \cite{NaPlane}*{Lemmas 2.2 and 2.4}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,scale=.91]
 \draw[gray] (0,0) circle (1.6);
 \foreach \a in {0,53,122} \draw[gray] (\a:1.76)--(\a+180:1.76);
 \foreach \a/\s in {26/0,88/1,151/2,206/3,268/4,331/5}
     \node at (\a:2.13) {$S_{\s}$};
 \draw[thick] (23:1.6)--(267:1.6)--(151:1.6)--cycle;
 \foreach \a in {23,267,151} \fill (\a:1.6) circle (2pt);
 \fill (0,0) circle(1.6pt);
 \node at (26:.65) {$z_0$};
 \draw[-{Stealth}] (2.65,0)--(3.85,0) node[midway,above] {fold};
 \begin{scope}[shift={(7.2,-.78)}]
 \draw (0:2.1) arc (0:180:2.1);
 \foreach \a in {0,53,122,180} \draw[gray] (0,0)--(\a:2.27);
 \foreach \a/\s in {23/+,87/-,151/+} {
    \fill (\a:2.1) circle(2pt) node at (\a:2.46) {$\s$};
    \draw[densely dashed] (0,0)--(\a:2.1);}
 \node[below] at (0,0) {$z_0$};
 \end{scope}
\end{tikzpicture}
\caption{Folding sends the ray in $S_4$ between those in $S_0$ and
$S_2$. The triangle contains $z_0$ in its interior precisely when the signs
alternate in folded order.}
\label{fig:fold}
\end{figure}

By alternation, fixing the middle label leaves two independent choices
of labels of the opposite sign, one on either side. We would like
to group consecutive middle labels together. To do so, rank the
labels of $V$ in each sector starting at one, from the beginning in
even sectors and from the end in odd sectors. A pair fails precisely
when its labels are in opposite sectors and the even-sector label
precedes the odd-sector label in folded order. Thus the failing
partners of each label form an initial segment of the ranks in the
opposite sector.

Fix a small $\eta>0$ and set $\gamma=\eta/\log t$. In each sector
group the labels according to the integer part of the logarithm of
their rank to base $1+\gamma$. This gives $O_\eta(\log^2 t)$ groups.
For each group take as the three lists the opposite-sign labels
preceding the entire group, the group itself and the opposite-sign
labels following the entire group, in folded order. Discard empty
products. Each triple of the resulting boxes determines its box by
its middle label.

If we miss a valid triple, an outer label lies inside the span of
the group of the middle label. They must lie in opposite sectors.
For an outer label with $j$ failing partners, the only possible
group is the one straddling the end of the initial segment of length
$j$. If its first rank is $i$ and its size is $b$, then
\[
                  1\le b-1<\gamma i\le\gamma j.
\]
Thus $b\le2\gamma j$. Summing over outer labels gives at most
$4\gamma I$ such pairs, since each failure contributes twice.
Each pair belongs to $O(t)$ triples of weight $O(t^{-2})$ each.
Hence the missed weight satisfies $D\log t\ll\eta I/t$, with an
absolute implied constant.

Since $t=r-1$ or $r-2$, we have $\log(S/(t!)^2)=O(\log t)$.
Using $T\ge Z$ and \cref{lem:round}, we obtain
\[
 \log(T/S)\ge\mathcal E-O_\eta(\log^3 t)-O(\eta I/t).
\]
Choose $\eta$ sufficiently small that the last error is at most
$(1+\mathcal E)/2$ by \eqref{eq:loss}. Since $T\le2S$, this gives
$\mathcal E=O(\log^3 t)$. Applying \eqref{eq:loss} again proves
\cref{prop:angular}.\qed

\section{Balancing the three classes}\label{sec:location}

Suppose that $T\le (1+o(1))S$. By \cref{prop:angular} we can
color the points so that there are $O(r\log^3 r)$ failures. To prove
\cref{thm:location} we need $o(r)$ failures, and we need the sizes of
the classes to be exactly right. How can we achieve both at once?

Subtract $r-1$ from each class size. The three differences add up to
one. Each time we remove a triangle we also reduce the number of parts
by one. Removing a rainbow triangle leaves the differences unchanged.
Removing a two-color triangle decreases the difference for the repeated
color by one and increases that for the missing color by one.

We use these changes to define a random coloring of a region of the
plane. At each point we keep track of the three differences and use
a color with the largest difference. A signed Sperner count detects
where removing a singleton or two crossing segments balances the
classes. For related topological methods see the winding partitions of
Sch\"oneborn and Ziegler \cite{SZ} and the degree argument of
Matou\v{s}ek, Tancer and Wagner \cite{MTW}.

We then distribute the count among Tverberg partitions by choosing
their labels uniformly among the admissible choices at each step. A parameter $\beta$
allows us to give less weight to choices with many failures. For small
fixed $\beta>0$ the expected total is nearly one, and each partition receives at most
$(1+O(\beta)+o(1))/S$. Since $T\le (1+o(1))S$, we can discard the
partitions whose contributions fall short by a fixed proportion as
$\beta\to0$. The remaining sum will have a particularly simple dependence
on $\beta$. Analytic continuation will then allow us to take $\beta$ large,
forcing the existence of a coloring with few failures.

\subsection{The region of motion.}\label{sec:radial}

Fix a viewpoint $q$ and a coloring as in \cref{prop:angular}.
Let $r-1+\delta_i$ be the size of class $i$, where we index
$A,B,C$ cyclically. Write $e_i$ for the corresponding coordinate
vectors and $\mathbf1=(1,1,1)$. For $\Lambda=\lceil\log^4 r\rceil$
we have
\[
 \sum_i\delta_i=1,\qquad |\delta_i|,\ D(q)/r\le L=O(\log^3 r)=o(\Lambda).
\]
We would like to move the viewpoint in a region where the cost is
large on the boundary, yet small enough throughout the region that
only a few labels can have large degree.
The lines through all pairs of labels divide the plane into open
regions, which we call \emph{chambers}.
Take the convex hull of the closures of all chambers with $D\le\Lambda r/4$.
Each lies in $\operatorname{conv}X$, since a failed pair belongs to
only $O(r)$ of the $\Theta(r^3)$ rainbow triples, so some triangle
passes at each point of the chamber. The hull is therefore a polygon
about $q$. By Carath\'eodory's theorem each point is a convex
combination of three points from the closures, so at most
$3\Lambda r/4$ tests fail strictly there by affineness. At most
$3r-3$ others tie, even at a site. Thus $D\le\Lambda r$ on a
neighborhood of the polygon, since nonpositive tests are closed.
Dilate slightly about $q$ to cross the lines transversely away from
vertices and corners. Now every chamber meeting the boundary has
$D>\Lambda r/4$, since the boundary lies outside the old hull.

Call a label \emph{mobile} if it has at least $r/\Lambda^3$ incident
nonpositive tests somewhere in the closed polygon, and \emph{light}
otherwise. By the degree list bound in \cref{sec:prelim}
with threshold $r/(2\Lambda^3)$ on one board,
there are $m=O(\Lambda^7)$ mobiles. Write $\chi(z)$ for the original
color of a mobile $z$. The counts of light labels are
$(r-1)\mathbf1+\delta'$, where
\[
      \delta'=\delta-\sum_z e_{\chi(z)},\qquad
      \sum_i\delta'_i=1-m.
\]
No light label lies in the polygon, since all its incident tests
would tie there. The light labels stay in arc order by persistence
from $q$ with degree bound $2r/\Lambda^3$ in \cref{sec:prelim}.
Indeed, the smallest class of light labels still has size $(1-o(1))r$.

\subsection{A color for a mobile.}

At a generic viewpoint $y$ in the polygon, consider the shortest arc
containing the rays to the light labels of a given color. In clockwise
order skip the first $b_0=\lceil r^{2/3}\rceil$ lights and take the
next $M=r-1-3b_0$ as a \emph{window}. There are at least $b_0$ lights
on each side, since $|\delta'_i|=o(b_0)$. Any two lights in different
windows pass against one another. Otherwise nesting would give at
least $b_0^2>\Lambda r$ failures.

For a moment fix one mobile $z$. Choose one light uniformly and
independently from each window.
Their three rays surround $y$, so the short arcs between consecutive
rays partition the circle. The antipode of the ray to $z$
lies on one of these arcs. Give $z$ the color missing from the two
lights at its ends. These lights form a triangle with $z$ covering $y$.

Say that $z$ is in \emph{phase $i$} when its antipode is on the arc
of the light labels of color $i$. Let $\ell$ count the window lights
passed on the way to the antipode in clockwise order. Then $z$ gets
color $i+1$ if the sampled $i$-light is among those passed, and $i-1$
otherwise. Thus its distribution is
\[
      p_z=(1-\alpha)e_{i-1}+\alpha e_{i+1},\qquad \alpha=\ell/M .
\]
In a gap use the next phase in clockwise order with $\ell=0$.
For the distribution we can identify $(i,M)$ with $(i-1,0)$, since
both give the same deterministic color. For the choice of partners
we will always use the actual geometric phase.

We index boards by their missing color. Let $N_i$ count the strict
failures between lights on board $i$. To allow for some deletions
later, set
\[
        n_i=\max\{0,N_i-\lceil r/\Lambda\rceil\},\qquad u_i=n_i/M.
\]
For any assignment $c(z)$ of colors to the mobiles, possibly omitting
one mobile, the resulting cost $D_c$ satisfies
\begin{equation}\label{eq:clip}
 \mathcal C(y,c)=\sum_i u_i+\sum_{z\ \mathrm{kept}} (1-p_{z,c(z)}),
 \qquad D_c(y)/r\le 2\mathcal C(y,c)+o(1).
\end{equation}
Indeed, on either board incident to $c(z)$, a failure against the
sampled light rules out this color for $z$. Thus at most
$M(1-p_{z,c(z)})$ lights in each of the two windows fail against $z$.
Outside the windows each mobile has only $O(b_0+m)$ other partners
and $m(b_0+m)=o(r)$. Also $N_i/r\le u_i+O(1/\Lambda)$.

\subsection{Choosing a completion color.}

We first choose the colors of the triangles, leaving the actual
choices of labels until later. Starting with $\delta'$, we add
$\mathbf1$ for each proposed triangle and subtract the vector counting
its light labels by color. This accounts for removing the triangle
and reducing the number of parts by one.
Its base is either two lights of distinct colors or a mobile and
one light. Write $\mathcal I$ for the colors of the lights in
the base. A trial chooses a completion color $j$ for the last light,
giving the contribution
\[
                      \mathbf1-\sum_{i\in\mathcal I}e_i-e_j .
\]
We call $j$ \emph{ordinary} if $j\notin\mathcal I$. Otherwise it
repeats a color.

We want an exponential discount for each ordinary choice and a
coupling across chambers that changes only at the relevant walls.
For this we use a random number of ranks.

Independently for each trial draw $1+\operatorname{Poisson}(\beta)$ ranks
uniformly from $1,\ldots,M$ with replacement. Use the same draws in
all chambers. Each rank proposes an ordinary color or vetoes the
ordinary choice. Accept an ordinary color only by unanimity.
Otherwise repeat a color chosen uniformly from $\mathcal I$, using an
independent choice shared across chambers.

\begin{itemize}
\item On board $i$ use the first $n_i$ trials of an independent
sequence, with $\mathcal I$ the two colors of the board. All ranks
below $M$ propose $i$ and rank $M$ vetoes. An ordinary completion
contributes zero and we prescribe no triangle. Otherwise we have a
\emph{move} $i\to j$. We will complete a failed pair by another
$j$-light, contributing $e_i-e_j$.
\item For a mobile in phase $i$ use one trial with $\mathcal I=\{i\}$.
Ranks up to $\ell$ propose $i-1$ and the rest $i+1$. These are the
colors of the second light. In an ordinary completion the mobile
gets the third color, so a rank up to $\ell$ gives it color $i+1$
as before. Its contribution is the unit vector of its color.
If the ranks straddle the cut, we have the
\emph{middle state}, contributing $\mathbf1-2e_i$. We will use two
$i$-lights bracketing the antipode.
\end{itemize}

For an ordinary color let $x$ be the fraction of the $M$ ranks proposing it.
Call $1-x$ its \emph{risk}. A light trial has ordinary risk $1/M$,
so these risks sum to $u_i$ on board $i$. For a mobile given color
$c(z)$ by an ordinary completion the risk is $1-p_{z,c(z)}$.
To obtain a particular ordinary completion, the first rank must
propose it and none of the extra ranks may fall outside this set.
The number falling outside has Poisson distribution with mean $\beta(1-x)$
(compare \cite{BR}*{(13)}). Thus the probability of the completion is
\begin{equation}\label{eq:keep}
                         F_\beta(x)=x e^{-\beta(1-x)}.
\end{equation}
For $0\le \beta\le1/16$ the probabilities of a move and of the middle
state satisfy
\begin{equation}\label{eq:middle}
 \frac1M\le p_{\rm move}\le\frac{1+\beta}M,\qquad
 \beta\alpha(1-\alpha)\le p_{\rm mid}\le 2\beta\alpha(1-\alpha).
\end{equation}
For upper bounds count occurrences of rank $M$ or disagreements
with the first draw, respectively. For lower bounds use rank $M$
on the first draw or the event that there is just one extra draw
and it disagrees with the first, of probability $2\beta e^{-\beta}\alpha(1-\alpha)$.

Adding all contributions to $\delta'$ gives the \emph{surplus} $U$.
Its coordinate sum is one, since each mobile contributes one in total.
The surplus is constant in each chamber. In fact the angular order
and the signs of all tests are fixed there. Give the chamber a color
attaining the largest coordinate, breaking ties in the order $A,B,C$.

\subsection{The signed Sperner count.}

Count transitions $B\to C$ as $+1$, transitions $C\to B$ as $-1$
and all others as zero. This is the boundary count in the oriented
Sperner lemma of Brown and Cairns \cite{BC}, in the planar form
of Barcz \cite{Barcz}*{Lemma 2}. Sum the counts on small
counterclockwise circuits about all arrangement vertices $Y$
inside the polygon. This gives the count on its counterclockwise
boundary. Indeed, including the boundary with reversed orientation,
each piece of a line is crossed in opposite directions at its ends.

At $q$ let $J_A$ run counterclockwise from the last $C$ ray through
the $A$ arc to the first $B$ ray of the original coloring, and define
$J_B,J_C$ cyclically. We prove the following in \cref{sec:drift}.

\begin{lemma}\label[lemma]{lem:boundary}
For fixed $0<\beta\le1/16$, with probability $1-O_\beta(e^{-c_\beta\Lambda})$,
every boundary point $y$ off the pair lines for which $y-q$ points
in $J_A$ avoids color $A$, and cyclically.
\end{lemma}

Cut the boundary in the three open gaps between classes, avoiding
pair lines. Two colors are excluded at each cut. The piece through
$A$ starts at $B$, ends at $C$ and uses only these two colors. Its
net count is one. The other two pieces contribute zero, as in
\cref{fig:lattice}. Since the arrangement has $O(r^4)$ edge
incidences, the expected local counts $I_Y(\beta)$ satisfy
\begin{equation}\label{eq:total}
                         \sum_Y I_Y(\beta)=1+o_\beta(1).
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \begin{scope}[shift={(0,0)}]
    \coordinate (a) at (90:1.75);
    \coordinate (b) at (210:1.75);
    \coordinate (c) at (330:1.75);
    \draw[gray,dashed] (a)--(0,0)--(b) (0,0)--(c);
    \draw[gray] (a) arc(90:450:1.75);
    \foreach \t in {90,210,330}{
        \draw[->,thick] (\t+39:1.75) arc ({\t+39}:{\t+64}:1.75);
    }
    \fill (0,0) circle (1.3pt) node[above right=-1pt] {$q$};
    \fill (a) circle (1.65pt) node[above] {$A$};
    \fill (b) circle (1.65pt) node[below left] {$B$};
    \fill (c) circle (1.65pt) node[below right] {$C$};
    \node at (150:1.05) {no $C$};
    \node at (30:1.05) {no $B$};
    \node at (270:1.05) {no $A$};
    \node at (0,-2.05) {$B\to C$};
 \end{scope}
 \begin{scope}[shift={(6.4,0)}]
    \coordinate (a) at (0,-1.65);
    \coordinate (b) at (1.9,0);
    \coordinate (c) at (-1.9,0);
    \coordinate (t) at (0,1.65);
    \fill[black!10] (a)--(b)--(c)--cycle;
    \draw (a)--(b)--(t)--(c)--cycle;
    \draw (b)--(c);
    \draw[->,very thick] (.65,0)--(-.3,0);
    \node at (0,-.62) {$\Delta$};
    \fill (a) circle(1.55pt) node[below] {$e_A$};
    \fill (b) circle(1.55pt) node[right] {$e_B$};
    \fill (c) circle(1.55pt) node[left] {$e_C$};
    \fill (t) circle(1.55pt) node[above] {$\mathbf1-2e_A$};
 \end{scope}
\end{tikzpicture}
\caption{The three dots on the circle show the forced colors at the
cuts. The arc through the $A$ rays runs from $B$ to $C$ and contributes
one. On the right, $\Delta$ is tricolored. The upper triangle has no $A$,
so taking the detour via $\mathbf1-2e_A$ leaves the count unchanged.}
\label{fig:lattice}
\end{figure}

\emph{The local rule.} In the integer lattice $\sum U_i=1$
let $\Delta$ have vertices $e_A,e_B,e_C$, counterclockwise in
coordinates $A,B$. Among translates of $\pm\Delta$ only $\Delta$
can have three colors. Indeed a vertex of color $i$ has $i$th
coordinate at least one, so the other vertices have that coordinate
at least zero. With all three colors present every coordinate is
nonnegative. Thus the count around an elementary triangle is zero
except on $\Delta$, where it is one counterclockwise.

Across an open piece of a line at most one prefix length $n_i$ or
mobile cut $\ell$ changes, by one unit. Call such a change a \emph{wall}.
A light test can change only on its segment by arc order. A mobile
cut changes when the antipode passes a window light, again on the
segment. Interchanging two light rays of one color leaves the count
passed unchanged. At a phase endpoint the contributions agree for
every set of draws, using the identification $(i,M)=(i-1,0)$.

\emph{At a site $Y$.} The site is a mobile. Omit its contribution
and write $U^Y$ for the remaining surplus, constant nearby.
On a small counterclockwise circuit its antipode points radially
outward, passing each light once in cyclic order. In phase $i$
the contribution runs from $e_{i+1}$ to $e_{i-1}$, possibly via
$\mathbf1-2e_i$. These lie on a translate of $-\Delta$, so we may
take the direct edge without changing the count. Thus the surplus
traces $U^Y+\Delta$ counterclockwise and contributes one precisely
when $U^Y=0$.

\emph{Away from the sites.} Index the prefixes by boards and the
cuts by individual mobiles. If at most one index varies around $Y$,
its values run back and forth along a chain, even if both lines
change the same prefix. Every step is then retraced and the count
vanishes.

Otherwise two disjoint pairs cross properly at $Y$. Each wall
changes one trial and the opposite crossing of that wall reverses
the change. The two \emph{active} trials have these supports as bases.
On a light wall regard the absent trial as ordinary. Write $U^Y$ for
the \emph{passive} surplus, omitting both active trials and hence
using the shorter prefix on a light wall. In counterclockwise order
the successive changes $E_1,E_2,-E_1,-E_2$ form a parallelogram.
The two indices are distinct, so $E_1,E_2,U^Y$ depend on disjoint
sets of draws and are mutually independent.

Let $a$ count the lights in the supports by color. By the contribution
rule the parallelogram is $U^Y+2\mathbf1-a$ minus the sum of two
edges of $\Delta$, allowing constant steps. In the nondegenerate
case the edges share a vertex $e_i$. Their sum splits into
$e_i+\Delta$ and $\mathbf1-\Delta$, as one sees from the four
vertices. Thus only the half
\[
                           U^Y+\mathbf1-a+\Delta
\]
can contribute, precisely when the translation vanishes. Its sign
is $[E_1,E_2]=(E_1)_A(E_2)_B-(E_1)_B(E_2)_A=\pm1$. In the
degenerate case both determinant and count vanish.

\emph{Balance.} Write $t$ for the number of triangles a partition
with meeting point $Y$ would have. At a site put $a=0$, $t=r-1$ and $A_Y(\beta)=1$.
At a crossing of two walls with distinct indices put $t=r-2$ and
$A_Y(\beta)=[M\mathbb E_\beta E_1,M\mathbb E_\beta E_2]$. By independence
and bilinearity, in either case
\begin{equation}\label{eq:balance}
 I_Y(\beta)=\frac{A_Y(\beta)}{M^{2(r-1-t)}}\Pr_\beta\{U^Y+(r-1-t)\mathbf1=a\}.
\end{equation}
We call the event on the right a \emph{balance}. To see why, suppose the passive moves and
mobiles propose $t-v$ triangles. These use
$(t-v)\mathbf1-(U^Y-\delta')$ lights by color. Subtracting these
and the defining lights $a$ from $(r-1)\mathbf1+\delta'$ leaves
exactly $v$ lights of each color if and only if the displayed
event holds.

\subsection{Sampling a partition at a balance.}

At each $Y$ in \eqref{eq:balance} run the passive trials. The light
prefixes use the strict light failures at $Y$ with the same reservation
as before. Indeed, the shorter sides of two light walls with distinct
indices occur together in one chamber. For passive mobiles compute
all cuts at $Y$ before setting aside any labels. No such antipode is
a light ray. At a site this would require three collinear labels and
at a crossing a third pair line.

Put $n_*=\sum_i n_i$ and $u=n_*/M\le3\Lambda$. Produce no output if balance
fails or the number $\mu$ of moves exceeds $20\Lambda$. Otherwise
set aside the defining blocks and choose the remaining triangles as
described below. At each step choose uniformly among the indicated
options.

For a partition $\Pi$ with meeting point $Y$, define its weight
\[
        w_\beta(\Pi)=\frac{S}{M^{2(r-1-t)}}\Pr_\beta\{\text{output $\Pi$ at $Y$}\},
\]
where the probability is unconditional.
We claim that a balanced outcome within the cutoff always produces
a partition. Moreover, if $\Pi$ uses $\mu$ moves and $b$ middle states,
then for $0\le \beta\le 1/16$,
\begin{equation}\label{eq:profile}
        w_\beta(\Pi)\le(1+o(1))
              \left(\frac{1+\beta}2\right)^\mu(2\beta)^b .
\end{equation}
We prove both assertions at once, bounding the probability of a
fixed output as we go.

\emph{Moves.} In board and trial order, for a move $i\to j$ choose
an available strict light failure on board $i$ and then an unused $j$-light
passing against its other endpoint. This gives a covering triangle by
the two-color rule. At least $n_i$ failures are available since the
defining lights and $O(\Lambda)$ earlier deletions remove only
$O(r/\Lambda^2)$ by the degree bound. There are at least
$(1-O(\Lambda^{-3}))M$ choices of the extra light.

These are exactly the two-color triangles of lights in $\Pi$. Each
identifies its failed pair and extra light. Sum over assignments of
these triangles to distinct trials on their boards. For each triangle
the at most $n_i$ choices of trial cancel the conditional probability
bound $1/n_i$ for choosing its failed pair.
Including the probability $p_{\rm move}/2$ of the indicated move and the choice
of the extra light, the factor per triangle is at most
\[
             (1+O(\Lambda^{-3}))\frac{1+\beta}{2M^2}.
\]
The other $n_*-\mu$ light trials each contribute at most $1-1/M$.

\emph{Mobiles.} In a fixed order give each passive mobile a uniformly
chosen admissible pair of available partners. Allow partners outside
the windows and use the actual phase $i$ at $Y$, even when the cut
is deterministic. For completion color $i-1$ take an $i$-light
preceding the antipode in clockwise order on its arc and an
$(i-1)$-light. For $i+1$ take an $i$-light following the antipode
and an $(i+1)$-light. Require the pair to pass in either case, so its short
arc contains the antipode. In the middle state take one $i$-light on
each side of the cut.

On either side with positive prescribed count $\ell$ or $M-\ell$, we have
at least that many lights plus $b_0/2$ after the $O(m+\Lambda)$
deletions. The other class still has at least $M$ lights. Thus the
margin $Mb_0/2$ absorbs all $O(\Lambda r)$ failed pairs. We have at
least $M^2x$ pairs for an ordinary choice and $M^2\alpha(1-\alpha)$
in the middle state. The partners in $\Pi$ identify the outcome of
the trial. By \eqref{eq:keep} and \eqref{eq:middle} the probability
factors are at most $1/M^2$ and $2\beta/M^2$, respectively.

\emph{Rainbow matching.} The remaining $v$ lights of each color
have no ties. Choose a passing rainbow matching. Here
$r-1-v=O(1+m+\Lambda)$, the maximum board degree $\Delta_0$ is at
most $r/\Lambda^3$ and $\sum_i N_i/r=u+o(1)$. By \cref{lem:switch}
there are at least
\[
 (v!)^2\left(1-\frac1{v-4\Delta_0}\right)^{\sum_i N_i}
 \ge (v!)^2 e^{-u-o(1)}
 \ge (1-o(1))(v!)^2(1-1/M)^{n_*-\mu}
\]
choices. Indeed, replacing $r$ by $v-4\Delta_0$ in the exponent
costs $O(\Lambda((r-v)/r+\Lambda^{-3}))=o(1)$. Thus the factor
$(1-1/M)^{n_*-\mu}$ from the ordinary light trials cancels. Each
of the $t-v$ earlier triangles supplied a factor $M^{-2}$, and
the errors from the moves multiply to $1+O(\Lambda^{-2})$. Since
$(r-v)(b_0+r-v)=o(r)$, the remaining factor is
\[
 \left(\frac{(r-1)!}{M^{r-1-v}v!}\right)^2=1+o(1).
\]
This proves \eqref{eq:profile}.

If all passive trials are ordinary, let $C_\Pi$ be the sum of their
risks $1-x$. The partition specifies all their completion colors.
Given these colors, the law of the subsequent choices of labels is
independent of $\beta$. Thus \eqref{eq:keep} gives exactly
\begin{equation}\label{eq:tilt}
                        w_\beta(\Pi)=w_0(\Pi)e^{-\beta C_\Pi}.
\end{equation}

\emph{Total count.} The possible outputs form a family independent
of $\beta>0$, since each finite list of rank draws has positive probability.
A partition determines its meeting point $Y$, so summing over the
outputs counts it only there. For every fixed $0<\beta\le1/16$,
\eqref{eq:total} and \eqref{eq:balance} now give
\begin{equation}\label{eq:mass}
       \frac1S\sum_\Pi w_\beta(\Pi) A_Y(\beta)=1+o_\beta(1).
\end{equation}
Indeed $\mathbb E_\beta 2^\mu=(1+p_{\rm move})^{n_*}\le e^{4\Lambda}$
by \eqref{eq:middle}. Thus the cutoff costs at most $e^{-\Lambda}$
in probability per vertex, and the unscaled determinant is bounded.

\subsection{The two active trials.}

To use \eqref{eq:mass} we still need to understand the factor $A_Y(\beta)$
at a crossing. Across a wall each ordinary fraction changes by $1/M$,
taking an absent light trial to have fraction one. For the larger
value $x$ the scaled change in probability, up to sign, is
\begin{equation}\label{eq:increment}
 V_\beta(x)=M\big(F_\beta(x)-F_\beta(x-1/M)\big)
        =M\int_{x-1/M}^x(1+\beta\xi)e^{-\beta(1-\xi)}\,d\xi .
\end{equation}
In particular $V_\beta(x)=1+O(\beta)$ uniformly for small $\beta$.

Increasing the probability of ordinary completion $j$ at the expense
of a repetition changes the mean surplus at rate $\bar e_{\mathcal I}-e_j$,
where $\bar e_{\mathcal I}$ averages $e_i$ over $i\in\mathcal I$.
Let $x_j$ be the larger fraction proposing $j$ across the wall and
$\eta_j$ the sign of the change of this fraction. For the change $E$
in the surplus we obtain
\[
 M\mathbb E_\beta E=\sum_{j\notin\mathcal I}V_\beta(x_j) H_j,
 \qquad H_j=\eta_j(\bar e_{\mathcal I}-e_j).
\]
Put $G=M\mathbb E_0 E=\sum_j H_j$. Each $H_j$ is obtained from $G$
by the transposition $\sigma_j$ of the other two coordinates.
Indeed with one ordinary choice $j$, $G=H_j$ is fixed by $\sigma_j$.
For two ordinary choices $i,j$ the changes have opposite signs,
so $G=\eta_j(e_i-e_j)$ and $\sigma_j$ exchanges $i$ with
the repeated color. Therefore
\begin{equation}\label{eq:completion}
 M\mathbb E_\beta E=\sum_{j\notin\mathcal I}V_\beta(x_j)\sigma_j G .
\end{equation}

Every $G$ is an edge vector of $\Delta$ or an average of two.
Determinants of two such vectors have absolute value at most one,
also after permuting coordinates separately. Hence
$|A_Y(0)|\le1$ and $A_Y(\beta)=A_Y(0)+O(\beta)$. Crucially, when both
walls use the same ordinary completion color $j$, their coefficient
in the determinant is
\begin{equation}\label{eq:duplicate}
           [\sigma_j G_1,\sigma_j G_2]=-[G_1,G_2]=-A_Y(0),
\end{equation}
since a transposition reverses orientation on the plane of
coordinate sum zero.

\subsection{Reading the cost from the count.}

Let $\mathcal P$ consist of the outputs with all passive trials
ordinary and $A_Y(0)>0$. For each $0<\beta\le1/16$ the numerator
$w_\beta(\Pi)A_Y(\beta)$ in \eqref{eq:mass} is at most $1+O(\beta)+o(1)$.
Outside $\mathcal P$ it is at most $1/2+O(\beta)+o(1)$, since then either
$A_Y(0)\le0$ or \eqref{eq:profile} gives a factor of at most
$(1+\beta)/2$. Giving weight zero to partitions which are never output,
we have
\[
 1+o_\beta(1)\le\frac{T}{S}\big(1+O(\beta)+o(1)\big)
                -\frac{T-|\mathcal P|}{2S}.
\]
Since $T\le(1+o(1))S$ and $\mathcal P$ is independent of $\beta$,
taking the limit superior as $r\to\infty$ and then letting $\beta\downarrow0$
gives $T-|\mathcal P|=o(S)$. The summands before normalization are also
bounded in absolute value. Thus by \eqref{eq:tilt},
\begin{equation}\label{eq:ordinary}
 \Psi_r(\beta)=\frac1S\sum_{\Pi\in\mathcal P}
   w_0(\Pi)e^{-\beta C_\Pi}A_Y(\beta)\longrightarrow1
       \qquad(0<\beta\le1/16).
\end{equation}

\emph{Increasing the discount.} By \eqref{eq:increment} and
\eqref{eq:completion}, $\Psi_r$ extends holomorphically to $\Re \beta>0$.
Moreover,
\[
             |V_\beta(x)|\le(1+|\beta|) e^{-(\Re \beta)(1-x)}.
\]
There are at most four terms in the expansion of each determinant.
Thus $|A_Y(\beta)|\le4(1+|\beta|)^2$. Since $0\le w_0\le1+o(1)$ and
$|\mathcal P|\le T$, the functions $\Psi_r$ are locally bounded.
Vitali's theorem \cite{AN}*{Theorem 2.1} and the identity theorem
give $\Psi_r(\beta)\to1$ throughout the half-plane. For a related use in
counting matchings see \cite{AC}*{Lemmas 5 and 7}.

\emph{Restoring the colors.} For $\Pi\in\mathcal P$ give each
passive mobile its third color. This leaves $t$ labels of each
color outside the defining blocks by balance. At a site omit the
singleton. At a crossing choose an ordinary completion color on each
support, again giving any mobile the third color. The completion
color is the missing color of that support. Hence distinct completion
colors add two labels of one color and one label of each of the
other colors to the $r-2$ of each color already present. This gives
sizes $r,r-1,r-1$ up to cyclic naming.

At a site take the cost $C_\Pi$. At a crossing choose distinct
completion colors and add their two risks $1-x_j$ to $C_\Pi$.
Let $\rho_r$ be the minimum over all
$\Pi\in\mathcal P$ and all such choices, with the empty minimum
equal to $+\infty$. For real $\beta>0$ all factors $V_\beta(x)$ are positive.
Since $A_Y(0)>0$, by \eqref{eq:duplicate} we can discard the terms
with equal completion colors for an upper bound. The remaining
products in \eqref{eq:ordinary} give
\[
            \Psi_r(\beta)\le (1+o(1))\frac{|\mathcal P|}{S}
                       4(1+\beta)^2 e^{-\beta \rho_r}.
\]
Hence $\rho_r\to0$. Otherwise some subsequence satisfies
$\rho_r\ge\gamma>0$. Taking $r\to\infty$ along it gives
$1\le4(1+\beta)^2e^{-\beta\gamma}$ for every fixed $\beta>0$, a contradiction.

For a minimizing coloring $c$ at a crossing take an incident chamber
with the larger fraction $x_j$ on each wall, hence the shorter prefix
on a light wall. This is possible since the two indices are distinct and all
four chambers occur. At a generic $y$ there we have exactly
$\mathcal C(y,c)=\rho_r$ in \eqref{eq:clip}, hence $o(r)$ failures.
At a site the same equality holds in every incident chamber.
Move back to the site since no surviving pair line passes through it.
Passing to a subsequence of one type proves \cref{thm:location}.\qed

\subsection{Why the boundary colors are forced.}\label{sec:drift}

\begin{proof}[Proof of \cref{lem:boundary}]
Take $y$ on the boundary off the pair lines in a direction from $q$ in
$J_A$. No passing light $BC$ test at $q$ can fail at $y$. Its first
tie would be on the segment by arc order, and the ray misses the
interior of that segment. Thus $u_A=O(L)$.

\emph{Switches between colors.}
Look at the $A$ window of $y$ from $q$. Keeping the selected windows
fixed, reflect and exchange $B,C$ if necessary so that at least half
its rays weakly precede the travel direction on $J_A$. This only
exchanges two coordinates of the surplus law at $y$. Indeed reflection
replaces $\ell$ by $M-\ell$ in the same window, and in a gap the two
endpoint descriptions agree. We bound the event that $A$ is among
the largest coordinates, so the tie convention is immaterial.
For a mobile $z$ write $p=p_z$, $b=\chi(z)$, and let $\deg_q(z)$
count the failures at $q$ incident to $z$ on both boards together. Then
\[
 p_A\le\varepsilon_z\quad(b=B,C),\qquad
 p_B\le\tfrac12+\varepsilon_z\quad(b=C),\qquad
 \varepsilon_z=\frac{\deg_q(z)}M+\frac{Lr}{M^2}.
\]
Indeed, sample from the windows at $y$. By the union bound, except
with probability $\varepsilon_z$ all interclass tests among $z$
and the samples pass at $q$. A switch to $A$ would put $y$ in the
interior of a triangle using only $B,C$. At $q$ the cone from the
first of its $B$ rays to the last of its $C$ rays is short and cannot
contain the travel direction in its interior. Similarly a switch
$C\to B$ would put $y$ in an $ACC$ triangle, forcing the sampled $A$
ray to follow the travel direction strictly. Finally
$\sum_z\varepsilon_z=O(L)$ since $\sum_z\deg_q(z)\le2D(q)$ and $m=o(r)$.

\emph{The expected change.}
A switch $B\to C$ helps exclude $A$ by raising $U_C$. Accordingly set
$\lambda=\beta/4$, $g=e_A-\lambda e_C$ and $Z=g\cdot U=U_A-\lambda U_C$.
If $A$ is largest then $Z\ge (1-\lambda)U_A>0$.
Start at $g\cdot\delta=O(L)$. Each move on board
$B$ or $C$ decreases $Z$ by at least $(1-\lambda)/2$ on average, since half use $A$.
Moves on board $A$ contribute $O(u_A)$ in expectation.

For a mobile put $w_z=1-p_b$. Write $\Delta Z_z$ for its contribution
to $Z$ minus $g\cdot e_b$. Its expected change satisfies
\[
 \mathbb E\Delta Z_z
 \le g\cdot(p-e_b)+3\beta p_A(1-p_A)-\beta p_Bp_C
 \le -\lambda w_z+O(\varepsilon_z).
\]
Indeed, relative to using just the first rank, the middle state
changes the contribution by at most $1+\lambda$ and in phase $A$
decreases it by at least one. This gives the first inequality by
\eqref{eq:middle}. For $b=A$ the right hand side of the first bound
is at most $-(1-3\beta)w_z$. For $b=B$ only terms involving $p_A$
cost an error. For $b=C$ use $p_C\ge1/2-2\varepsilon_z$, so
$\lambda p_B-\beta p_Bp_C\le-\lambda p_B+2\beta\varepsilon_z$.

By \eqref{eq:clip} for the original colors,
$K=\sum_i u_i+\sum_z w_z\gg\Lambda$. Thus
$\mathbb E Z\le O(L)-c_\beta K$. The independent bounded increments
have total variance $O(K)$, since a light trial moves with probability
$O(1/M)$, while a mobile's contribution differs from $e_b$ with
probability $1-F_\beta(p_b)\le(1+\beta)w_z$. Bernstein's inequality
\cite{BLM}*{Corollary 2.11} gives
$\Pr(Z>0)\le e^{-c_\beta' K}$. Take a union bound over the $O(r^4)$
chambers and three colors, choosing one eligible $y$ per chamber and
color since $U$ is constant there.
\end{proof}

\section{Inserting a point into a feasible matching}\label{sec:feasible}

Fix a balanced omission $p$ and give $p$ a fourth color. How many
rainbow Tverberg partitions can we obtain by putting $p$ back into
a feasible matching?

The triangles of a feasible matching intersect in a polygon.
When \emph{all} rainbow triangles of the three original colors have a common interior
point, Na \cite{NaPlane}*{Lemmas 5.4--5.7} uses this polygon and
the positive insertions below to construct Tverberg partitions.
Na \cite{NaPlane}*{Remark 5.8} also explains how the degree argument
of Matou\v{s}ek, Tancer and Wagner \cite{MTW}*{Lemmas 9 and 11}
gives at least $S$ rainbow partitions in this case.

We count the insertions with signs. This gives exactly $S$ rainbow
partitions in the case above. More generally, the count allows us
to estimate the loss when some matchings are infeasible. We will
use the resulting inequality in \cref{prop:feasible} and an exact
formula in \cref{sec:loss}. For a related signed count in the case of three
parts in $\R^3$, see Na \cite{Na}*{Section 7}.

\subsection{Counting the insertions.}

Let $K$ be the intersection of the closed triangles of a feasible
matching. This is a convex polygon with nonempty interior. As we
traverse its boundary counterclockwise, each edge follows a side of
a row in the direction of its test. Label the edge by the opposite
vertex $z$ of this row. At a corner $x$, either two sides of one
row meet at a vertex or two sides of different rows cross properly.
All other rows contain $x$ in their interiors. Write $u,v$ for the
incoming and outgoing sides, directed as above, and $z_1,z_2$ for
their respective labels.

Each face gives us a possible block containing $p$.
\begin{itemize}
\item If $p\in K$, take $p$ as a singleton.
\item If $pz$ meets the edge labeled by $z$, take $pz$ and the
opposite side of its row as the two supports.
\item If $pz_1z_2$ contains $x$ in its interior, take this triangle
and leave either the singleton $x$ or the two supports at $x$.
\end{itemize}
Keep all the remaining rows. Give the first two insertions sign
$+1$, and the last the sign of $D_x=\det(z_1-x,z_2-x)$. General
position rules out endpoint hits and zero determinants. Write
$E(K)$ for the number of edge insertions and $C_+(K),C_-(K)$ for the numbers
of corner insertions of the two signs.

Imagine standing at $y\in\partial K$ and looking away from the
opposite vertex, in the direction $y-z$. At a corner rotate from
$x-z_1$ to $x-z_2$ by the shorter turn. Each time we look directly
at $p$ we obtain an insertion. Indeed, on an edge this means that
$y\in pz$, while at a corner it means that $p-x$ is a positive
linear combination of $x-z_1$ and $x-z_2$. See \cref{fig:turn}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,scale=1.01]
  \begin{scope}
    \coordinate (p) at (1.36,-1.36);
    \coordinate (a) at (-.40,1.80);
    \coordinate (b) at (-2,.40);
    \fill[black!12] (0,0)--(0,.81)--(-.69,.78)--(-1.17,.39)--(-.90,0)--cycle;
    \draw[thin] (0,.81)--(-.69,.78)--(-1.17,.39)--(-.90,0);
    \node at (-.54,.4) {$K$};
    \draw[densely dashed] (-1.43,0)--(1,0) (0,-1)--(0,1.6);
    \draw (p)--(a)--(b)--cycle;
    \draw[very thick,->] (-.90,0)--(0,0) node[pos=.63,below] {$u$};
    \draw[very thick,->] (0,0)--(0,.81) node[pos=.34,right] {$v$};
    \fill (0,0) circle (1.45pt) node[below right] {$x$}
          (a) circle (1.45pt) node[above left=-1pt] {$z_1$}
          (b) circle (1.45pt) node[left] {$z_2$}
          (p) circle (1.45pt) node[right] {$p$};
  \end{scope}
  \begin{scope}[shift={(4.24,.35)}]
    \draw[black!40] (0,0) circle (1.39);
    \fill[black!12] (0,0)--(282.529:1.39) arc (282.529:348.69:1.39)--cycle;
    \foreach \a/\lab/\pos in {282.529/{x-z_1}/below,348.69/{x-z_2}/right}{
       \draw[->] (0,0)--(\a:1.53) node[\pos,inner sep=2pt] {$\lab$};
    }
    \draw[thick,->] (282.529:.96) arc (282.529:348.69:.96);
    \draw[dashed,->] (0,0)--(315:1.68) node[below right=-2pt] {$p-x$};
    \fill (0,0) circle (1.45pt);
  \end{scope}
  \begin{scope}[shift={(9.65,.20)}]
    \fill[black!12] (-1.83,0) rectangle (0,1.49);
    \draw[->] (-1.98,0)--(1.93,0) node[right] {$u$};
    \draw[->] (0,-1.66)--(0,1.66) node[above] {$v$};
    \draw[densely dashed,->] (-1.30,1.03)--(1.625,-1.2875);
    \draw[very thick] (-.52,-1.31)--(1.55,.56);
    \fill (-.52,-1.31) circle (1.45pt) node[left] {$z_2$}
          (1.55,.56) circle (1.45pt) node[above] {$z_1$}
          (-1.30,1.03) circle (1.45pt) node[left] {$y$}
          (0,0) circle (1.45pt) node[above right] {$x$};
  \end{scope}
\end{tikzpicture}
\caption{The short turn from $x-z_1$ to $x-z_2$ passes $p-x$
counterclockwise. The right panel shows a lost turn. From any $y$ in
the open shaded wedge the ray through $x$ crosses $z_1z_2$ between
its endpoints.}
\label{fig:turn}
\end{figure}

For an edge $e$ let $\alpha_e(y)\in(0,\pi)$ be the counterclockwise
angle from its direction to $z-y$. At $x$ let $\theta$ be the left turn
from $u$ to $v$. Following the tangent and accounting for the change of
$\alpha$ gives the turn
\begin{equation}\label{eq:four}
        \Theta_x=\theta+\alpha_v(x)-\alpha_u(x)\in(-\pi,2\pi).
\end{equation}
With these turns the total rotation is $2\pi$, since the changes of $\alpha$
on edges and at corners telescope. Taking the shorter turn subtracts
$2\pi$ just when $\Theta_x>\pi$. We say that we
\emph{lose a turn} at each such corner. If $L(K)$ is their number, then
\begin{equation}\label{eq:insertions}
       \mathbf{1}_{p\in K}+E(K)+C_+(K)-C_-(K)=1-L(K).
\end{equation}
Indeed the direction $p-y$ itself makes $\mathbf{1}_{p\in K}$ turns.
Count the signed crossings of zero by the angle from $p-y$ to $y-z$,
modulo $2\pi$. Each edge hit counts positively, since
$z$ is to the left of the edge and $p$ to its right, so $y-z$ turns
counterclockwise and $p-y$ clockwise at the hit. At $x$ the direction
$p-x$ is fixed and the shorter turn has the sign of $D_x$.

If $L(K)=0$, we can therefore choose a positive insertion. We can
recover the matching from the resulting partition, even if the
block of $p$ repeats a color. For a singleton $p$, simply delete it.
For a segment $pz$,
return $z$ to the other segment. For a triangle through $p$, replace $p$
by the singleton if present. Otherwise orient the two supports by their
tests, order them to turn left and assign the two partners of $p$ in the
unique order giving $D_x>0$. When the two partners have different colors,
the missing colors of the two supports identify the assignment even
if we allow both signs.

\subsection{Lost turns and the total count.}\label{sec:positive}

\emph{When do we lose a turn?} Consider the closed wedge on which the
two tests of $u,v$ are nonnegative. We claim that we lose a turn at
$x$ precisely when the function
\[
                  y\longmapsto\det(z_1-y,z_2-y)
\]
attains a strictly negative maximum on this wedge, uniquely at $x$.

Indeed, use $x$ as the origin and the directed sides $u,v$ as a basis.
Write $y=(X,Y)$, $z_1=(a,b)$ and $z_2=(-c,-t)$ with $b,c>0$.
Up to a positive factor the determinant on the wedge is
\[
       bc-at+(b+t)X-(a+c)Y,\qquad X\le0,\quad Y\ge0.
\]
The stated maximum requires $at>bc$ and $a+c,b+t>0$, equivalently
$at>bc$ and $a,t>0$. These are exactly the conditions for
$\Theta_x>\pi$. Indeed such a turn has negative sine and requires
$\alpha_u(x)<\theta$, $\alpha_v(x)>\pi-\theta$, giving the three
inequalities. Conversely $a,t>0$ give the two angle bounds, hence
$\Theta_x>0$ by \eqref{eq:four}, and $at>bc$ gives negative sine.

Thus a lost turn is a crossing, since at a vertex $z_1-x$ points
along $v$. Every ray from the open wedge through $x$ then continues
through the open segment $z_1z_2$. Indeed,
when $X<0<Y$, the vector $(-X,-Y)$ is a positive linear combination
of $(a,b)$ and $(-c,-t)$ by the inequalities above.

\emph{The order of the supports.} Call a pair \emph{extendible} if
some label of the missing color completes it to a negatively oriented
triangle. At a crossing call the supports \emph{consecutive} if the
board of $v$ immediately follows that of $u$ in the cycle $AB,BC,CA$.
When the boards are distinct but in reverse cyclic order,
\emph{both} supports are extendible. Indeed the tail of $v$ is to
the right of $u$ and the head of $u$ to the right of $v$,
each of the required color. At a lost turn the same holds for two
supports on one board, using $z_2$ and $z_1$ instead, since $a,t>0$.

Thus, when all rainbow triangles are positive, every lost turn has
consecutive supports, say $u$ on $CA$ and $v$ on $AB$. The pair
$z_1z_2$ is then a $BC$ test, incompatible with the two supports.
Conversely at any crossing with different missing colors in this
setting, $D_x<0$ suffices to lose a turn. Indeed $z_1z_2$ passes
at the head of $u$ and the tail of $v$, both of color $A$. Its test
therefore decreases along both boundary rays into the wedge.

\emph{Cancellation.} Sum \eqref{eq:insertions} over the $S-H_p$ feasible matchings.
Write $L$ for the total number of lost turns. Call a matching
\emph{closed} if its row hulls meet, allowing negative orientations.
Let $J$ count negative rows in closed matchings, with multiplicity.
We claim
\begin{equation}\label{eq:sum-turns}
               T-R_p\ge S-H_p-L-6J .
\end{equation}

By the inverse above, each rainbow partition occurs at most once
among the insertions, even allowing both signs. Any other insertion
has two partners of $p$ of the same color at a crossing. Exchange
these partners between their rows. If both new rows are positive,
the same crossing is a corner with the same ordered supports, and
the two contributions cancel since the exchange reverses $D_x$.

Otherwise the exchange gives a closed matching with a negative row
incident to the corner. Indeed, both new triangles still contain
the crossing, and all untouched rows contain it in their interiors.
The two active sides still bound a wedge with nonempty interior.
Specifying the corner of this new intersection recovers the two rows
and undoes the exchange. Each negative row is incident to at most
six corners, two per side by convexity. This bounds the uncanceled
contribution by $6J$ and proves \eqref{eq:sum-turns}.

\emph{The exact count.} If all rainbow triangles are positive, let
$L_p$ count the lost turns for which $pz_1z_2$ covers $x$. Then
\begin{equation}\label{eq:uniform}
                 T-R_p=S-H_p-L+2L_p .
\end{equation}
Indeed, $J=0$, and the negative rainbow insertions are precisely
the $L_p$ insertions identified above. Each contributes $-1$ to
the signed count and $1$ to the number of rainbow partitions.
Moreover, every rainbow partition arises by insertion. After removing
the unchanged rainbow rows, the colors missing from the defining
blocks disjoint from $p$ are exactly the colors of the partners of
$p$, by balance. Return the partners by missing color. The rejoined
triangles contain the meeting point, and a small move into the active
half-planes makes all containments strict.

In particular, suppose all rainbow triangles have a common interior
point. Their orientation is constant, since changing a single vertex
preserves the side of the opposite line containing the common point.
Name the colors so all are positive. Then $H_p=L=0$, since all tests
pass at the same point. By \eqref{eq:uniform} there are \emph{exactly}
$S$ rainbow partitions for every placement of $p$ preserving general
position. The count is over all matchings. The inverse for positive insertions alone would allow a
repeated color in the block of $p$.

\subsection{Counting extendible pairs.}

To bound the two error terms in \eqref{eq:sum-turns}, we first
estimate how many initial pairs are extendible. We give the argument
in a form that will also be useful in \cref{sec:expose,sec:insert}.
For a fixed balanced omission, use the three classes after deleting
$p$. In a full coloring determine extendibility and cleanliness
before omitting any $p\in A$. In both cases suppose $s=o(r)$ pairs
fail at $q$. An \emph{input} consists of an allowed omission and an
infeasible matching. Let $\nu$ be the number of allowed omissions
and $I$ the number of inputs. Thus $I=H_p$ for a fixed omission and
$I=r\bar H$ in a full coloring.

Write $f+z$ for the triangle obtained by adjoining $z$ to a pair $f$.
By arc order each row contains at most one initial pair, and every
negative row contains one. Name the colors cyclically so that an
initial pair $f=b_0c_0$ lies on $BC$. Use $q$ as the origin and take
the basis $b_0-q,c_0-q$, whose determinant is negative. Each $a\in A$
has positive coordinates by the two other tests. For a clean label
$z$ in $B$ or $C$, the triangle $f+z$ covers $q$ by the two-color
rule, so both coordinates of $z$ are negative. Call the sum of
the coordinates the \emph{height} $\lambda_f$. It equals one on the
line of $f$, and $\ell_f$ is a positive multiple of $\lambda_f-1$.
Thus $f+a$ is negative precisely when $0<\lambda_f(a)<1$.

For a fixed omission, each surviving pair occurs with probability
$1/(r-1)$ in a uniform matching. Two distinct pairs occur together
with probability at most $1/((r-1)(r-2))$, by the two independent
bijections. On different boards this probability is exactly
$1/(r-1)^2$ by indexing with the common color.

Suppose $j$ initial pairs are extendible. Among the $\nu S$ choices
of omission and matching, each such $f$ occurs
$(1+O(1/r))\nu S/(r-1)$ times. Condition on its occurrence.
Let $m$ count the matched initial pairs, so $\mathbb E(m-1)=O(s/r)$.
Let $a_*$ minimize $\lambda_f$ among labels of the missing color,
before omission in the full case. It is unique by nonparallelism.
Except with probability $O((s+1)/r)$, we have $m=1$
and $a_*$ has two clean partners in another row. Indeed, in the full
setting the omission is uniform among the allowed labels off $f$.
The probability of omitting $a_*$ is therefore $O(1/r)$. Given its
survival, it joins $f$ with probability $1/(r-1)$. Otherwise each
partner is uniform among the remaining choices for the given omission,
and at most $2s$ labels are incident to initial pairs.

Outside these exceptions the two rows are disjoint even as closed
triangles. The maximum height in the row of $a_*$ is
$\lambda_f(a_*)$, strictly below both one and the height of the
partner of $f$. These inputs are disjoint over $f$, so
\begin{equation}\label{eq:extensions}
    I\ge \bigl(1-O((s+1)/r)\bigr)\frac{j\nu S}{r-1}.
\end{equation}
Even if we count each exceptional matching once per matched initial
pair, the total cost is $O((s+1)I/r)$. Indeed, conditionally on $f$,
the expected cost is at most the exception probability plus
$\mathbb E(m-1)$. Sum over $f$ and use \eqref{eq:extensions}. In
particular this bounds the total number of occurrences of extendible
initial pairs in closed matchings.

\subsection{Splitting a row at a certificate.}

A minimal incompatible family of strict tests consists of three tests by Helly's theorem \cite{Helly} and nonparallelism. Call it a \emph{certificate}. For any ordering $f,u,v$ of its tests put $x$ at the intersection of the lines of $u,v$. Then
\begin{equation}\label{eq:certificate}
    \ell_f+\alpha\ell_u+\gamma\ell_v\equiv\ell_f(x)\le0,\qquad \alpha,\gamma>0 .
\end{equation}
Indeed $\ell_f$ decreases strictly on both boundary rays of the weakly passing wedge of $u,v$, since nonparallelism rules out a constant value along either ray and an increase would let us pass all three tests at some interior point. Resolving its gradient gives the identity. Conversely the identity certifies incompatibility. For disjoint pairs the constant is strictly negative by nonconcurrence.

\emph{What do we keep at a corner?} At a lost turn with consecutive
supports, we have a certificate consisting of these two supports
and the pair of opposite vertices. In \cref{sec:expose} we will
see the same picture by pushing the intersection of the other rows
toward a failed test $f$. In either direction keep $f$ and the defining
blocks at $x$. We call this a \emph{display} and allow two cases.
\begin{itemize}
\item At a crossing, $f$ and the two supports form a certificate on disjoint pairs, one per board. The supports cross properly at $x$. Here $f$ need not be initial.
\item At a site, $f$ is an extendible initial pair and $x$ is the lowest label of the missing color in the height of $f$.
\end{itemize}
For fixed $p$ use the surviving classes. For a full coloring use the original classes and allow every omission in $A$ off the display.

A \emph{source} consists of the omission, the display and a rainbow matching $\mathcal M$ of the remaining labels. We can turn a source back into a matching by \emph{splitting} one residual row $\tau=abc$ among the displayed blocks. For $f$ on $BC$ this reads
\[
\begin{array}{rcll}
   f,\ u,\ v\,;\ abc &\longleftrightarrow& f+a,\ u+b,\ v+c & (u\text{ on }CA,\ v\text{ on }AB),\\
   f,\ x\,;\ abc &\longleftrightarrow& f+a,\ x+b+c & (x\text{ a site in }A).
\end{array}
\]
We have $r-3$ choices of row to split at a crossing and $r-2$ at a
site. The next lemma shows that the resulting matching determines the source up to
bounded multiplicity, even if a few residual rows fail to pass at $x$.
Call each such row a \emph{defect}. Write $U_j$ for the set of
sources with at most $j$ defects.

\emph{Recognizing a bounded list.} We use a counting argument based on
Clarkson--Shor sampling \cite{CS}. Compare Mulmuley's argument for
linear programming \cite{Mul}, as presented by Matou\v{s}ek
\cite{Viol}*{proof of Theorem 2.3(i)}.
Suppose a fixed rule reads any subset of $n$ entries and reports at most
$b$ answers. How many different answers can we force by prescribing
inclusion or exclusion of at most $t$ entries? At most $2^t b$,
since each such answer appears on at least $2^{n-t}$ subsets.

\begin{lemma}\label[lemma]{lem:source}
For any fixed $j\ge0$, the number of sources in $U_j$ with a given
omission $p$ is $O_j(H_p/r)$. If we require the display to contain
prescribed pairs, we may replace $H_p$ by the number of infeasible
matchings containing those pairs.
\end{lemma}

\begin{proof}
Split any \emph{fully clean} row $\tau$ of $\mathcal M$, meaning that
all three labels are clean. There are $r-O(s+1)$ such choices.
Two tests $u,v$ make $x$ the unique maximizer of $\ell_f$ on their
weak passing wedge, with maximum negative. At a crossing take the
supports. At a site take the two sides incident to $x$ in its new
row. The row passes at $q$, so the wedge opens toward the two clean
partners. Both have negative height while $0<\lambda_f(x)<1$. Thus the
resulting matching is infeasible and retains every displayed pair.

Given the resulting matching, read any subset of its tests. If the
weak system is incompatible, report a Helly witness. For each test
$g$ in this witness remove $g$ from the subset and let $M$ be the
supremum of $\ell_g$ subject to the remaining weak tests. Report
at most three of these tests giving the same supremum. If the
remaining weak tests are incompatible, use a Helly witness for
infeasibility and put $M=-\infty$. Otherwise $M\le0$ by
incompatibility, and we apply Helly again, adjoining the open
half-plane $\ell_g>M$. Resolve all choices by label order. In all, we report
at most twelve tests.

Force the report to include $f,u,v$ by prescribing these three tests,
excluding all other tests of the split rows and all tests of defective
rows left in place. Indeed $f,u,v$ are incompatible even weakly,
while all included tests except $f$ hold weakly at $x$. Thus the
first witness must contain $f$. The bound for $\ell_f$ requires
both $u,v$, the only tests tight at $x$. With at most one tight
test a short move could increase $\ell_f$ by nonparallelism.

We prescribed at most $9+3j$ entries, so only $O_j(1)$ tests can
appear in this way. Hence there are only $O_j(1)$ possibilities for
$f$ and the two lines determining $x$. This recovers the defining
blocks. Rejoining their partners with the partner of $f$ recovers
$\tau$ and the source. Dividing by the number of splits gives the
desired bound.
\end{proof}

\begin{proof}[Proof of \cref{prop:feasible}]
For a fixed omission, each negative row contains an extendible initial
pair. Thus \eqref{eq:extensions} and its exception bound give
$J\ll(s+1)H_p/r$. They also bound the number of lost turns with
an initial extendible support, since a row meets at most six corners.

Every other lost turn has consecutive supports. Otherwise both
supports are extendible by \cref{sec:positive}, so both pass at $q$.
Thus $q$ lies inside their wedge and the ray from $q$ through $x$
continues through $z_1z_2$. For supports on the same board this puts
the ray in the arc of their missing color. For reverse cyclic order,
$z_2z_1$ is a test passing at $q$, since $qz_2z_1$ covers $x$ and
$\det(z_2-x,z_1-x)>0$. The ray then meets passing segments on all three
boards. Both cases contradict arc order.

Now $z_1z_2$ is a test incompatible with the two supports by the
corner test. These three pairs give a crossing source in $U_0$.
Returning the partners by missing color recovers the matching and
corner, so \cref{lem:source} bounds these losses by $O(H_p/r)$.
Substituting in \eqref{eq:sum-turns} proves the proposition.

We have in fact bounded the total number of lost turns. Consequently,
all but $O((s+1)H_p/r)$ feasible matchings admit a reversible positive
insertion, changing at most two rows.
\end{proof}

\section{Exposing a failed pair and counting at a site}\label{sec:expose}

We now turn to the partitions with a repeated color. At a balanced site our aim is to find, on average, at least $2-o(1)$ such partitions for each infeasible matching. In a full coloring we have $r\bar H$ inputs and need a surplus over $\bar H$. Thus we can afford to group together about $r$ inputs giving the same source.

Consider either setting of \eqref{eq:extensions}, with $s=o(r)$. Each of the $I$ inputs contains a matched initial pair, since otherwise the matching would pass at $q$. We call an input together with a choice of such a pair $f$ an \emph{incidence}. Remove the row of $f$ and push the common point of the other rows as far as possible toward the passing side of $f$. We call this \emph{exposing} $f$.

Why should the remaining triangles have a common point? If they did not, we could exchange an endpoint of $f$ with almost any label of its color and still have an infeasible matching. We first show that this happens for very few incidences.

\subsection{The highest point.}\label{sec:highest}

\emph{Which tests are compulsory?} Fix the omission. Consider a family of matchings in which membership is certified by the presence of a bounded number of specified pairs. We may require every matched initial pair to have both endpoints in every such certificate, at the cost of an $O(s/r)$ fraction of the matchings.

Indeed, suppose an endpoint of a matched initial pair lies outside some certificate. Exchange that endpoint with its classmate in any of the $r-O(1)$ rows disjoint from the certificate and the pair. The certificate survives. Given the resulting matching, specifying the initial pair and the exchanged endpoint in at most $2s$ ways recovers the exchange by \cref{sec:swap}. This bounds even the number of offending incidences. Discarding the affected matchings costs only boundedly many more incidences per matching, since the remaining pairs use labels of a fixed certificate. The same argument works with a prescribed row set aside, counting initial pairs outside it.

Apply this observation to the infeasible matchings using the certificates of \cref{sec:feasible}, and sum over the allowed omissions. Also discard the exceptions in the proof of \eqref{eq:extensions}. The cost is $O((s+1)I/r)$ incidences, and there are $O(I)$ incidences altogether. If a matched initial pair is extendible, it is now the only matched initial pair, and the lowest label of its missing color has clean partners in a different row.

Suppose no matched initial pair is extendible. Every row is then positively oriented. We claim that every certificate uses three different rows. Otherwise two tests of one row belong to the certificate, and the third test $e$ is nonpositive throughout that triangle, by continuity from its interior. If $e$ were initial, nonextendibility would make $e$ pass at the vertex whose color is missing from $e$. Thus $e$ passes at $q$, so the triangle must contain an initial pair, say $b_0c_0$.

In the coordinates for $b_0c_0$ from \cref{sec:feasible}, every $A$ label has positive coordinates and height greater than one. Let $a$ be the $A$ label in the row of $e$. Since this row is positive, $\ell_e(a)\ge0$. By affineness $e$ still passes where the segment $qa$ crosses $b_0c_0$, a contradiction.

In this case each certificate contains every matched initial pair, since it contains both endpoints and uses only one test per row. In the extendible case the sole matched initial pair must also belong to every certificate, as all other tests pass at $q$.

\emph{Where does the motion stop?} Name the colors cyclically so that $f=b_0c_0$ is on $BC$, regardless of which class, if any, is enlarged. Write $\lambda_f$ for its height and $a_*$ for the lowest $A$ label. Remove the row of $f$. The remaining triangles have a common interior point, or a certificate would miss $f$. Their intersection has a unique highest point $x$ by nonparallelism.

If $f$ is extendible, the row of $a_*$ gives $\lambda_f(x)\le \lambda_f(a_*)<1$, with equality in the first bound possible only at $a_*$. Otherwise a certificate uses only $f$ of its row, so no interior point passes $f$. Thus $\lambda_f(x)<1<\lambda_f(a_*)$, since equality at one is precluded by noncollinearity or nonconcurrence.

Either $x=a_*$ or $x$ lies below every $A$ label. In the latter case $x$ cannot be a single row's vertex, since motion toward its $A$ vertex increases height and the other constraints are slack. Two sides $u,v$ cross properly at $x$. Strict descent along both boundary rays gives a certificate $f,u,v$ by \eqref{eq:certificate}. Order the supports to turn left. Height increases along $u$ and decreases along $v$, so the tail of $u$ and head of $v$ are outside $A$.

\emph{Which sides meet?} We claim $u=c_1a_1$ and $v=a_2b_2$. Suppose first that $f$ is the only matched initial pair. Then $q$ is interior to the intersection, so $\lambda_f(x)>0$. At height $\lambda_f(x)$ the two weak support inequalities give opposite rays from $x$. The segment from $q$ to the $A$ vertex of each supporting row meets this level in the interior of the corresponding ray. Thus $x$ lies between these two hits, so the ray $qx$ lies in the $A$ sector. No passing $BC$ segment meets this sector. Also, $x$ has positive coordinates and height less than one, giving
\[
                  x\in Q_f=\operatorname{int}\operatorname{conv}\{q,b_0,c_0\}.
\]
The assertions about the ray and $Q_f$ also hold at a site, where $x=a_*$.

Otherwise some support is initial and no matched initial pair is extendible. If both supports were on $BC$, all three tests would pass at any clean $A$ label, a contradiction. If just one were on $BC$, the supports would be in reverse cyclic order and hence both extendible by \cref{sec:positive}, again impossible. This proves the claim. In particular, all matched initial pairs are on different boards.

\subsection{Rejoining the partners.}\label{sec:partners}

We now reverse the split of \cref{lem:source}. Combine the partner of $f$
and those of the defining blocks into a single row $\tau$. Every
other residual row passes at $x$ by general position and at $q$ by the
certificate property. The source and the designation of $\tau$
recover the incidence. If $\tau$ is defective, it is the only defect and thus identifies itself,
so these exceptions cost only $O(I/r)$ incidences by \cref{lem:source}
with $j=1$. Henceforth we have a source in $U_0$.

We need partners for $f$ and, in \cref{sec:gap}, many passing
partners for every label. Two exchanges will let us impose these
conditions. In each case we count on the whole set of sources with
a bounded number of defects, before any other exclusions.

\emph{Controlling a prescribed slot.} Fix any display $E$. Let $n_j(E)$
count its sources in $U_j$, including all allowed omissions off $E$.
Thus $\sum_E n_j(E)\ll I/r$ for $0\le j\le2$. Erase one color as
in \cref{sec:swap}, including the omission slot if this color can be
omitted. From the remaining data specify at most $m(E)$ choices of
a label and a slot. Then
\begin{equation}\label{eq:slots}
 r\cdot\#\{\text{sources in $U_0$ at $E$ realizing a specified choice}\}
             \ll m(E)n_2(E).
\end{equation}
Indeed exchange the specified occupant with any of the $r-O(1)$
slots. The result lies in $U_2$ and still shows the same choices
after erasure. Naming the original choice undoes the exchange.

\emph{Changing a pair.} We also need to bound the number of ways to
make one test fail at $x$. Restrict to displays obtained by exposure, still
allowing all their sources in $U_j$. For each $w$ and each other color list at most $b$
partners $t$ of that color, independently of display and omission.
Whenever such a pair $wt$ occurs in a residual row or as a displayed block,
count each $z\ne t$ of the color of $t$ off the display for which
$wz$ fails at $x$. Allow the omission in the full setting. For a
displayed pair require $z$ clean. We claim that on these displays
\begin{equation}\label{eq:change}
     \sum_{\text{sources in }U_j}
        \#\{(w,t,z)\text{ as above}\}\ll_j bI/r.
\end{equation}

Split a fully clean row avoiding $w,t,z$ in $r-O(s+1)$ ways,
then exchange $t,z$. We show that the resulting matching is infeasible and that the row receiving $z$ can be recovered up to bounded multiplicity. Use the report in the proof of \cref{lem:source}. Prescribe the tests indicated below and exclude all others on the split, exchanged or defective rows. Every test
outside these rows passes at $x$. We prescribe at most $3(j+5)$
inclusions and exclusions, so over all these choices only boundedly many tests can be reported.

\emph{Residual row.} Prescribe the three tests certifying the split. The report
recovers $x$ up to bounded multiplicity. Only boundedly many rows fail there, including the row of $wz$.

\emph{The pair $f$.} Again name the colors cyclically so that $f$ lies on $BC$.
At a site such a change is impossible, since
$f+z$ covers $q$ and hence all of $Q_f$. At a crossing prescribe $wz$ and the supports. Every $A$ label completes $wz$ positively by testing at $q$, since $wt$ is initial and $z$ is clean. Thus $wz$ passes at the head of $u$ and the tail of $v$. Since it fails at $x$, its test decreases from $x$ on both boundary rays. The three prescribed tests are therefore incompatible even weakly, and every witness must include $wz$.

\emph{A support.} Prescribe $f$, the other support and the changed row
$wzc$. The new row passes at $q$, since both $z$ and $c$ are clean. Its triangle lies in the weak passing half-plane of $wt$, touching its boundary only at $w$. Indeed, for $x=(1-\alpha)w+\alpha t$,
\[
                 \ell_{wz}(x)=-\alpha\ell_{wt}(z)
\]
in either test order, so $\ell_{wt}(z)>0$. Also $wtc$ is positive by testing at $q$ or by nonextendibility of an initial support.

Intersecting the new triangle with the other support's weak passing
half-plane leaves a compact subset of the old wedge missing $x$.
Thus even without $f$ we have $\sup\ell_f<\ell_f(x)<0$, including
the empty case. If the first Helly witness misses the changed row, it must contain $f$.
The reported tests for its bound must then use that row, since
every other included test apart from $f$ holds at $x$.

In each case choose $w,z$ in the identified row and $t$ among its at most $b$ possibilities. Undo the exchange, even if $t$ is now the omission. The proof of \cref{lem:source} recovers the source and the designated split up to bounded multiplicity. Dividing by the number of splits proves \eqref{eq:change}.

\emph{Two applications.} Taking $b=r$ in $U_0$ gives $\sum D(x)\ll I$, over these sources, ignoring
a site label and excluding $p$ only for a fixed omission. Indeed tests incident to the display cost $O(r)$
per source and each failure off it is counted with an
endpoint $w$ that cannot be omitted, taking $t$ to be its partner in the residual row on that board.

For each such display $E$ put on a list $L(E)$ the labels incident to an initial pair, any $O(s+1)$ prescribed
labels depending only on $E$, and all substitutes counted above on $f$.
Take the list empty for other displays. Listing just the initial partners in \eqref{eq:change}, with $b=s$ and $j=2$, gives
\begin{equation}\label{eq:lists}
                       \sum_E |L(E)|n_2(E)\ll (s+1)I/r .
\end{equation}

Thus we may require $\tau$ to avoid the list at a cost of
$O((s+1)I/r)$ incidences, since each listed label belongs to at most
one residual row. Now $\tau$ passes at $q$ too. In summary, outside
$O((s+1)I/r)$ inputs, every matched initial pair gives a display
with all residual rows passing at both $q$ and $x$. At a balanced
site we use the designation. In a full coloring we forget it.

\subsection{At a balanced site.}\label{sec:balanced}

Suppose $q=p$. Write $R_p=R^{(1)}+R^{(2)}+R^{(3)}$, where $R^{(i)}$ counts the partitions with a repetition in which the block of $p$ has size $i$. Let $s_A,s_B,s_C$ count the initial pairs on the boards missing $A,B,C$, respectively, and put
\[
                    U=s_A s_B+s_B s_C+s_C s_A .
\]
Thus $U$ counts choices of two initial pairs on different boards.

In a matching take a row $f+a$ with $f$ initial on $BC$ and $a\in A$,
naming colors cyclically. Follow $pa$ until reaching $a$ or $f$,
excluding that last point. A \emph{witness} is this row together
with a matched pair $g$ of a different row on $AB$ or $CA$ failing
somewhere on this path, possibly at $p$ itself. Let $\mathcal W$ denote the set of matchings with at least one witness, whether feasible or not.

\begin{proposition}\label[proposition]{prop:site}
At a sparse balanced site let $H_{p,2}$ count infeasible matchings
with exactly two initial pairs. Then
\[
  \min\{R_p-H_p,T-S\}\ge
   (1-O(s/r))\max\{|\mathcal W|+H_{p,2},H_p+UW\}.
\]
Also $R^{(3)}\ge H_p-O(sR_p/r)$ and $H_p+R_p\le 7(T-S)$ for all sufficiently large $r$.
\end{proposition}

To see the two contributions to $R_p$, consider a retained infeasible matching with just one initial pair. Following the ray from $p$ to its partner will give a segment through $p$. Exposing the pair instead will give a triangle through $p$.

\emph{An exit rule.} Here and in \cref{sec:insert} we use $X,Y,Z$ as local names for the three colors in cyclic order. Assume arc order at $o$ and let $f$ on $YZ$ fail at both $o$ and $w\ne o$. Suppose the ray $ow$ exits a rainbow triangle passing at $o$ through the interior of a side $F$ at or beyond $w$. We can give its opposite label $z$ to $f$ if
\begin{itemize}
\item $F$ contains an $X$ label, so the color of $z$ occurs on $f$, and
\item substituting $z$ for its classmate in $f$ gives a passing pair at $o,w$.
\end{itemize}
Indeed $f+z$ covers $o$ by the two-color rule. The two interclass tests keep their signs on $ow$, and the ray misses the same-color side since the sector of $F$ misses the arc of that color. Thus $f+z$ covers $w$. An exit at $w$ leaves the segment $F$. An exit beyond $w$ leaves a triangle $F+o$ covering $w$ if $o$ is available.

In the $X$ sector it suffices to check the substitution at $o$. Indeed $F$ necessarily meets $X$, and the short sector of $f$ contains the entire $X$ arc. Thus while $f$ fails we are inside the triangle spanned by $o$ and $f$, and at a tie we meet the open segment $f$.

\begin{proof}[Proof of \cref{prop:site}]
If $s=0$ then $U=H_p=|\mathcal W|=0$ and \cref{prop:feasible} suffices. Assume $s\ge1$.

All retained infeasible matchings have a witness. Initial pairs on
different boards witness one another at $p$. With a sole initial pair,
the highest point of the other rows lies strictly below both height
one and $a$. So the path leaves those rows, necessarily through a
side meeting $A$ by arc order.

\emph{Stopping at the first failure.} Except in $O(s|\mathcal W|/r)$ matchings
every matched initial pair belongs to every witness, by the exchange
of \cref{sec:highest}. Indeed, any matched initial pair other than $f$ and $g$ has an endpoint outside both the prescribed row and $g$. Thus either there is one
initial pair or there are two, and in the latter case no initially
passing pair can witness either row.

We make one further count before these exclusions. Fix a candidate row $f+a$ and the matching on just one of the boards $AB,CA$ among the remaining rows. This determines whether there is a witness on that board and, if so, which pair witnesses first, breaking ties at $p$ by labels. Over all completions of these data the opposite label of that pair is uniform among $r-2$ choices. We may require it clean at a further cost $O(s|\mathcal W|/r)$,
since the number of witnessing rows summed over all matchings is
$O(|\mathcal W|)$ by the same exchange, counting even exceptional incidences. We impose this requirement on each board before comparing the two first contacts.

For each remaining matching in $\mathcal W$, choose a witnessing row $f+a$. Stop at the first contact on either board and write $g$ for the corresponding pair. If $g$ already fails
at $p$, exchange the partners of $f$ and $g$, both clean by symmetry, and take $p$
alone. The two new triangles cover $p$ by the two-color rule.
Otherwise the first contact is in the interior of a unique side $g$ by general position. Take $pa,g$ as supports and give the opposite label of $g$ to $f$ by the exit rule. In both cases keep all untouched rows.
Each triangle with a repeated color identifies its initial pair. For a singleton, exchange the two remaining labels of these triangles once more. For a segment, return $a$ to $f$ and the extra label of its triangle to $g$. Thus we recover the matching, giving
\begin{equation}\label{eq:site-counts}
                  R^{(1)}+R^{(2)}\ge(1-O(s/r))|\mathcal W| .
\end{equation}

\emph{A triangle through $p$.} Let $\mathcal I$ consist of the
retained infeasible matchings from \cref{sec:partners} satisfying
the witness conditions above. Thus $\mathcal I\subseteq\mathcal W$ and
\[
       H_p-|\mathcal I|\ll (s/r)(H_p+|\mathcal W|).
\]
It follows that $H_p\ll|\mathcal W|$ and the loss is
$O(s|\mathcal W|/r)$.

Expose each matched initial pair $f$ in turn. Name its board $BC$
and write $\tau=ijt$ for the designated residual row in $A,B,C$ order.
The ray $px$ exits $\tau$ beyond $x$, through the interior of a side
$F$ by general position. We claim $F$ meets $A$.

This holds at a site or for a sole initial pair since $px$ is in the
$A$ sector. Otherwise write $u$ on $CA$ and $v$ on $AB$ for the
supports, reflecting so $u$ is initial. Read directions at $p$ in
order $C,A,B$. The passing support $v$ puts the direction of $x$ after that of $t$. Also $pj$
meets $u$ before $j$ by nonextendibility, since $j$ was its partner.
At the hit $v$ still passes, since otherwise it would witness the
row $u+j$ and miss $f$ (equality is excluded by nonconcurrence).
Thus the hit precedes $x$ on $u$, since $v$ cuts off $u$ toward $A$.
Angular order runs backward along the failed $u$, so the direction of $x$ precedes that of $j$. Hence the ray misses the passing side $jt$.

Apply the exit rule with $o=p,w=x$. The opposite $z$ of $F$ avoids the list by \cref{sec:partners}, so the substitution passes at $p$ and at a crossing also at $x$. This gives $F+p$ and $f+z$. Keep the defining blocks and all unchanged residual rows. The unique repeated triangle outside the block of $p$ identifies $f$ by its unique initial pair, hence also $z$. Replacing $p$ by $z$ recovers $\tau$. Splitting it among $f$ and the defining blocks recovers the entire incidence.

\emph{Adding the counts.} Let $\mathcal D$ consist of matchings
with exactly two initial pairs on different boards. Each of the $U$
choices occurs in $W$ matchings. A fraction $1-O(s/r)$ have both opposite labels clean and no other initial pair, by uniformity of the partners and the remaining rows. Thus $|\mathcal D|=(1-O(s/r))UW$. The singleton construction applies directly to these clean choices, giving $R^{(1)}\ge(1-O(s/r))UW$.

Each member of $\mathcal I$ gives a triangle through $p$, and each
member of $\mathcal I\cap\mathcal D$ gives a second. Hence
\[
 R^{(3)}\ge|\mathcal I|+|\mathcal I\cap\mathcal D|\ge H_p-O(sR_p/r)
\]
by \eqref{eq:site-counts}. Together with \cref{prop:feasible} this yields
\[
   \min\{R_p-H_p,T-S\}\ge |\mathcal W|+|\mathcal I\cap\mathcal D|-O(s|\mathcal W|/r).
\]
The intersection contains all but $O(s|\mathcal W|/r)$ of the $H_{p,2}$
matchings. Also $\mathcal I\cup\mathcal D\subseteq\mathcal W$, so the first two terms dominate
$|\mathcal I|+|\mathcal D|$. This proves the stated lower bound. In particular $H_p\le2(T-S)$ eventually, and \cref{prop:feasible} gives $R_p\le T-S+2H_p$, as desired.
\end{proof}

\section{Insertion in a full coloring}\label{sec:insert}

Suppose we have a sparse full coloring, with $A$ the class of size $r$. We will try to insert the omitted label $p\in A$ in each displayed block containing a label of $A$. There are two such blocks at a crossing and one at a site. We will show that each successful insertion gives a different Tverberg partition, even if we vary $p$. This will let us keep one success whenever possible and count the second successes toward the surplus.

The estimates hold for any choice of the enlarged class giving a sparse coloring. In \cref{sec:motion} we will choose this class so that few sources have both attempts fail.

\subsection{How much may we forget?}\label{sec:full}

Fix a total order on the pairs of labels. Consider all $I=r\bar H$ inputs, allowing every omission $p\in A$. Apply \cref{sec:highest,sec:partners} and in every remaining input expose the first matched initial pair $f$. Forget the designated row and keep each resulting source only once. The set $\mathcal S$ of distinct sources satisfies
\begin{equation}\label{eq:distinct}
             |\mathcal S|=(1+O((s+1)/r))\bar H .
\end{equation}
Indeed each source has at most $r-1$ designations and each designation recovers the input, giving the lower bound. Conversely, splitting any fully clean residual row of a source in
$\mathcal S$ gives an input determining the split. The first matched
initial pair is still $f$, since every new pair has a clean endpoint.
After removing its row the other triangles again have highest point
$x$. Indeed each support is completed positively by testing at $q$
or by nonextendibility if initial. At a site the two clean partners
are lower than $x$. Thus $x$ recovers the defining blocks, hence the
split. We get $r-O(s+1)$ distinct inputs per source, disjoint across
sources. We count these among all $I$ inputs, including those discarded earlier.

\emph{Which labels can we use?} We have $\mathcal S\subset U_0$.
At cost $o(\bar H)$ we may assume arc order at each remaining
crossing, as we prove in \cref{sec:gap}. We may also require two
kinds of labels to avoid the list of \cref{sec:partners}.
\begin{itemize}
\item The omission $p$. For $f$ on $BC$ add to the list the $2s+10$ labels of $A$ of least height $\lambda_f$.
\item The opposite vertex at the first exit from the residual triangles along either support toward the color missing from $f$. At a site take the ray from the site toward $p$ and require this only of opposite vertices outside $A$.
\end{itemize}
Indeed the omission is a slot. To find an exit on a given board, erase the opposite color and take the first pair on that board to reach equality, whether or not another board stops us sooner. This identifies its slot and leaves the ray visible, even at a site. Thus \eqref{eq:slots} and \eqref{eq:lists} give a loss of $O((s+1)\bar H/r)$. Whenever such a label $z$ has a color on $f$, the triangle $f+z$ covers $x$. At a crossing, replacing its classmate in $f$ by $z$ gives a passing pair at $x$ by the list exclusion and general position. Now apply the two-color rule of \cref{sec:prelim}. At a site $f+z$ covers $q$ by cleanliness, hence also $x\in Q_f$.

\subsection{The two ends of an interval.}\label{sec:stop}

Choose a displayed block containing a label of $A$ and call it the \emph{target}. Append $p$ to the target. If the target is $f$, we already have a Tverberg partition at $x$ by the preceding paragraph. We call this a \emph{direct} success.

Otherwise set $f$ aside. We are left with a segment $u$ and a collection of triangles, with two labels of $A$ together in exactly one block. Forget which of these two labels was $p$. Using the height $\lambda_f$, form the closed interval
\[
       J=u\cap\{\lambda_f\le1\}\cap\bigcap_{\sigma}\sigma ,
\]
where $\sigma$ ranges over the triangles. At the upper end $w$ of $J$, replace each block by its smallest face containing $w$. We accept the insertion if and only if the two labels of $A$ stay together in one face. For an accepted insertion we will complete the faces at the upper end to a partition and recover the target at the lower end. For a rejection we will use these faces to bound the number of possible attempts.

Orient $u$ in the direction of increasing height. For this construction write $X,Y,Z$ for the colors in cyclic order with $f$ on $YZ$.
\begin{itemize}
\item At a site $x=d$ we have $X=A$ and $u=dp$.
\item At a crossing the target $v=a'b$, with $a'\in A$, gives the triangle $\Delta=a'bp$. Reflect if necessary so that $u=ci$ runs from $Z$ to $X$ and $v$ lies on $XY$. Thus $A=X$ or $A=Y$.
\end{itemize}
In either case $x$ is an endpoint of a nondegenerate interval. Indeed, $x$ is either $d$ or the proper crossing of $u$ and the side $v$ of $\Delta$, and all other constraints are strict there.

If $A=X$, all of $J$ lies strictly below $p$. At most $2s+3$ labels in $A$ lie outside the fully clean rows of $\mathcal M$. Our rank exclusion therefore gives a fully clean row whose $A$ label lies below $p$. This label is the highest vertex of the row.

\emph{Distinguishing the endpoints.} In a two-color triangle mark the interclass side whose test fails in its interior. This side is well defined by the two-color rule. At a crossing draw $u$ horizontally pointing to the right, as in \cref{fig:insert}. All $Y$ labels lie above $u$ by arc order at $x$. Thus every interclass side of $\Delta$ crossing $u$ runs from below to above in test order. Its test decreases along $u$. Consequently an interclass side cutting out the lower end of $J$ is marked, and one cutting out the upper end is unmarked.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.88cm,y=.88cm,font=\small,>=Stealth,
    pathJ/.style={line width=1.8pt,-{Stealth[length=6pt]},shorten >=2.2pt},pt/.style={circle,fill,inner sep=1.55pt}]
 \begin{scope}
  \coordinate (q) at (0,-1.37);
  \coordinate (d) at (.28,-.35);
  \coordinate (p) at (-.52,1.65);
  \coordinate (w) at (-.18,.8);
  \fill[black!9] (q)--(-1.88,.8)--(1.88,.8)--cycle;
  \draw[gray] (-1.88,.8)--(q)--(1.88,.8);
  \draw[thick,->] (-1.88,.8)--(1.88,.8) node[right] {$f$};
  \draw[thick] (d)--(p);
  \draw[pathJ] (d)--(w);
  \node[pt,label=below:$q$] at (q) {};
  \node[pt,label=right:$d$] at (d) {};
  \node[pt,label=above:$p$] at (p) {};
  \node[pt,label=above right:$w$] at (w) {};
 \end{scope}
 \foreach \offset/\exit/\ordinate/\abscissa/\contact/\old/\new in
 {5.24/0/.67/2.86/2.10/a'/p,10.75/1/-.67/3.05/1.84/a_0/a_1}{
 \begin{scope}[shift={(\offset,0)}]
  \coordinate (a) at (.58,-1.34);
  \coordinate (b) at (-.58,1.34);
  \coordinate (p) at (\abscissa,\ordinate);
  \coordinate (w) at (\contact,0);
  \fill[black!9] (a)--(b)--(p)--cycle;
  \draw[gray] (a)--(p);
  \draw[thick] (a)--(b);
  \draw[thick,->] (a)--(.145,-.335);
  \ifnum\exit=0
    \draw[gray] (p)--(b);
    \node[pt,label=above:$\new$] at (p) {};
    \node[pt,label=below left:$x$] at (0,0) {};
    \node[pt,label=below right:$w$] at (w) {};
  \else
    \draw[thick] (p)--(b);
    \draw[thick,->] (p)--(2.324,-.268);
    \node[pt,label=below:$\new$] at (p) {};
    \node[pt,label=below left:$y$] at (0,0) {};
    \node[pt,label=above right:$w$] at (w) {};
  \fi
  \draw[->] (-1.33,0)--(3.15,0) node[right] {$u$};
  \draw[pathJ] (0,0)--(w);
  \node[pt,label=below:$\old$] at (a) {};
  \node[pt,label=above:$b$] at (b) {};
 \end{scope}
 }
\end{tikzpicture}
\caption{The heavy arrow points uphill along $J$. On the left and in
the center, the two $A$ labels stay together on $dp$ or $a'p$. On
the right, $a_0b$ is marked. Starting at either $y$ or $w$, we keep
$a_1b$ at $w$ and omit $a_0$.}
\label{fig:insert}
\end{figure}

\subsection{When the two labels stay together.}

Suppose the insertion is accepted. Then $x$ is the lower end of $J$. Indeed the side $v$ at a crossing would separate the two labels, and at a site $d$ is lowest.

Apply the exit rule of \cref{sec:balanced} from $x$ at a crossing and from $q$ at a site. In either case $w$ lies in the $X$ sector, since we move toward $i$ or along $dp$, respectively. Thus if $\lambda_f(w)=1$, we may add $f$ as a support. By general position no other constraint becomes tight at the same time.

If $\lambda_f(w)<1$, exactly one label $z$ is released. We give it to $f$. At an exit from a residual triangle this works by the exit rule and the list exclusion. In the site case the triangle covers $q$, so $w$ is also the exit point on the ray from $q$ through $w$.

The only other possibilities are reaching $i$, releasing $c$, or meeting $a'p$, releasing $b$. The latter requires $A=X$, since all $Y$ labels lie above $u$. In either case $z$ ties with an $X$ label at $x$. Hence substituting $z$ for its classmate in $f$ gives a passing pair at $x$ by arc order. Thus $f+z$ covers $x$ and also $w$, since the ray from $x$ through $w$ reaches $f$ beyond $w$.

\emph{Recovering the insertion.} Every successful insertion gives a block repeating $A$. Given only the resulting partition, mark each two-color support as well as the side indicated above in each two-color triangle. The first initial pair among the marks is $f$. Indeed $f$ is a support or still fails in its triangle. If $\Delta$ survives, its mark is the lower side $v$. Every other mark was either an old support or a residual side passing at $q$.

If no block outside that of $f$ repeats $A$, the insertion was direct and the extra label on $f$ is $p$. Otherwise set aside the block containing $f$ and restore the blocks defining $J$. If $f$ is a support there is nothing to return. If $f+z$ accompanies a singleton, give $z$ back to it.

Suppose $f+z$ accompanies two supports. One is $u$. The other is either a side through an $X$ label at an exit from a residual triangle, or $a'p$ with $A=X$. Thus both supports contain the color $X$ missing from $f$. Reflect if necessary so the color of $z$ follows $X$, calling it $Y$. Orient both supports toward $X$, an $XX$ segment toward its higher endpoint. Order them to turn left and give $z$ to the second.

Indeed $u$ has the indicated orientation even at a site. The side $F$ that released $z$ has it on its left. For a rainbow triangle this is positivity, since $F$ is directed from $Z$ to $X$. For $F=a'p$ we have $\lambda_f(a')<\lambda_f(w)<\lambda_f(p)$ and $\ell_{a'z}(p)<0$ since $a'z$ is marked. Thus the part of $J$ just before $w$ lies to the left of $F$, giving $\det(\vec u,\vec F)>0$. This distinguishes the supports even when they lie on the same board.

Now reconstruct the interval $J$ of \cref{sec:stop}. At its lower end take the minimal face of the unique block repeating $A$. This is the original target, leaving $p$ as the omission. Thus the partition determines the entire attempt.

\subsection{When the two labels separate.}\label{sec:rejections}

Only an interclass side $F$ of $\Delta$ at $w$ can separate the two labels. Keep $F$ and use the released label $z$ as the new omission. Since $F$ is unmarked, $zb$ is marked. The two possibilities are
\[
\begin{array}{cccc}
   \toprule
   \text{Departure} & \text{Retained side }F & \text{New omission }z & \ell_{zb}(x)\\ \midrule
   x=w & a'b & p & <0\\
   x\ne w & pb & a' & 0\\
   \bottomrule
\end{array}
\]
In both cases the faces at $w$ give a source in $U_0$ with display $f,u,F$. Indeed the residual rows pass there and $\lambda_f(w)<1$ by general position. The test of $F$ decreases along $u$. On each interclass side of $\Delta$ the $X$ endpoint lies above $x$ in height and the $Y$ endpoint below. This holds on the old side by exposure, and $p$ too lies above $x$ if $A=X$. If $A=Y$, the direct success gives $x$ in the interior of $f+p$, so $\lambda_f(p)<\lambda_f(x)<1$. Thus the boundary rays of the weakly passing wedge of $u,F$ descend from $w$ toward their respective non-$X$ endpoints. This gives the required certificate.

For a label $b$ and a specified other color, let $L_m(b)$ consist of labels of that color lying in some closed semicircle at $b$ containing at most $m$ of them. By \cref{sec:prelim}, $|L_m(b)|\le3m$. If $b$ has strict failure degree at most $m$ on the target board at $x$, the closed failing side there contains at most $m+1$ labels of $A$, including $z$. Hence
\begin{equation}\label{eq:rejections}
   \#\{\text{rejections with this degree bound}\}\ll (m+1)\bar H/r .
\end{equation}
Indeed $z\in L_{m+1}(b)$. For each new display there are at most two choices for $F$. For each choice apply \eqref{eq:slots} to the new omission in all of $U_0$. Restoring $\Delta=F+z$ leaves at most two possible old targets by the table. Summing over displays proves the bound. We will also use that the strict degree of $b$ on this board is constant along the open segment $a'b$, since no other line through $b$ and a label of $A$ meets that open segment.

\subsection{Many passing partners at departure.}\label{sec:gap}

We finish by justifying the use of arc order in \cref{sec:full}. Work with $\mathcal S$ before the exclusions following \eqref{eq:distinct}. Count partners among all labels, including the omission, deleting only the site label at a site. For $0\le m\le (r-1)/2$ we claim
\begin{equation}\label{eq:gap}
    \#\{\text{some label has at most $m$ passing partners on a board at $x$}\}
                   \ll (m+s+1)\bar H/r .
\end{equation}
We may increase $m$ to at least $2s+2$ so that more than $m$ partners include a clean one.

For a residual label $w$ with at most $m$ passing partners, its
partner lies in $L_{m+1}(w)$. Use the full label sets for these lists, allowing one tie with
an erased site. The same holds on a support's own board, allowing
its tie. Each occurrence gives $\gg r$ clean failing
substitutes off the display, so \eqref{eq:change} with $b=3(m+1)$
gives $O((m+1)\bar H/r)$ exceptions. For the omission, choose the first offending label off the display in a fixed order. It is determined by the display, so if it is the omission use \eqref{eq:slots}. Otherwise it is a residual label, already treated. On $f$ itself apply \eqref{eq:change} with $b=s$ initial partners.

Every clean label of the missing color completes a support positively,
so both endpoints pass against it at $x$. It remains to transfer
the bound to the other boards at the endpoints of $f=yz$ on $YZ$,
using cyclic names $X,Y,Z$. We cannot yet assume arc order at $x$.

At a crossing, reflecting if necessary, take the uphill support $u=ci$ from $Z$ to $X$. We claim $yc$ passes, that is, $y$ lies to the left of $u$. By the bound at $i$ some clean $z'\in Z$ passes against $i$, hence lies to the right of $u$. If $y$ were on the right too, so would $z$ be, since $\ell_u$ decreases along $f$ as $\ell_f$ increases along $u$. But $yzz'$ covers $q$, so $u$ would be initial with a negative extension $y$, impossible by \cref{sec:highest}.

At a site $d$ take any clean $c\in Z$. Here $yzc$ covers $q$, hence
also $d\in Q_f$, so $yc$ passes at $d$.

In either case every remaining $a\in X$ passing against $c$ also passes against $y$. Indeed $a,y$ lie above $x$ in height by \cref{sec:highest} and $c$ below (by cleanliness at a site), so passage of $ca,yc$ puts $a$, the antipode of $c$, then $y$ in this order in the upper half-turn. This transfers the bound from $c$ to $y$. Reflect for $z$, proving \eqref{eq:gap}.

Taking $m=2s+2$ leaves every board degree at most $r-2s-3<r-2-s$ outside $o(\bar H)$ exceptions. Since each class still has at least $r-2$ labels, arc order persists from $q$ even after a site deletion. Also $\sum_{\mathcal S}D(x)\ll r\bar H$ by the first application
of \eqref{eq:change}. Hence from any $\gg\bar H$ sources in $\mathcal S$ we may retain $\gg\bar H$ with $D(x)\le L(r-1)$ and a fixed positive fraction of passing partners on each board at every label. Take $m=\lfloor\delta r\rfloor$ for small fixed $\delta>0$ and then $L$ large.

\section{Choosing the enlarged color class}\label{sec:motion}

Suppose we have a sparse full coloring, with $|A|=r$ and $|B|=|C|=r-1$.
As we saw in \cref{sec:rejections}, we need to consider rejections on $ab$ primarily when
many of the failures on $AB$ involve $b\in B$. To count additional partitions
in \cref{sec:recolor}, we would like to have many failures \emph{avoiding} $b$,
either at the same crossing or farther along $ab$.

What if almost all the failures on $AB$ involve $b$? Our strategy in this
case is to make $B$ the enlarged class by moving a single label from
$A$ to $B$. To choose this label we count partitions at crossings and
show how to find crossings with prescribed numbers of failures on two
boards. Both arguments will also be useful in \cref{sec:stability}.

\subsection{Counting partitions along a segment.}

At any viewpoint write $P,Q,Z$ for the numbers of strict failures on
$AB,CA,BC$, respectively. We usually suppress the viewpoint in this notation.
Let $d_{AB}(u)$ be the number of strict failures on $AB$ involving $u$,
and similarly for the other two boards. We call a position \emph{regular}
if $D\le L(r-1)$ and every board degree, including ties, is at most
$(1-\delta)(r-1)$ for fixed $L,\delta>0$. By persistence from the sparse
reference point $q$, we have arc order at every regular position.
This also holds if we first remove a bounded number of labels and check
regularity on the remaining ones.

\emph{Completing a partition.}
Suppose that at a regular position we have chosen a bounded number of
blocks, leaving equally many unused labels of each color. A positive
fraction of the remaining rainbow matchings pass, uniformly for fixed
$L,\delta$. Indeed, among the unused labels only $O_L(1)$ are incident to at least
$r/100$ nonpositive tests on some board. In a fixed order, give each of
these labels two unused partners outside this set to form a passing row.
We have at least
\[
       \big(\delta(r-1)-O_L(1)\big)^2-L(r-1)\gg_\delta r^2
\]
choices at each step, allowing for failures and ties between the two
partners. On the remaining $r-O_L(1)$ labels of each color apply
\cref{lem:switch} with $F\le L(r-1)$ and $\Delta\le r/100$.
The matching determines all the earlier choices.

\emph{Moving the viewpoint.}
Correia \cite{Cor}*{Lemma 2.1} follows the changes in angular order along a
segment to obtain a cancellation identity for ten points.
Na \cite{NaPlane}*{Lemma 3.1} gives that identity for every $r\ge3$.
Here we need to track the failures on each board separately.

Take $a\in A$, $b\in B$ and draw $ab$ horizontally with $b$ to the left of $a$. At an interior
point of $ab$ with arc order, all the labels of $C$ lie below the line.
If $ci$ on $CA$ is nonpositive, then $ib$ passes, so $i$ lies above
the line. Thus $\ell_{ci}$ decreases strictly toward $a$. Similarly a
nonpositive test on $BC$ decreases strictly toward $b$. It follows
by affineness that as we move toward $a$ the set of failures on $CA$
can only grow and the set on $BC$ can only shrink, as long as we have
arc order. In particular, a failure on $CA$ at departure persists all
the way to $a$ even if we only know arc order at departure. For any
other pair incident to $a$ or $b$ the sign is constant on the open segment.

At a regular point of the open segment each new tie is a proper crossing,
which we call a \emph{contact}. By general position we encounter just one new tie at a time.
Consequently, when checking regularity along the segment we can include
the next contact with a slightly larger $L$ and a slightly smaller
$\delta$, and use arc order there. If there is a second tie at departure we take its sign
immediately after departure. At an endpoint we remove the label there,
preserving all other signs.

The table lists the triangles with a repeated color that we will use for a
crossing on $ab$ or a singleton at one of its endpoints. For a segment
on $CA$ we reflect and interchange $B,C$.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}YYY@{}}\toprule
Other support or endpoint & Additional triangles & Remaining rainbow rows\\ \midrule
$AB$ & $ACC$ & $r-3$\\
$BC$ & $AAC$, or $AAB$ and $ACC$ & $r-3$ or $r-4$\\
$CA$ & $ABB,ACC$ or $AAB,BCC$ & $r-4$\\
$a$ & $ABB,ACC$ or $AAC,BBC$ & $r-3$\\
$b$ & $AAC$ & $r-2$\\\bottomrule
\end{tabularx}\end{center}

For each additional triangle prescribe a strict failure off the defining
blocks. Failures on different boards are disjoint by arc order. The degree
bound now gives $\gg r$ choices of an unused partner of the indicated
color with a passing test. By the two-color observation in \cref{sec:prelim},
the triangle covers the viewpoint and determines its failed pair.
With $j$ additional triangles this gives $\gg r^j((r-2-j)!)^2\asymp W/r^j$
partitions at a crossing and $\gg r^j((r-1-j)!)^2\asymp S/r^j$ at a
singleton. The same count works for any such choice of triangles leaving equal
class sizes. Different contacts along a fixed segment give different
meeting points, so their partitions are distinct.

We will need the smallest number of failures left after removing a label
from the smaller class on a board. Write
\[
        P^\flat=P-\max_{b\in B}d_{AB}(b),\qquad
        Q^\flat=Q-\max_{g\in C}d_{CA}(g).
\]

At a tie on $v=ab$ write $n_v$ for the number of strict $AB$ failures
avoiding both endpoints of $v$, and similarly for $CA$. Unlike $P^\flat$,
the count $n_v$ excludes two prescribed labels. We will use two inequalities.
\begin{itemize}
\item At a regular crossing $x$ of $v$ on $AB$ and $w$ on $CA$, failures
counted by $n_v$ also avoid $w$ by arc order, and those counted by $n_w$ avoid $v$. Let $G_x$
count the partitions with these supports, one $ABB$, one $ACC$ and all
remaining rows rainbow. Then
\begin{equation}\label{eq:contact}
             G_x\gg n_v n_w W/r^2 .
\end{equation}
\item At a tie on $v=ab$ with arc order, nesting and deletion of $b$ give, respectively,
\begin{equation}\label{eq:endpoint}
       d_{AB}(a)d_{AB}(b)\le n_v,\qquad P^\flat\le n_v+d_{AB}(a).
\end{equation}
Thus if $P^\flat\gg r$ and $n_v=o(r)$, then $d_{AB}(a)\gg r$ and
$d_{AB}(b)=0$ for all sufficiently large $r$.
\end{itemize}

For any family of $F$ partitions write $F_v$ for the number with support $v$. Then
\begin{equation}\label{eq:supports}
                             \sum_v F_v\le 2F .
\end{equation}

\subsection{A square of ranks.}

Let $P^+,Q^+$ count the tests on $AB,CA$, respectively, that pass at $q$
and fail at the current viewpoint. These numbers can only increase along each ray
from $q$. As we vary the direction, the ranks along the ray play the
role of levels in a line arrangement (compare \cite{SA}*{Section 5.4}).
Here we also need the contacts to lie on the segments themselves.

\begin{lemma}\label[lemma]{lem:grid}
Fix $0<\delta<1/2$. For every pair of integers
$u_1,u_2\in[\delta(r-1),(1-\delta)(r-1)]$ we can find one of the following
positions, with $Z\le D(q)$ in either case.
\begin{itemize}
\item A site $a\in A$ with $P^+\le u_1$, $Q^+\le u_2$ after deleting $a$.
\item A regular crossing of supports on $AB,CA$ passing at $q$,
with $P^+=u_1$, $Q^+=u_2$.
\end{itemize}
Each support occurs in at most $r-1$ of the chosen crossings.
\end{lemma}

\begin{proof}
Consider a ray from $q$ through the $A$ arc or either adjacent open gap.
Among the tests passing at $q$, track the ones that become nonpositive.
Stop as soon as we have $u_1+1$ of them on $AB$ or $u_2+1$ on $CA$.
If one board stops us strictly first, the same holds
on all nearby rays. To see this, take a point just beyond the stop,
off all pair lines, before the other board stops us. The strict signs
there are locally constant and each initially passing test can be lost
only once.

Up to and including the first stop all initially passing $BC$ tests stay positive.
Indeed at a first tie away from a site the position is regular, since
each board separately has at most $(1-\delta)(r-1)+o(r)$ nonpositive tests, allowing
two ties. Arc order puts the tie on its segment, whose cone at $q$
misses the ray. The only possible sites belong to $A$, and each forces
both stops since $r-o(r)$ initially passing tests on each board $AB,CA$ tie
there. Some stop must occur, since $O(r)$ nonpositive tests rule out
only $O(r^2)$ of the $r(r-1)^2$ triples, and no triangle can pass
outside $\operatorname{conv}X$.

In the gap before $A$ the same cone argument excludes an $AB$ stop
first or simultaneously, and in the gap after $A$ it excludes a $CA$
stop. Hence by connectedness some direction gives simultaneous stops.

At a site, all signs not involving the site label persist on arrival.
Otherwise the two ties are on their segments by regularity, and there
is just one on each board, so $P^+=u_1$ and $Q^+=u_2$.
These two counts determine the prescribed ranks. On a given $AB$ support
the chosen crossings have distinct $Q^+$, since each nonpositive $CA$
test at a crossing fails strictly farther toward $A$, including the new
tie. There are at most $r-1$ possible values of $Q^+$. Reflect for $CA$.
\end{proof}

\subsection{When many failures share a label.}

Suppose that $N=o(S)$. We write $N^-$ for the family of partitions
with a repeated color but no repetition of $A$, and also for its size.
Since $|A|=r$, every block of such a partition uses exactly one label
of $A$. None of these partitions can come from a successful insertion
in \cref{sec:insert}, since each such insertion repeats $A$.

As we move along $v=ab$ toward $a$, we will count partitions in $N^-$
with a prescribed failure $e$ on $CA$. Let $K(v,e)$ count those with
support $v$ and exactly one $ACC$ triangle, whose failed pair is $e$.
Add $1/(r-1)$ times the corresponding count with singleton $a$ in
place of support $v$. We use this weight because a singleton at $a$
can be reached along any of the $r-1$ segments from $B$ to $a$.
The triangle determines $e$, and a partition without a singleton has
only two supports. Thus
\[
           \sum_{v,e} K(v,e)\le2N^-,\qquad
           \sum_e K(v,e)\le N_v+N/(r-1) .
\]
Call $v$ \emph{inexpensive} if $N_v\le\sqrt{NW}$. By \eqref{eq:supports}
at most $2\sqrt{N/W}=o(r)$ segments fail this condition.
For each inexpensive $v$ the second sum is $o(rW)$, since
$S=(r-1)^2W$.

\begin{lemma}\label[lemma]{lem:opposite}
At a regular point of the open segment $v$ the following hold.
\begin{enumerate}
\item If $d_{AB}(b')\gg r$ for some $b'\in B$ and $K(v,e)=o(W)$
for some nonpositive $CA$ pair $e$, one can travel toward $a$ to
any higher integer value of $Q$ up to $(1-t)(r-1)$ for fixed $t>0$, meeting only
$o(r)$ further $AB$ contacts. All positions remain regular, possibly
with a larger $L$ and a smaller $\delta$ depending on $t$ and the
original bounds.
\item If $v$ is inexpensive and $d_{CA}(g)\gg r$ for some $g\in C$,
then $n_v=o(r)$.
\end{enumerate}
\end{lemma}

\begin{proof}
In (1) take $\mathcal E=\{e\}$. In (2) suppose $n_v\gg r$ on a subsequence and take
the two failures through $g$ with smallest $K(v,e)$. These form
$\mathcal E$. In either case $\sum_{e\in\mathcal E}K(v,e)=o(W)$,
since in (2) the sum over $\gg r$ failures is $o(rW)$.

In (1) mark the strict $AB$ failures through $b'$ that avoid $a$.
In (2) mark all the strict $AB$ failures avoiding both endpoints of $v$.
At departure we thus have $\gg r$ marks, all disjoint from $\mathcal E$
by arc order. In (2) we now set $g$ aside, ignoring every pair involving
$g$ when checking regularity and counting contacts.

Move along $v$ toward $a$. In (1) stop at the desired value of $Q$.
In (2) stop after $\lfloor\gamma r\rfloor$ further contacts on $AB,CA$,
where $0<\gamma<\delta/2$. In either case stop earlier if we reach $a$.

Consider a further regular $AB$ contact, the endpoint $a$, or in (2)
also a regular $CA$ contact. We can choose $gi\in\mathcal E$ avoiding
the defining blocks. Indeed, $i$ lies above the line and $g$ below, so
$gi$ fails strictly after departure. In (1) arc order gives the claim.
In (2) the new support uses at most one of the two possible $A$ labels,
which is why we chose two pairs. Choose an unused $c\in C$ passing
against $i$ in $\gg r$ ways. Both $C$ rays lie below the line and
bracket the antipode of $i$, so $igc$ covers the point. This uses
$g$ before we complete the partition, so in (2) we need no degree
bound on $g$.

At an $AB$ contact this one $ACC$ triangle suffices by the first row
of the table. Each further $AB$ contact therefore contributes $\gg W/r$ to
$\sum_{e\in\mathcal E}K(v,e)$. Hence we have only $o(r)$ such contacts
as long as regularity holds. In fact regularity persists up to our stop.
The set of $BC$ failures can only shrink. In (1) the $CA$ degrees are bounded
by $(1-t)(r-1)+O(1)$ until we reach the prescribed rank, since $Q$
increases by one at each $CA$ contact. In (2) all degrees on $AB,CA$
increase by at most $\gamma r+O(1)$. These bounds leave a fixed positive
margin even at the next contact, and the total cost stays $O(r)$.
At $a$ we delete $a$ as well.

All but $o(r)$ marks thus survive, even at $a$. At a $CA$ contact in
(2) every surviving mark avoids the new support by arc order on the
remaining labels. At such a contact in (2), and also at the endpoint
$a$ in either case, use a surviving mark for an $ABB$ triangle in
addition to the $ACC$ triangle through $gi$. Summing over the marks gives $\gg W/r$
partitions per such contact, or $\gg W$ at $a$ even after weighting
by $1/(r-1)$. Thus we cannot reach $a$ early in either case, and in
(2) even the total number of further $AB,CA$ contacts is $o(r)$,
a contradiction.
\end{proof}

\subsection{Moving one label.}\label{sec:favorable}

Moving $i$ from $A$ to $B$ reverses all its tests against $C$.
To keep the new coloring sparse we therefore seek an $i$ that fails
against almost all of $C$. The idea is to increase $Q$ along a segment
while keeping many failures through a single label of $B$.

\begin{proposition}\label[proposition]{prop:favorable}
Take a sparse full coloring with $N=o(S)$. Suppose no subsequence
admits a sparse balanced site. On a subsequence we can keep the coloring
or move one $A$ label into a smaller class to obtain a sparse full
coloring with the following properties. Name the classes $A,B,C$ in
cyclic order, starting with the enlarged class.
Every regular position with $P,Q\gg r$
has $P^\flat,Q^\flat\gg r$. If $N=o(S)$ also in this coloring, no
regular position has both $d_{AB}(b),d_{CA}(g)\gg r$ for
$b\in B,g\in C$.
\end{proposition}

\begin{proof}
\emph{Comparing viewpoints.}
Suppose the original coloring fails the first conclusion. After passing
to a subsequence and reflecting if necessary, take regular positions
$y$ with $P,Q\gg r$ but $P^\flat=o(r)$. We claim that for some fixed
$\varepsilon>0$ we have
\[
        P^\flat(x)=o(r)\qquad\text{whenever } D(x)\le\varepsilon r.
\]
Choose $\varepsilon$ so that $2\varepsilon<\min\{\delta,P(y)/r,Q(y)/r\}$
for all sufficiently large $r$. Perturb both positions so they are generic
and their line misses all labels, changing at most two ties each.
By persistence from $x$, we have arc order along $xy$.

Each new failure ties on its segment, with tail to the right of the
directed line $xy$ and head to the left. The reverse holds for a failure
that disappears. Since we gain linearly many failures on both $AB$ and
$CA$, some label of $B$ lies to the left, some label of $C$ to the
right, and $A$ has labels on both sides. Thus in the cyclic order at
$y$ the unique change from left to right lies between that $B$ label
and that $C$ label. If an $AB$ failure disappeared, some label of $B$
would lie to the right, hence so would the last label of $B$. By nesting
it has maximum $AB$ degree at $y$, yet deleting it leaves every new
$AB$ failure, contradicting $P^\flat(y)=o(r)$. Thus all old $AB$
failures persist and $P^\flat(x)\le P^\flat(y)+O(1)$ as claimed.

\emph{Changing the colors.}
Fix any sufficiently small $t>0$ and apply \cref{lem:grid} in the
square of ranks $4tr\le u_1,u_2\le 5tr$. There can be no site, since
after deleting the site label the cost there would be at most $11tr$.
Indeed, the absence of a sparse balanced site on any subsequence gives
a uniform positive lower bound on the cost divided by $r$ at every
balanced site. Take a crossing on an inexpensive $AB$ support.
This is possible since the $o(r)$ excluded supports account for only
$o(r^2)$ of the $\gg_t r^2$ crossings. Here $P,Q$ are between $4tr$
and $5tr+o(r)$, and $Z=o(r)$. Taking $11t<\varepsilon$, our comparison
gives $d_{AB}(b)\ge 3tr$ for some $b\in B$, possibly off the support.

Since $Q\gg_t r$ on this inexpensive $AB$ support $v$, some strict
$CA$ failure $e$ has $K(v,e)=o(W)$. By \cref{lem:opposite}(1)
increase $Q$ to $\lfloor(1-t)(r-1)\rfloor$, keeping $P$ and
$d_{AB}(b)$ within $o(r)$ of their starting values.

Among the contacts in the range $(1-2t)(r-1)\le Q\le (1-t)(r-1)$
choose one on an inexpensive $CA$ support $w=gi$. Indeed there are
$\gg_t r$ such contacts on distinct segments. By
\cref{lem:opposite}(2) after reflection, $n_w=o(r)$. Thus one endpoint
accounts for all but $o(r)$ failures on $CA$ by \eqref{eq:endpoint}.
It cannot be $g$, since its failing partners are disjoint from those of
$b$ by arc order, and together they would number at least
$(1-2t)(r-1)+3tr-o(r)>r$. Hence $d_{CA}(i)=Q-o(r)$.
The ray of $i$ is last in $A$, since any later ray would have all these
failures as well.

Reflect and set $(A',B',C')=(B\cup\{i\},A\setminus\{i\},C)$.
Since $i$ was last in $A$, all new tests between $i$ and $B'$ pass.
The old tests between $i$ and $B$ passed since $gi$ tied. Of the $r-1$
tests between $i$ and $C$, one remains a tie and the other $r-2$
reverse sign. Thus
\[
      (P',Q',Z')=(P,Z+r-2-d_{CA}(i),Q-d_{CA}(i)).
\]
In particular $D'\le 8tr$ for large $r$. We have $(P')^\flat,(Q')^\flat
\gg_t r$ since $b,i$ now belong to $A'$, each with linearly many
failures on its respective board. Deleting one label of the smaller
class removes at most one of these failures.

We still need a single choice of $i$ as $t$ tends to zero.
Fix a sufficiently small $t_0>0$ and compare the constructions for
$t_0$ and any fixed $0<t<t_0$. If they gave different labels $i,j$,
then some $c\in C$ would be clean at both crossings in the respective
new colors, since the two new costs sum to less than $r-1$. As the
test between $i,j$ passes in each new coloring, in the original
orientation both $jic$ and $ijc$ would be positive, a contradiction.
Thus the coloring chosen for $t_0$ satisfies the displayed estimates
for each fixed $t$, once $r$ is sufficiently large in terms of $t$.
Taking a generic reference of minimum cost makes it sparse, since
perturbing off the two ties cannot increase the cost. If the first
conclusion failed on either board in these colors, the comparison
of viewpoints would contradict the bounds on $(P')^\flat,(Q')^\flat$
for sufficiently small fixed $t$.

\emph{Two large degrees.}
Suppose now that $N=o(S)$ in the chosen coloring and
$d_{AB}(b),d_{CA}(g)\ge\eta r$ at a regular $y$. Perturb $y$ slightly
so the segment from the sparse reference to $y$ avoids sites and
simultaneous ties. All positions on this segment are regular by
affineness. Consider the last $\lfloor\eta r/2\rfloor$ contacts on
$AB,CA$. There are at least this many since both degrees start at
$o(r)$, and both are still linear at each of these contacts. Each
support is met only once. Take an inexpensive contact, say on $CA$.
By \cref{lem:opposite}(2) after reflection and \eqref{eq:endpoint},
one endpoint accounts for all but $o(r)$ failures on $CA$. That
endpoint must be $g$, since any other label belongs to at most one
of the failures through $g$. This contradicts the bound on $Q^\flat$.
\end{proof}

\section{Counting the unused repetitions}\label{sec:recolor}

We can now finish the proof of \cref{thm:recovery}. If a subsequence
admits a sparse balanced site, \cref{prop:site} gives the result at
any such site. Otherwise take a sparse full coloring. Since every
infeasible matching uses an initial pair,
\[
                  \bar H\le \frac{sS}{r-1}=o(S).
\]
Thus if $N\gg S$ on a subsequence, we are done. We may therefore
assume $N=o(S)$ and apply \cref{prop:favorable}. Fix the resulting
coloring and its sparse reference point $q$. From now on we use
$s,N,\bar H$ for this coloring, and again we may assume $N=o(S)$.

Apply the construction of \cref{sec:insert} with these colors. After
the exclusions of \cref{sec:full}, keep one success from each source
in $\mathcal S$ that admits one. How many of the $N$ partitions with
a repetition have we left unused? Let $V$ denote this number. Since
the insertion is reversible, each source with two successes leaves
one unused partition. Also, every success repeats $A$, so $V\ge N^-$.
We will show that
\begin{equation}\label{eq:unused}
                  N-\bar H=V+o(\bar H),\qquad V\gg\bar H .
\end{equation}
Together these estimates imply \cref{thm:recovery}. The choice between
two successes is arbitrary, a fact we will use in \cref{sec:stability}.
If $\bar H=0$ then $\mathcal S$ is empty and both assertions follow.
Hence we may assume $\bar H>0$.

A source with no success must have a crossing $ab\cap gi$ with $f$ on
$BC$. Indeed, an attempt at $f$ always succeeds when available, and
at a site in $A$ the two $A$ labels stay together. Suppose that
$\gg\bar H$ sources have no success along a subsequence. By
\cref{sec:gap} we may retain $\gg\bar H$ of them with regular
departures. Both targets were rejected. Applying
\eqref{eq:rejections} to each with $m=\lfloor\eta r\rfloor$ for
sufficiently small fixed $\eta>0$, we still have a source with
$d_{AB}(b),d_{CA}(g)\ge\eta r$. This contradicts
\cref{prop:favorable}. Thus only $o(\bar H)$ sources fail to give a
partition. Since we kept one distinct partition per successful source,
\eqref{eq:distinct} gives the equality in \eqref{eq:unused}.

It remains to bound $V$ from below. We will count partitions either
along a rejected target or at the display itself. In the latter case
we must check how many of these partitions we have already kept.

\subsection{An estimate on a segment.}\label{sec:sat}

Consider a rejected target $v=ab$ with many $AB$ failures through
$b$. If few $AB$ failures avoid $a,b$, we will use the displayed
pair on $CA$ to count partitions farther along $v$.

More precisely, let $e$ be any $CA$ pair nonpositive at a regular
point of the open segment $v$, with $d_{AB}(b)\ge\eta r$ for some
fixed $\eta>0$. We claim that
\begin{equation}\label{eq:local-rejection}
                  1\ll \frac{n_v}{r}+\frac{K(v,e)}{W}.
\end{equation}
Otherwise $n_v=o(r)$ and $K(v,e)=o(W)$ on a subsequence. If necessary,
increase $Q$ to $\lfloor(r-1)/2\rfloor$ by \cref{lem:opposite}(1).
Each further $AB$ contact changes $n_v$ by at most one, with at most
one additional change from a tie at departure. Thus $n_v=o(r)$
still holds, and the strict degree of $b$ on $AB$ is unchanged.
Now $P,Q\gg r$, so \cref{prop:favorable} gives $P^\flat\gg r$.
By \eqref{eq:endpoint} this forces $d_{AB}(b)=0$, a contradiction.

\subsection{A second count at the display.}

Suppose for a contradiction that $V=o(\bar H)$ on a subsequence.
Then all but $o(\bar H)$ sources have exactly one success. By
\cref{sec:gap} we can retain $\gg\bar H$ such sources with regular
departures. At a site we always delete the site label and retain
the omitted label when counting failures. At a crossing we have
one rejected target, say $v=ab$ after reflection. Again by
\eqref{eq:rejections} we may require $d_{AB}(b)\ge\eta r$ for a
sufficiently small fixed $\eta>0$.

We claim that
\[
       \bar H\ll N^-+\sum_{\text{crossings}}\frac{n_v W}{r^2}
                     +\sum_{\text{sites}} P W.
\]
Here we sum over distinct displays of the retained sources, recording
also the rejected target at a crossing. We may reflect separately for
each term, always keeping the original priority order.

\emph{Crossings.} Sum \eqref{eq:local-rejection} over the retained
crossing sources, taking $e$ to be the displayed $CA$ pair, either
$f$ or the other support. Each display allows at most $r$ omissions,
each leaving $r-3$ residual rows, hence at most
$r((r-3)!)^2=O(W/r)$ sources in total. For fixed
$v,e$ there are $O(W)$ sources in total. Indeed for each allowed
omission the pairs occur together in $S/(r-1)^2=W$ matchings,
and \cref{lem:source} bounds the number of sources by $O(W/r)$
for this omission. Thus the $K$ terms sum to $O(N^-)$ by
\cref{sec:motion}, even allowing both reflections.

\emph{Sites.} A display at a site $d$ gives at most $rW$ sources.
If $d\in A$, then $Z\le s$. Indeed, after deleting $d$, arc order
persists along $qd$, and the $BC$ segments passing at $q$ miss
this ray. Since no subsequence admits a sparse balanced site,
$P+Q\gg r$ uniformly. Reflect so $P\ge Q$. Then $rW\ll PW$.
We will also need $Q=o(r)$. This follows by completing the singleton
$d$ with $ABB,ACC$ as in \cref{sec:motion}, giving $PQW\ll N=o(S)$.

Otherwise reflect so $d\in B$. Completing the singleton with $AAC$
gives $QrW\ll N$, so again $Q=o(r)$. Choose $a\in A$ with between
$r/4$ and $r/3$ predecessors in its arc at $d$ and no $CA$ failure.
There are $\gg r$ choices. Start on $ad$ at $x=d+t(a-d)$ for small
$t>0$. Since
\[
       \ell_{a'd}(x)=-t\det(a'-d,a-d),\qquad
       \ell_{dc}(x)=t\ell_{ca}(d),
\]
precisely these predecessors fail against $d$, and every $dc$ passes.
All other tests keep their signs. Thus the start is regular, with
$n_{ad}\le P$, and the displayed $CA$ pair $f$ still fails.
Summing \eqref{eq:local-rejection} over the choices of $a$ gives
\[
                    rW\ll PW+\sum_a K(ad,f).
\]
The $K$ terms again sum to $O(N^-)$ since $f$ determines $d$ as
the lowest label in $B$ in the height order of $f$.
This proves the claim.

\emph{Counting pairs of repeated triangles.}
Keep the defining blocks of the display. Extend an $AB$ failure off
these blocks by a label of $A$, and $f$ by a label of $C$. This
gives an $AAB$ triangle and either an $ACC$ or a $BCC$ triangle.
By arc order the two failures are disjoint, with $n_v$ choices for
the first at a crossing and $P$ at a site. For each choice, regular
completion gives $\gg W/r^2$ partitions at a crossing and $\gg W$
at a site. The defining blocks and the failure in the triangle
repeating $C$ recover the display, and the triangle repeating $A$
recovers the other failure. There are at most two choices of
orientation. Thus the two sums in the claim give
$\gg\bar H$ distinct partitions, since $N^-\le V=o(\bar H)$.

How many of these partitions could we have kept? At most $V$ came
from sources with two successes. A direct insertion gives only one
repeated triangle, and a motion from a site gives no $AAB$. Consider
a motion from a crossing that gave the only success of its source.
The pair set aside in that motion was on $BC$, since otherwise a
direct attempt would also have succeeded. Hence the $AAB$ triangle
came from the target, and the motion followed the rejected target
$gi$ on $CA$.

At arrival $d_{CA}(g)=o(r)$. Indeed, if we arrive at a crossing,
the $AB$ support of the arrival display has strict degree at least
$\eta r$ at its $B$ endpoint. Applying \cref{prop:favorable} at this
crossing gives the bound, regardless of the original target. At a
singleton $i$ we proved $Q=o(r)$ after deleting $i$. The same degree
bound holds at departure, since $gi$ itself ties there and every
pair $ga'$ with $a'\ne i$ keeps its sign along $gi$ up to $i$.
The bound is uniform, as a contrary subsequence would give a linear
degree at arrival. Each rejection of this kind accounts for at most
one kept success, so \eqref{eq:rejections} with $m=o(r)$ bounds their
number by $o(\bar H)$. This leaves $\gg\bar H$ unused partitions, a contradiction
proving \eqref{eq:unused}.\qed

\section{The leading term in the stability bound}\label{sec:stability}

We now prove \cref{thm:stability} and the lower bound in \cref{thm:sharp}.
Consider a sequence in general position with $r\to\infty$ and $T-S=o(S)$.
Apply \cref{thm:location} and fix the subsequence and coloring chosen
in the proof of \cref{thm:recovery}, with $R,H$ as in \cref{sec:plan}.
How far can we reduce the number of failures by moving the viewpoint?

For each balanced omission let $m_p$ be the minimum
cost at a generic viewpoint, keeping the classes fixed. At a balanced
site put $m=m_p$, and in a full coloring put $m=\min_{p\in A}m_p$.
In both cases $m\le s=o(r)$.

The deficit $h=r-1-a(X)$ and the minimum cost $m$ each give a
restriction on the distribution of failures among the three boards.
We represent these restrictions by a staircase. Our goal is to show
that the surplus $R-H$ accounts for at least $W=((r-2)!)^2$ partitions
per cell, up to a lower order term. Two failures on different boards
allow us to form two triangles with repeated colors. When most
failures are on the same board, we
move the viewpoint and count each new failure against the old ones
that remain.

\subsection{Counting by a staircase.}

For any of our balanced omissions let $x,y,z$ be the numbers of failures
on the three boards, in any order, at a generic viewpoint. Certainly
$x+y+z\ge m$. We claim that
\begin{equation}\label{eq:steps}
       y+z\ge w(x),\qquad
       w(x)=\max\{0,m-x,h(h-\lfloor x/h\rfloor)\},
\end{equation}
where we omit the last term when $h=0$.

Suppose first that $h>0$ and $x+y+z<r-1$, so we have arc order.
In each class $i$, choose $0\le u_i<h$ and delete the first $u_i$
and the last $h-1-u_i$ rays. We call $u_i$ a cut. By nesting, on
the board $i\to j$ we need only check the corner of ranks
$(1+u_i,h-u_j)$, counting tails from the beginning and heads from
the end. Some corner must fail. Otherwise all rainbow triangles on
the remaining $r-h=a(X)+1$ labels per class cover the viewpoint.

On the board with $x$ failures match the two sets of $h$ cuts by a
uniformly random bijection. Each corner occurs with probability
$1/h$, so some matching has at most $\lfloor x/h\rfloor$ failed
corners. Each matched pair with a passing corner forces $h$ failures
on the other boards, one for each choice of the third cut. These
failures are distinct, since the corner specifies the third cut and
one of the two matched cuts. This proves \eqref{eq:steps} at cost
below $r-1$. In particular $x+y+z\ge h^2$ at such a viewpoint, for
any coloring with a balanced omission. Thus
\[
             m_p\ge\min\{h^2,r-1\}
\]
in general, and $h^2\le m=o(r)$ in our coloring. At cost at least
$r-1$, either $x\ge m$ or $y+z\ge r-1-m\ge m$, proving
\eqref{eq:steps} in the remaining case.

Number the columns starting with zero and give column $x$ height
$w(x)$. The diagram is the union of two staircases, one with $m$
unit steps and one with $h$ steps of width and height $h$. Write
$M$ for its area and $B(t)=\binom{t+1}{2}$. We will prove
\begin{equation}\label{eq:leading}
      R-H\ge(1-o(1))MW,\qquad
      \max\{B(m),h^2B(h)\}\le M\le m^2.
\end{equation}
The inequalities for $M$ follow by comparing the diagram with the
two staircases and with the $m\times m$ square. In fact
$M=B(m)+hB((h^2+h-1-m)_+)$, where $t_+=\max\{t,0\}$. Only the $h$
outermost $h\times h$ squares can extend past the unit staircase,
each by a triangle of cells. If $m=0$, then $M=0$ and
\cref{thm:recovery} suffices. Hence assume $m>0$.

Let $\Phi(x,y)$ be the area left after deleting the first $x$ columns
and the first $y$ rows. For the failure counts above, the next
column has height $(w(x)-y)_+\le z$. By symmetry the next row has
length at most $z$ as well.

We will use two ways to cover the diagram. For all nonnegative
integers $x,y,z$ we have
\begin{equation}\label{eq:trianglecount}
\begin{aligned}
           M&\le xy+\Phi(x,0)+\Phi(0,y),\\
           M&\le xy+yz+zx+\Phi(x,y)+\Phi(y,z)+\Phi(z,x).
\end{aligned}
\end{equation}
The first inequality covers the diagram by a rectangle and two
remaining regions. See \cref{fig:ranks}. For the second, we construct
a set of triples $(i,j,\ell)$ projecting bijectively onto the diagram
in any two coordinates. If $h=0$, use $h=1$ for this construction,
which leaves the diagram unchanged. For each cell $(i,j)$ take
the largest $\ell\ge0$ such that $i+j+\ell\equiv m-1\pmod h$ and
\[
       i+j+\ell<m \quad\text{or}\quad
       \lfloor i/h\rfloor+\lfloor j/h\rfloor+\lfloor \ell/h\rfloor<h .
\]
Such an $\ell$ exists precisely on our diagram. We can take $m-1-i-j$
in the unit staircase and the required residue below $h$ in the other.
The maximality condition is symmetric in all three coordinates, since
adding $h$ to any one of them has the same effect on both sums. This
proves the assertion about projections. In particular, entering $\ell+1$
in cell $(i,j)$ gives a Latin tableau in the sense of Chow et al.\
\cite{CFGV}*{Definition 8}, with content equal to its shape.

Compare $i,j,\ell$ with $x,y,z$, respectively. At least two coordinates
are below their cutoffs, or at least two are greater than or equal to
their cutoffs. Counting by the corresponding projection gives the
three rectangles and the three remaining areas in \eqref{eq:trianglecount}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \begin{scope}
  \fill[black!14] (0,0)--(3,0)--(3,1)--(1,1)--(1,2)--(0,2)--cycle;
  \draw[step=1,gray,thin] (0,0) grid (3,3);
  \foreach \i in {1,2,3}{
    \node[below] at (\i-.5,0) {$\i$};
    \node[left] at (0,\i-.5) {$\i$};}
  \foreach \i/\j in {1/3,2/2,3/1}
    \fill (\i-.5,\j-.5) circle (2.5pt);
  \draw[thick] (0,2)--(1,2)--(1,1)--(3,1);
  \node[above] at (1.5,3.04) {Tail rank};
  \node[rotate=90] at (-.66,1.5) {Head rank};
 \end{scope}
 \begin{scope}[shift={(5.55,0)},scale=.31]
  \fill[black!14] (0,0) rectangle (4,2);
  \fill[black!24] (4,2)--(4,6)--(6,6)--(6,3)--(9,3)--(9,2)--cycle;
  \fill[black!55] (4,2) rectangle (5,6);
  \foreach \x/\y in {0/0,0/3,0/6,3/0,3/3,6/0}{
    \begin{scope}[shift={(\x,\y)}]
     \draw[step=1,black!42,ultra thin] (0,0) grid (3,3);
     \draw (0,0) rectangle (3,3);
    \end{scope}
  }
  \foreach \x/\y in {9/0,3/6,0/9}
    \draw (\x,\y) rectangle +(1,1);
  \filldraw[fill=black!24] (6,3) rectangle +(1,1);
  \draw[thick] (0,2)--(9,2) (4,0)--(4,7);
  \draw[<->] (0,-.62)--(4,-.62) node[midway,below] {$x$};
  \draw[<->] (-.62,0)--(-.62,2) node[midway,left] {$y$};
  \draw[thin] (4.5,5.35)--(6.75,7.6) node[right] {$w(x)-y$};
 \end{scope}
\end{tikzpicture}
\caption{On the left, the three corners with $u_i=u_j$ for $h=3$.
Only one lies among the four failures, so the other two boards have
at least six failures together. On the right, the staircase for $h=3$
and $m=10$. The unit staircase adds four cells. For $x=4$ and $y=2$
the shaded region at the upper right has area $\Phi(4,2)=12$.
Increasing $x$ by one removes the dark column of four cells.}
\label{fig:ranks}
\end{figure}

Suppose, for a contradiction, that $R-H\le(1-\eta')MW$ along a
subsequence for some fixed $\eta'>0$. By \cref{thm:recovery},
\[
                 R+H=O(m^2W)=o(S).
\]
In particular, throughout the proof of \eqref{eq:leading} we may
discard $o(R+H)$ partitions at a cost of $o(m^2W)$.

\subsection{Counting replacements on a segment.}

At a balanced site we will move from $p$ toward a label. In a full
coloring we will move along a support toward one endpoint, omitting
the other. We give the count for both cases at once.

Omit $p$ and take a point of $v=pb$ other than $b$, possibly $p$
itself, with $b\in B$ after naming the colors cyclically. Assume the
point is generic and regular for the remaining labels, with $x,y$
failures on $AB,BC$, respectively, and $x+y=o(r)$. Move toward $b$.
Call a change from passing to failing a \emph{gain}. Stop after $2m$
gains on these two boards in total or just before reaching $b$,
whichever comes first.

The set of $CA$ failures can only decrease. Indeed, up to a first
contrary tie we retain regularity with a smaller fixed margin, since
we add at most $2m+1=o(r)$ nonpositive tests. Thus the tie lies on
its segment by arc order. But at departure a passing $CA$ segment
misses the ray to $b$. This also proves regularity up to the stop.

Suppose we reach $b$ early, with $e$ remaining $CA$ failures. We
claim that they were all initial at our sparse reference $q$. Indeed,
the signs off $b$ persist on arrival. After also deleting $b$, the
degree bound at arrival gives arc order along $qb$ by persistence.
Thus a $CA$ test passing at $q$ could only change sign on its segment,
which misses the ray to $b$ by arc order at $q$ before deleting $b$.
Each of the $e$ failures is strict at $b$ by general position, so
$b$ witnesses its extendibility. In the full coloring this also
holds before omitting $p$. Dividing \eqref{eq:extensions} by the
number of allowed omissions gives
\[
           e(r-1)W\ll H,\qquad e=O(m^2/r)=o(m).
\]

Start with the cells counted by $\Phi(x,y)$. At each gain on $AB$
remove the next column, and at each gain on $BC$ remove the next
row. We never put cells back when a failure disappears. Thus the
column and row cutoffs are at least the current numbers of $AB$ and
$BC$ failures, respectively. By \eqref{eq:steps}
just before each gain, the strip we remove has length $\lambda$ at
most the current number $z$ of $CA$ failures.
The count $z$ is unchanged at the gain, since the contacts are simple
by general position. After $2m$ gains the diagram is empty. At an
early stop every remaining column has height at most $e$, leaving at
most $me$ cells. Thus
\begin{equation}\label{eq:rank-sweep}
                  \sum\lambda\ge\Phi(x,y)-o(m^2).
\end{equation}

At each gain the tying segment $g$ crosses $v$ properly. Use $v,g$
as supports and extend any remaining $CA$ failure by the missing
color of $g$. Indeed, the failure avoids both supports by arc order
and is determined by its triangle. A gain on $AB$ gives an $ACC$
triangle, and one on $BC$ gives an $AAC$ triangle. In either case
we have $r-3$ labels left per color.

Put $\rho=\sqrt{m/(r-1)}$. Let $F_v$ count the resulting partitions
with all remaining rows rainbow at gains with $z\le \rho(r-1)$,
taking the union over all starts used on $v$. Let $R_v$ count the
partitions in $R$ with support $v$. For each start we claim
\begin{equation}\label{eq:sweep-end}
          F_v+O(\rho)R_v\ge\big(\Phi(x,y)-o(m^2)\big)\frac{W}{r-1}.
\end{equation}
Indeed at these gains the cost after omission is $o(r)$. Each
failure has $r-o(r)$ partners, and almost all remaining matchings
pass by the union bound. This gives at least
\[
         (r-o(r))((r-3)!)^2=(1-o(1))\frac W{r-1}
\]
partitions per failure. At a gain with $z>\rho(r-1)$, regularity
still gives $\gg zW/(r-1)$ partitions in $R_v$ by \cref{sec:motion}.
Here $\lambda\le m<\rho z$, so the term $O(\rho)R_v$ accounts for the
strips omitted from the count. Distinct contacts give disjoint
partitions along $v$. This proves \eqref{eq:sweep-end} with a uniform
constant for fixed regularity margins. When we sum over segments,
$\sum_v R_v\le 2R$.

\subsection{At a balanced site.}\label{sec:balanced-cost}

Recall $s_i,U,R^{(i)}$ from \cref{sec:balanced}. By \cref{prop:site},
the triangles through $p$ give $R^{(3)}\ge H_p-o(m^2W)$. The singleton
construction in the same proof gives $R^{(1)}\ge(1-o(1))UW$, so
$U=O(m^2)$. To count partitions in $R^{(2)}$ we move from $p$ toward
each $b\in B$, applying \eqref{eq:sweep-end} with $x=s_C,y=s_A$.
The block of $p$ determines the segment, even when we cycle through
the three colors. Summing over the $r-1$ endpoints of each color gives
\[
 R_p-H_p\ge\left(U+\sum_{\rm cyc}\Phi(s_C,s_A)\right)W-o(m^2W)
           \ge MW-o(m^2W)
\]
by \eqref{eq:trianglecount}. Since $M\ge m^2/2$, this is a contradiction.

\subsection{At a support in the full coloring.}\label{sec:tails}

We may now assume that no subsequence admits a sparse balanced site.
Since $N=o(S)$, we are in the coloring of \cref{prop:favorable}.
We will count partitions among the unused repetitions of
\cref{sec:recolor}. Recall that when both attempts at a source
succeed we are free to keep either one. We keep the one whose
target board has more strict failures at departure, breaking ties
arbitrarily.

Recall from \cref{sec:motion} that $P,Q,Z$ count strict failures on
$AB,CA,BC$, respectively. Consider a regular position on a support
$v=ab$ on $AB$ passing at $q$. Suppose $P,Q\gg r$, $Z=o(m)$, and the
only other possible tie is on $CA$. Let $n_v$ count strict $AB$
failures avoiding $a,b$ at this position.
If $n_v<m$, then
\[
           d_{AB}(a)\gg r,\qquad d_{AB}(b)=0
\]
by \cref{prop:favorable} and \eqref{eq:endpoint}. Indeed
$P^\flat\gg r$ and $d_{AB}(a)d_{AB}(b)\le n_v=o(r)$. Both degrees
remain fixed on the open segment, and every $ca$ passes by arc order
at the starting position and constancy of its sign.

Omit $p=a$ and start just beyond this position toward $b$. A second
tie on $CA$ goes to its passing side. Since $d_{AB}(b)=0$, the
$AB$ failures remaining after the omission are precisely the $n_v$
failures avoiding both endpoints. Thus \eqref{eq:sweep-end}
applies with $x=n_v,y=Z$, and
$\Phi(n_v,Z)\ge\Phi(n_v,0)-mZ=\Phi(n_v,0)-o(m^2)$.
For $n_v\ge m$ the region counted by $\Phi(n_v,0)$ is empty and
we require nothing of $v$. Reflect for supports on $CA$.

How many of these partitions can we use together? At a crossing
$x$ of an $AB$ and a $CA$ support we have the $G_x$ partitions of
\eqref{eq:contact}, with two repeated triangles. At a gain on $AB$
we have just one $ACC$. We can recognize $v$ among the two $AB$
supports, since only $a$ has linear $AB$ degree. Indeed, at most
$n_v+2m$ failures avoid $a$. All these partitions lie in $N^-$,
and hence are unused.

At a gain on $BC$ there is one $AAC$, and $v$ is the unique $AB$
support. In this case $Q=z\le\rho(r-1)$, since every $ca$ passes.
The reflected constructions have different color patterns. Suppose a
partition with one $AAC$ was kept in \cref{sec:recolor}. Its
source was a crossing, since insertion at a site leaves a singleton
or an $AA$ support. We claim that the target was on $CA$ and the
other target was $ab$.

For direct insertion this follows from the $AAC$ triangle. In a
motion, the initial pair $f$ must have ended as a support, since
adding a partner to $f$ would give a second repetition. As $ab$
passed at $q$, $f$ is the $BC$ support. Thus the motion was along
$ab$ toward $a$, and the target on $CA$ became the $AAC$ triangle.
In both cases at departure
\[
               P\ge d_{AB}(a)\gg r,\qquad Q\le z=o(r).
\]
Indeed each $CA$ failure at departure persists toward $a$ by the
sign rule of \cref{sec:motion} and affineness. By our choice of the
success to keep, $ab$ must have been rejected, even though
$d_{AB}(b)=0$. By \eqref{eq:rejections} this accounts for only
$O(\bar H/r)$ kept partitions. Including the reflected case and
using \eqref{eq:unused}, we obtain
\[
             N-\bar H\ge\sum_x G_x+\sum_v F_v-o(m^2W),
\]
where each segment is counted once, regardless of the number of
starting positions on it.

\subsection{Summing over the square of ranks.}

Apply \cref{lem:grid} with fixed $0<\delta<1/2$. Suppose first that
we obtain a site $a$. After deleting it we have
$P,Q\le(1-\delta)(r-1)+o(r)$ and $Z\le s$. Since no sparse balanced
site is available on any subsequence, we may assume $Q\gg r$ after
reflection. At this singleton the choices of $ABB,ACC$ and of
$AAC,BBC$ in \cref{sec:motion} give
\[
              Q(P+Z)W\ll N,\qquad P+Z=O(m^2/r)=o(m).
\]
Take a clean $b$ at $a$ with between $\delta(r-1)$ and
$(1-\delta)(r-1)$ successors on the $B$ arc and $ab$ passing at $q$.
Only $o(r)$ labels in this range are excluded. Just off $a$ on $ab$
precisely those successors fail against $a$, and every $ca$ passes
since $bc$ passed at $a$. This gives $(1-2\delta)(r-1)-o(r)$ regular
starts with $n_v=o(m)$. Each contributes at least
$(M-o(m^2))W/(r-1)$ up to the error $O(\rho)R_v$ in \eqref{eq:sweep-end}.

Otherwise we obtain a crossing for each pair of ranks. Each strict
$BC$ failure at such a crossing $x$ avoids the supports and its test
decreases along both passing rays toward $B,C$ by \cref{sec:motion}.
Thus it gives a display. The $r-2$ allowed omissions each give
$\gg ((r-3)!)^2$ sources in $U_0$ by regular completion. Distinct
crossings or failed pairs give distinct displays. By \cref{lem:source}
summed over omissions,
\[
                \sum_x Z(x)\frac{W}{r-1}\ll\bar H.
\]
The mean of $Z$ is $O(m^2/r)$, so discarding the crossings with
$Z>\rho m$ costs only $O(\rho r^2)=o(r^2)$ crossings.

At a remaining crossing $x$ of $v,w$ put $u=\min\{n_v,m\}$ and
$t=\min\{n_w,m\}$. We claim that
\[
                  G_x\ge(1-o(1))ut\frac W{(r-1)^2}.
\]
If $n_v+n_w\le\rho(r-1)$, deletion of the supports leaves cost
$o(r)$. For each pair of failures there are $r-o(r)$ choices of
each extra partner and almost all matchings on the remaining $r-4$
labels per color pass. Otherwise the larger of $n_v,n_w$ exceeds
$\rho(r-1)/2=m/(2\rho)$, so \eqref{eq:contact} suffices even after
allowing for its constant factor. By \eqref{eq:sweep-end} and the
first inequality of \eqref{eq:trianglecount},
\[
 G_x+\frac{F_v+F_w+O(\rho)(R_v+R_w)}{r-1}
       \ge\big(M-o(m^2)\big)\frac W{(r-1)^2}.
\]
Each support occurs at most $r-1$ times by \cref{lem:grid}, so each
$F_v$ has coefficient at most one in the sum. Also $\sum_v R_v\le 2N$.
Thus summing in either case gives
\[
         N-\bar H\ge\big((1-2\delta)^2M-o(m^2)\big)W.
\]
Since $M\ge m^2/2$, taking $\delta$ sufficiently small gives the
desired contradiction, proving \eqref{eq:leading}.

\subsection{Consequences.}\label{sec:consequences}

Combining \eqref{eq:surplus} and \eqref{eq:leading} gives
\[
            T-S\ge(1-o(1))MW\ge (1-o(1))h^2 B(h)W .
\]
The last bound holds along every sequence in general position with
$T-S=o(S)$. Indeed, any sequence violating it would admit a subsequence
with the coloring above by \cref{thm:location,thm:recovery}.

What if we keep all $r-1$ labels in each class? Along any such
sequence we can choose the classes and a point missed by at most
\[
            (1+o(1))(r-1)^2\sqrt{2(T/S-1)}
\]
of their $(r-1)^3$ triangles. Indeed, on our subsequence choose an
omission and a viewpoint attaining $m$. Each of the $m$ failures
spoils precisely $r-1$ triangles and no triangle has two failures,
by arc order. Now use $M\ge B(m)\ge m^2/2$ and $S=(r-1)^2W$.

\begin{proposition}\label[proposition]{prop:quadratic}
There is an absolute constant $c>0$ such that for all sufficiently
large $r$, every configuration in general position admits a balanced
omission and coloring with
\begin{equation}\label{eq:quadratic}
             T-S\ge c\big(H_p+R_p+W\min\{m_p^2,(r-1)^2\}\big).
\end{equation}
\end{proposition}

\begin{proof}
Otherwise take a sequence with $r\to\infty$ along which the best
constant tends to zero. Since $H_p\le S$, $R_p\le T$ and $(r-1)^2W=S$,
necessarily $T-S=o(S)$. Pass to the subsequence of
\cref{thm:location,thm:recovery}. Choose $p$ attaining $m$. Then
$R_p\le R$ and $H_p\le(1+o(1))H$. To see the latter assertion in a
full coloring, fix a Helly witness of at most three tests in each
infeasible matching. Exchange $p$ with any $t\in A$ outside their
rows, allowing $t=p$. The witness survives, and for fixed $p,t$ the
exchange is reversible. Thus $(r-3)H_p\le r\bar H$. By
\eqref{eq:surplus} we have $R+H\ll T-S$, and by \eqref{eq:leading}
we also have $Wm^2\ll T-S$, a contradiction.
\end{proof}

Since $m_p\ge\min\{r-1,h^2\}$, \eqref{eq:quadratic} gives
\cref{thm:stability} in general position. For arbitrary $X$, take a
sufficiently close perturbation $Y$ in general position. By
\cref{sec:prelim} we have $T(Y)\le T(X)$ and $a(Y)\le a(X)$.
Thus both the stability bound and the asymptotic lower bound in
\cref{thm:sharp} hold for closed triangles as well. The assertion
about missed triangles follows in the same way by closedness for
each fixed family of triangles.

\emph{Stability of the insertion.} We can now prove the pairing
asserted in the introduction. In general position, if $T-S=o(S)$,
the omission in \cref{prop:quadratic} has $m_p=o(r)$ and
$H_p+R_p\ll T-S$. At a minimizing viewpoint the positive insertion
of \cref{sec:feasible} misses only $O(H_p)$ matchings. Discard its
at most $R_p$ images with a repeated color. This pairs all but
$O(T-S)$ matchings with all but $O(T-S)$ partitions, changing at
most two rows. The bound is uniform, since along any sequence with
$T-S\gg S$ we could leave both families unpaired. Under the
perturbation above, every matching and every partition with a common
point in $Y$ retains one in $X$. Thus the same pairing works in $X$,
missing at most $T(X)-T(Y)$ further partitions.

\subsection{Equality.}

At equality we can require a common \emph{interior} point even when
some labels coincide. To characterize equality we also need to account
for the partitions with a repeated color.

\begin{corollary}\label[corollary]{cor:equality}
    For $3\le r\le 9$ and for all sufficiently large $r$, we have
    $T=S$ if and only if we can omit a label $p$ and color the remaining
    labels with three colors, $r-1$ of each, so that
    \begin{enumerate}
        \item all rainbow triangles of these three colors have a common
        interior point, and
        \item upon giving $p$ a fourth color, every Tverberg partition
        of $X$ is rainbow.
    \end{enumerate}
\end{corollary}

\begin{proof}
    We first claim that the set of Tverberg partitions is unchanged
    under all sufficiently small perturbations if and only if deleting
    any one label leaves no Tverberg partition into $r$ blocks.

    Indeed, a partition that persists under small perturbations has
    the block sizes in \cref{sec:prelim}, by perturbing into general
    position. Its two segments, if present, must cross properly, since
    otherwise a small translation could separate them. Similarly,
    each triangle contains the meeting point in its interior. Thus
    every label is needed. A partition after a deletion would contradict
    this upon returning the deleted label to any block.

    Conversely, suppose that no such deletion is possible. For any
    Tverberg partition choose an extreme point of the intersection of
    the block hulls. Each block is minimal for containing this point,
    so it is a simplex containing the point in its relative interior.
    Since the block sizes sum to $3r-2$, we again have a singleton or
    two segments, with all other blocks triangles. The segments cannot
    be collinear, since we could then move in either direction on their
    line, contradicting extremality. Hence the partition persists, and
    \cref{sec:prelim} rules out new partitions.

    Suppose now that $T=S$. In general position we have the lower
    bound $T\ge S$, and equality implies the first condition. For large
    $r$ these follow from \cref{thm:main,thm:stability,sec:prelim}.
    For $3\le r\le 9$ we use Na \cite{NaPlane}*{Theorems 1.1 and 1.2}.
    Thus every sufficiently close configuration in general position
    has exactly the same partitions as $X$. By closedness and density
    this holds for all sufficiently small perturbations.

    Take a sequence of such configurations in general position
    converging to $X$. Passing to a subsequence, fix $p$ and the
    classes $A,B,C$ witnessing the first condition, ordered so that
    all rainbow triangles are positive. By \cref{sec:positive} exactly
    $S$ partitions are rainbow, so the second condition holds also
    in $X$. Moreover, rejoining the partners of $p$ by missing colors
    gives a bijection from these partitions to the $S$ rainbow
    matchings. Indeed, every matching admits a positive insertion by
    \cref{sec:feasible}, and rejoining depends only on the labels.

    We claim that every rainbow triangle of $A,B,C$ remains
    nondegenerate in the limit. Complete it to a matching and consider
    the corresponding partition in $X$. An unchanged triangle is
    nondegenerate. Replacing $p$ in a triangle by the singleton
    preserves nondegeneracy since the singleton lies strictly inside
    the triangle. Returning the partner of $p$ from one segment to
    the other gives a nondegenerate triangle since the segments cross
    properly.

    It remains to consider a partner $z$ returned from a triangle
    through $p$ to one of two segments crossing at $x$. If $z$ lies
    on the line of this segment, exchange it with the endpoint on
    the ray from $x$ through $z$. The segment still crosses the other
    at $x$, and the triangle still contains $x$ in its interior since
    only the distance to one vertex along its ray has changed. This
    new partition must also be rainbow. But the exchanged endpoint
    now has the missing color of the modified segment, so rejoining
    gives the same matching, a contradiction.

    Thus all these triangles are positive in $X$. By compactness they
    have a common point $q$, possibly on the boundary. Call a side
    active if it contains $q$. For two segments $ab$ and $b'c$ on
    $AB$ and $BC$ meeting at any point $y$, we have
    \[
        \det(b-a,c-b')>0.
    \]
    Indeed $c$ lies strictly to the left of $ab$, and $c-y$ is a
    positive multiple of $c-b'$.

    If only one board has active sides, move $q$ slightly toward any
    label of the missing color. If two do, say $AB$ and $BC$, measure
    angles from one active $BC$ direction. By the determinant inequality,
    all active $AB$ directions have angles in $(-\pi,0)$. Let $u$ have
    the least such angle. Then $-u$ points strictly left of every active
    $BC$ side and weakly left of every active $AB$ side. Rotating $-u$
    slightly clockwise gives a direction in which we can move $q$ into
    all interiors.

    Finally, if all three boards have active sides, choose one from
    each. These segments use disjoint labels, since a shared endpoint
    would be their intersection $q$ and lie on the side joining the
    other two colors. Together with any rainbow matching of the remaining
    $r-3$ labels of each color they give a partition after deleting
    $p$, a contradiction. This proves the first condition.

    Conversely, assume both conditions and order the colors as before.
    A partition after deleting a label other than $p$ would give a
    repetition upon returning it to a block containing a classmate.
    A partition after deleting $p$ would itself be rainbow, since we
    could put $p$ back anywhere. Each color would then be missing from
    exactly one block. This leaves either a singleton and a segment of
    the other two colors, impossible by nondegeneracy, or three
    concurrent segments, one on each board. In the latter case the
    determinant inequality gives a strict left turn from each direction
    to the next in cyclic order. This is impossible since the common
    interior point lies strictly left of all three segments, so their
    directions lie in an open semicircle.

    Thus the partitions persist. Perturb into general position,
    preserving the first condition, and apply the exact count in
    \cref{sec:positive} to obtain $T=S$.
\end{proof}

\section{Attaining the bound with complementary strips}\label{sec:example}

How can we attain the leading term in \cref{thm:sharp}? In view of
\eqref{eq:rank-sweep}, we would like to start with $h^2$ failures
on a single board. As we move along a ray, suppose that just before
each group of $h$ failures disappears, a new group of $h$ failures
appears on another board. Counting each new failure against the old
ones still present would give
\[
    h\bigl(h^2+h(h-1)+\cdots+h\bigr)=h^2\binom{h+1}{2}.
\]
We will realize this pattern with each pair of failures contributing
about $W$ additional partitions.

\begin{proposition}\label[proposition]{prop:example}
Let $1\le h\le (r-1)/10$ be an integer and put $x=h^2/(r-1)$.
There are configurations $X$ of $3r-2$ points in general position with
\[
    r-1-a(X)=h,\qquad
    \frac TS=1+\bigl(1+O(x)\bigr)\frac{h^2 B(h)}{(r-1)^2}
    \qquad(x\to0),
\]
where $B(h)=\binom{h+1}{2}$. The implied constant is absolute.
\end{proposition}

\subsection{The levels.}

We work in the plane $y_A+y_B+y_C=0$, oriented by the ordered
coordinates $A,B$, or equivalently $B,C$ or $C,A$. Place one point
at $p=0$. Most of the points of each color $i$ will be near a vertex
$u_i$ of an equilateral triangle. We call the remaining points of
that color \emph{satellites}. In cyclic coordinates $i,j,\ell$, put
\[
 \begin{aligned}
 u_i&=(3/2,-3/4,-3/4),\\
 v_i^-(t)&=(1,-1-2\tau t,2\tau t),\\
 v_j^+(t')&=(-1-2\tau t',1,2\tau t'),
 \end{aligned}
\]
where $\tau>0$ is small. At $\tau=0$ the six satellite positions
form a regular hexagon. The only opposite pairs are $v_i^-v_j^+$.
We call these pairs \emph{exceptional} and their segments \emph{chords}.
Index the boards by their missing color, so that board $A$, for
instance, consists of the $BC$ pairs. In coordinates $y=\tau Y$
the test of an exceptional pair on board $\ell$ satisfies
\[
                    \frac{\det(v_i^-(t)-y,v_j^+(t')-y)}{2\tau}=Y_\ell-(t+t')+O(\tau)
\]
for bounded $Y$. We call $t+t'$ the \emph{level} of the chord.

To see how to choose the levels, take $h$ strips on each of boards
$A,C$, where a strip consists of $h$ chords of the same level through
one satellite of $B$. Use distinct satellites of $B$ for all $2h$
strips, and a single level on board $B$. Form a bipartite graph by
joining an $A$ strip and a $C$ strip if their levels together with
the level on board $B$ have positive sum. Then the three corresponding tests
will be incompatible. The neighborhoods are nested by level.

We want some edge to survive the deletion of any $h-1$ labels of $B$.
In decreasing order the degrees on one side must therefore be at least
$h,h-1,\ldots,1$. Indeed, if the $j$th degree were smaller, we could
delete the first $j-1$ strips and all the neighbors of the $j$th strip.
We can attain these degrees by joining strip $j$ on $A$ to strip $n$
on $C$ exactly when $j\le n$. The diagonal gives $h$ disjoint edges.
We will arrange that the same graph records which $C$ strips still
fail when we meet an $A$ strip on the ray from $p$ to $u_C$.

Index both sets of strips from $2$ to $h+1$. We also need two extra
satellites to account for the possibility that a class contains $p$.
Put
\[
 \gamma_n=2-4^{-n}\quad(1\le n\le h+1),\qquad
 \alpha_j=-1+\tfrac32\,4^{-j}\quad(2\le j\le h+1).
\]
Use one satellite per indicated index in the following table and
fill each class $i$ to size $r-1$ with copies of $u_i$.
\[
\begin{array}{c@{\qquad}l@{\qquad}l}
 \text{Board}&\text{Minus satellites}&\text{Plus satellites}\\[2pt]
 A & v_B^-(\alpha_j),\ 2\le j\le h+1 & h\text{ copies of }v_C^+(0)\\
 B & h\text{ copies of }v_C^-(0) & h\text{ copies of }v_A^+(-1)\\
 C & h\text{ copies of }v_A^-(0),\ v_A^-(-1/2)
       & v_B^+(\gamma_n),\ 1\le n\le h+1
\end{array}
\]

On board $C$ the ordinary strips have levels $\gamma_2,\ldots,\gamma_{h+1}$.
The extra chords have level $\gamma_1$ or $\gamma_n-1/2$.
In the limit the line $Y_A=\alpha_j$ meets the ray to $u_C$ at
$Y_C=-2\alpha_j$ and the line $Y_B=-1$ at $Y_C=1-\alpha_j$.
The point of our choice of levels is that
\begin{equation}\label{eq:strip-levels}
            \gamma_{j-1}<-2\alpha_j<1-\alpha_j<\gamma_j .
\end{equation}
Indeed the distances below $2$ are $4,3,3/2,1$ times $4^{-j}$,
respectively. All the extra chords pass before we meet the first
$A$ strip. See \cref{fig:strips}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \begin{scope}[scale=1.45]
  \pgfmathsetmacro{\satradius}{2/sqrt(3)}
  \foreach \a/\b in {0/A,120/B,240/C}{
    \draw[gray,dotted] (0,0)--(\a:1.50);
    \draw[thick] (\a-30:\satradius)--(\a+150:\satradius);
    \fill (\a:1.5) circle (1.55pt) node[anchor=\a+180] {$\,u_{\b}\,$};
    \foreach \sign/\th in {+/30,-/-30}{
      \fill (\a+\th:\satradius) circle (1.4pt);
      \node at (\a+\th:1.46) {$v_{\b}^{\sign}$};}
  }
  \draw[thick,-{Stealth[length=5pt]}] (0,0)--(240:1.32);
  \fill (0,0) circle (1.55pt) node[left=5pt] {$p$};
 \end{scope}
 \begin{scope}[shift={(3.12,-3.18)},scale=1.27]
   \foreach \m in {2,3,4}{
      \pgfmathsetmacro{\uval}{\m-.292481}
      \fill[black!9] (\uval-.27,\m-1) rectangle (\uval+.27,\m);
      \draw[gray] (\uval,.76)--(\uval,4.24) node[above,text=black] {$\alpha_{\m}$};
   }
   \foreach \m in {1,2,3,4}{
      \draw[gray] (.92,\m) node[left,text=black] {$\gamma_{\m}$} -- (4.29,\m);
   }
   \draw[thick] (.92,.92)--(4.23,4.23) node[right] {$B$};
   \draw[thick,->] (1.26,.76)--(4.29,3.79) node[right] {$u_C$};
   \foreach \m in {2,3,4}{
      \pgfmathsetmacro{\uval}{\m-.292481}
      \fill (\uval,\uval) circle (1.7pt);
      \draw[fill=white] (\uval,\uval-.5) circle (1.7pt);
   }
 \end{scope}
\end{tikzpicture}
\caption{The centers at $\tau=0$ and the limiting levels for $h=3$
in coordinates $(-\log_4(1+Y_A),-\log_4(2-Y_C))$. Each $A$ strip meets
the ray to $u_C$ (open dot) and the $B$ chords (solid dot) in the same
gap between $C$ levels, leaving $3,2,1$ ordinary $C$ strips above.}
\label{fig:strips}
\end{figure}

Fix $r,h$ before letting $\tau$ tend to zero, since the gaps in
\eqref{eq:strip-levels} depend on $h$. Add a generic constant times
$\sqrt\tau$ to the parameter of each satellite, using a separate
constant for every copy. Finally perturb all points except $p$ by
$o(\tau^2)$ into general position. We continue to refer to the points
by their original names and to the chords by their limiting levels.

In the bounded region $Y_i<5$ for all $i$, chords on the same board
are disjoint and ordered, since the perturbations separate tied levels
by order $\sqrt\tau$, larger than the $O(\tau)$ error. Chords on
different boards cross properly there. Indeed the limiting lines fix
two coordinates between $-1$ and $2$, and the endpoints of each
chord tend to opposite nonzero vectors in the original coordinates.
Arc order and all nonexceptional tests persist by strict inequalities
at $\tau=0$.
Every meeting point lies in this region, since for each $i$ some
block avoids color $i$ and every point outside that color has
$y_i<5\tau$. Thus only $p$ can be a singleton, and every support
disjoint from $p$ is a chord.

\subsection{The deficit.}

Omit $p$, the $h$ copies of $v_A^-(0)$ and the minus groups of
$B,C$. The only surviving chords lie on board $C$ and have levels
below $2$. Thus all tests pass at $Y=(-1,-1,2)$ and $a(X)\ge r-1-h$.

Could a different choice of classes do better? Suppose that along a
sequence $\tau\to0$ three classes of size $r-h$ have a point $q$
common to all their closed rainbow triangles. Pass to fixed classes
with $q$ converging to $q^*$. At the limit each $u_i$ uniquely
maximizes $y_i$, and the two satellites minimizing $y_i$ span an
edge. Thus all nine outer positions are vertices of their convex hull.
The point $q^*$ cannot be any of these vertices. Otherwise each row
of a matching would need a copy of that vertex, and there are at most
$r-1-2h$ copies.

Nor can two classes share a vertex. The third would have to lie on
the line through the vertex and $q^*$ and avoid the vertex itself.
This leaves at most one other vertex and $p$, accounting for at most
$r-2h$ labels. Since there are just $6h+2$ satellites and
$6h+3<r-h$, each class contains a copy of some $u_i$. We can
therefore name the classes according to these vertices.

Suppose a satellite of color $i$ belongs to the new class $j\ne i$.
Taking it with $u_i,u_\ell$, where $\ell$ is the remaining color, gives
$q^*_i>q^*_j$. Indeed the weak inequality holds throughout this
limiting triangle, with equality only at $u_\ell$. Similarly a class
containing $p$ has minimum coordinate at $q^*$. Among the colors
sending a satellite to another class, take one with largest coordinate.
It receives neither a satellite nor $p$, and it loses a whole group
of at least $h$ labels, since two classes cannot share a vertex.
This leaves too few labels. Thus there are no such transfers.

Each class without $p$ has lost just $h-1$ labels and retains both
satellite types. A surviving exceptional pair together with the
opposite $u_i$ gives $q_i\ge -O(\tau)$ for its missing color $i$.
If $p$ belongs to class $i$, board $i$ survives and the triangle
$p v_j^+ v_\ell^-$, with $i,j,\ell$ cyclic, gives the same lower bound
on $q_j,q_\ell$. Since the coordinates sum to zero, $q=O(\tau)$.
Pass to a limit $Y$ of $q/\tau$. Each surviving chord forces the
corresponding coordinate of $Y$ to be at least its level. Also if
$p$ belongs to class $i$, then $Y_j,Y_\ell\ge0$. Indeed in coordinates
$j,\ell$ the other vertices of the triangle through $p$ tend to
$(1,0),(0,1)$, so their barycentric coefficients are $O(\tau)$.

The minus group of $A$ and the plus group of $B$ each have $h+1$
labels. At least one of each survives, giving $Y_C\ge\gamma_1-1/2>1$.
If $p$ belongs to $C$, then $Y_A,Y_B\ge0$. If it belongs to $B$,
then $Y_A\ge0$ and $Y_B\ge-1$. Both are impossible. Thus only $h-1$
labels have been deleted from $B$. At least one of the $h$ diagonal
pairs $v_B^-(\alpha_j),v_B^+(\gamma_j)$ survives, so $Y_A\ge\alpha_j$.
If $p$ was omitted, some copy of $v_A^-(0)$ remains, giving
$Y_C\ge\gamma_j$, and board $B$ gives $Y_B\ge-1$. If $p$ belongs
to $A$, we still have $Y_C\ge\gamma_j-1/2$ and now $Y_B\ge0$. Either way
\[
        Y_A+Y_B+Y_C\ge\alpha_j-1+\gamma_j>0,
\]
a contradiction.

\subsection{Incompatible triples.}

A chord on $A$ of level $\alpha_j$ and a chord on $C$ of level $c$
form an incompatible triple with any chord on $B$ precisely when
$c>1-\alpha_j$. Indeed the three limiting tests have sum
$1-\alpha_j-c$, which is never zero. If the sum is negative,
incompatibility holds on the entire plane for small $\tau$, since
the three normals still have a positive dependence with coefficients
tending to one. If it is positive we can increase all three levels
equally to obtain coordinates summing to zero, giving a strict witness
in the bounded region. Any two boards pass together by taking both
coordinates equal to $3$. In particular, taking $Y_B=Y_C=3$ leaves
only the $h^2$ failures on $A$. Thus the minimum cost $m_p$ for this
coloring equals $h^2$ by \cref{sec:stability} when $h^2\le r-1$,
since we may move the viewpoint slightly to make it generic.

By \eqref{eq:strip-levels} the levels $c$ giving incompatibility are
$\gamma_j,\ldots,\gamma_{h+1}$. For each $j$ there are $h$ choices
of a chord on $A$ and $h(h+2-j)$ on $C$, giving $h^2 B(h)$ pairs
of chords in total.

Each rainbow row contains at most one chord, since its endpoints
can occur in exceptional pairs only on that board. In particular
the row is positive, as we can pass all three tests in the bounded
region. On each board with a matched chord, call the one farthest
toward the passing side the \emph{last chord}. Passing it suffices to
pass all matched chords on that board in our region. Thus a matching
is infeasible precisely when all three boards have a last chord and
these chords form an incompatible triple.
There are $h^2$ choices of the chord on $B$. Once the three disjoint
chords are prescribed, we have $r-3$ choices for the missing vertex
of each of their rows and $r-4$ rows left to match. Hence
\[
           H_p\le h^4 B(h)(r-3)((r-3)!)^2\le x^3 S,
\]
using $B(h)\le h^2$ and $(r-3)(r-1)<(r-2)^2$.

\subsection{Counting the lost turns.}\label{sec:loss}

Each lost turn gives an incompatible triple by \cref{sec:positive}.
All three tests are exceptional, since the tests on any two boards
pass together with all nonexceptional tests. Write $L^{(i)}$ for the
number of lost turns whose pair of opposite vertices is on board $i$.
The two supports are the last matched chords on their boards, since
all other rows pass at the corner. Any matched chord on $i$ likewise
passes there, so it precedes the pair of opposite vertices.

Choose any of the $r-3$ untouched rows and split it among these
three chords, giving each chord the vertex of its missing color.
They are now the three last chords of an infeasible matching.
Conversely, given this matching and $i$, remove the three last chords
from their rows. The three freed vertices form the split row.
The chord on $i$ gives the two opposite vertices, which return to
the supports by missing color. This recovers the lost turn and gives
$(r-3)L^{(i)}\le H_p$.

Only $L^{(C)}$ contributes to $L_p$ in \eqref{eq:uniform}. In this case
$p$ passes both supports, so the ray from $p$ through the corner
continues through the segment joining the opposite vertices.
Otherwise the test of this segment passes at $p$ and fails at the
corner, excluding coverage. Thus
\[
             T-R_p=S-H_p-L^{(A)}-L^{(B)}+L^{(C)}=S+O(x^3 S).
\]

For instance, when $h=1$ there is just one incompatible triple.
Requiring it gives $H_p=(r-3)((r-3)!)^2$. Using two chords as
supports and the third as the pair of opposite vertices fixes two
rows. Every completion gives a lost turn at the crossing by
\cref{sec:positive}, since all other possible chords are lower,
compatible $C$ chords. Thus each $L^{(i)}=((r-3)!)^2$, and the net loss
beyond $H_p$ is $H_p/(r-3)$, even with just four failures at $p$.

\subsection{The leading excess.}

It remains to count $R_p$. Each such partition has a repetition
away from $p$. Otherwise the two partners of $p$ would have the
same color, forcing both supports onto the same board by balance.
Mark each support disjoint from $p$ and the unique failed pair
of every repeated triangle disjoint from $p$, as in \cref{sec:prelim}.
All the marks are exceptional. If there are $u$ marks, we need
$u$ further labels to specify the blocks containing the marks or
$p$. These are the partners of $p$ and the third vertices of the
repeated triangles, since the number of supports disjoint from $p$
equals the number of partners of $p$. The remaining rows are rainbow.

There are at most $6h^2$ chords, and $2u\le6h+2$ since the marks
use distinct satellites. For each size of the block of $p$, listing
the supports first gives at most
\[
          \bigl(18h^2(r-1)\bigr)^u ((r-1-u)!)^2\le(50x)^u S
\]
possibilities, using $r-u\ge 7(r-1)/10$. Summing over $u\ge3$
costs $O(x^3 S)$. For $u=2$ the choices with a satellite among
the two further labels cost only $O(h^5(r-1)((r-3)!)^2)=O(x^3 S)$.

No partition counted by $R_p$ has singleton $p$. Every repeated
triangle would miss $C$ since only that board fails at $p$, contrary
to balance. Thus with at most two marks we have one support disjoint
from $p$ and one repeated triangle. By balance the color of the
partner of $p$ is missing from the repeated triangle and the missing
color of the support is doubled. We may assume that the two further
labels are copies of vertices $u_i$.

The partner of $p$ must be a copy of $u_C$. Indeed, along the ray
to a copy of $u_i$ the $i$th coordinate increases, yet board $i$
must still have a failure. Only board $C$ has positive levels.
Along this ray the $B$ contact tends to $Y_C=2$, after every $C$
chord passes. At the $A$ contact of level $\alpha_j$ exactly the
$C$ chords of levels $c>1-\alpha_j$ still fail by
\eqref{eq:strip-levels}. Thus the choices of support and failed
pair are precisely the $h^2 B(h)$ pairs of chords counted above.

Each such pair of chords occurs in $W$ matchings. Indeed, indexing
the rows by $B$, we prescribe one value of each of the two bijections
at distinct labels of $B$. In all but an $O(x)$ fraction of these
matchings both partners are copies of vertices and no other row
contains a chord. Indeed there are $O(h)$
satellites and $O(h^2)$ chords, and conditional on the prescribed
pairs any chord in another row has probability $O(1/(r-1))$.
Give the $C$ partner of the failed chord to $p$ and move the $A$
partner of the other chord to the failed chord, leaving the chord on
board $A$ as support. The repeated triangle covers the
crossing by the two-color rule. All remaining rows pass there, so
we have a partition. Conversely the marks and the two further labels
recover the matching, even if other rows contain chords. This gives
$(1+O(x))W$ partitions per pair of chords. Since
$h^2 B(h)W\asymp x^2 S$ and $T-R_p=S+O(x^3 S)$, this proves
\cref{prop:example}.\qed

\begin{proof}[Proof of \cref{thm:sharp}]
The construction gives the upper bound even in general position with
deficit exactly $h$. For the lower bound take a minimizer $X$ with
deficit at least $h$. By the upper bound and \cref{thm:main} we have
$T-S=o(S)$. Perturb $X$ into general position as in \cref{sec:prelim}.
The number of partitions cannot increase and the deficit cannot
decrease. The lower bound in \cref{sec:stability} now applies to the
perturbed configurations, and $h^2 B(h)$ is increasing in $h$.
\end{proof}

\subsection{Sharpness for a prescribed excess.}

\begin{corollary}\label[corollary]{cor:sharp}
There is an absolute constant $\varepsilon_0>0$ such that for all
sufficiently large $r$ and all $0\le\varepsilon\le\varepsilon_0$,
\[
 \left\lfloor(\varepsilon/2)^{1/4}\sqrt{r-1}\right\rfloor
 \le \max_{T\le(1+\varepsilon)S}\bigl(r-1-a(X)\bigr)
 \le \left\lfloor(\varepsilon/c)^{1/4}\sqrt{r-1}\right\rfloor ,
\]
where $c$ is as in \cref{thm:stability} and the maximum is over
configurations of $3r-2$ points in the plane. If $\varepsilon=o(1)$
and $(r-1)^2\varepsilon\to\infty$, the maximum is asymptotic to
$(2\varepsilon)^{1/4}\sqrt{r-1}$. The same conclusions hold if we
restrict to general position and require a common interior point
in the definition of $a(X)$.
\end{corollary}

\begin{proof}
Take $\varepsilon_0\le c/2$. The upper bound follows from
\cref{thm:stability} and integrality. Let $h$ be the integer on the
left. For $h=0$ perturb the equality example as in \cref{sec:prelim}.
Otherwise $x=h^2/(r-1)\le\sqrt{\varepsilon/2}$ and $h\le(r-1)/10$
for large $r$. Since $B(h)\le h^2$, for small enough absolute
$\varepsilon_0$, \cref{prop:example} gives $T/S\le1+2x^2\le1+\varepsilon$
with deficit $h$.

In the indicated limit the bounds just proved give $h_*\to\infty$
and $h_*=o(\sqrt{r-1})$ for the maximum deficit $h_*$. The minimum
relative excess in \cref{thm:sharp} is at most $\varepsilon$ for
$h=h_*$ and greater than $\varepsilon$ for $h=h_*+1$. Both are
asymptotic to $h_*^4/(2(r-1)^2)$, proving the claim.
\end{proof}

\subsection*{Acknowledgments.}

This work grew out of a project on Sierksma's conjecture that the author began at the 2026 NYC Discrete Math REU under the mentorship of Pablo Sober\'on, and was carried out after the program ended. The author thanks Pablo Sober\'on for suggesting the problem, for helpful discussions on the topic, and for providing invaluable mentorship in combinatorial geometry and mathematical research in general.

\subsection*{Disclosure of AI use.}

This paper was developed in extended collaboration with OpenAI's ChatGPT. The author directed the work and contributed much of the overall strategy of the proof. The model contributed substantially to the mathematics: it proposed some of the key ideas, developed many of the detailed arguments, and helped to simplify and organize the proof.

This is a preliminary version, the text of which was written primarily by ChatGPT under the author's direction. The author takes full responsibility for the contents.


\begin{bibdiv}
\begin{biblist}
\bib{ASW}{article}{
    author={Agarwal, Pankaj K.},
    author={Sharir, Micha},
    author={Welzl, Emo},
    title={Algorithms for center and Tverberg points},
    journal={ACM Trans. Algorithms},
    date={2008}, volume={5}, number={1},
    note={\href{https://doi.org/10.1145/1435375.1435380}{Article 5, 20 pp.}}
}
\bib{AC}{article}{
    author={Alberici, Diego},
    author={Contucci, Pierluigi},
    title={Solution of the monomer-dimer model on locally tree-like graphs. Rigorous results},
    date={2014}, journal={Comm. Math. Phys.},
    volume={331}, pages={975--1003},
    note={Numbering as in \href{https://arxiv.org/abs/1305.0838v2}{arXiv:1305.0838v2}}
}
\bib{ABET}{article}{
    author={Amenta, Nina},
    author={Bern, Marshall},
    author={Eppstein, David},
    author={Teng, Shang-Hua},
    title={Regression depth and center points},
    date={2000}, journal={Discrete Comput. Geom.},
    volume={23}, pages={305--323},
    doi={10.1007/PL00009502}
}
\bib{AN}{article}{
    author={Arendt, Wolfgang},
    author={Nikolski, Nikolai},
    title={Vector-valued holomorphic functions revisited},
    date={2000}, journal={Math. Z.}, volume={234}, pages={777--805}
}
\bib{BK}{article}{
    author={B{\'a}r{\'a}ny, Imre},
    author={Kalai, Gil},
    title={Helly-type problems},
    journal={Bull. Amer. Math. Soc.},
    date={2022}, volume={59}, pages={471--502}
}
\bib{BL}{article}{
    author={B{\'a}r{\'a}ny, Imre},
    author={Larman, David G.},
    title={A colored version of Tverberg's theorem},
    date={1992},
    journal={J. London Math. Soc. (2)},
    volume={45},
    pages={314--320}
}
\bib{BS}{article}{
    author={B{\'a}r{\'a}ny, Imre},
    author={Sober{\'o}n, Pablo},
    title={Tverberg's theorem is 50 years old: a survey},
    date={2018},
    journal={Bull. Amer. Math. Soc.},
    volume={55},
    pages={459--492}
}
\bib{Barcz}{article}{
    author={Barcz, Eugeniusz},
    title={On the two-dimensional version of the Sperner Lemma and Brouwer's theorem},
    date={2022}, journal={Ann. Math. Sil.}, volume={36}, number={2}, pages={106--114}
}
\bib{BarSam}{article}{
    author={Barvinok, Alexander},
    author={Samorodnitsky, Alex},
    title={Computing the partition function for perfect matchings in a hypergraph},
    date={2011}, journal={Combin. Probab. Comput.},
    volume={20}, pages={815--835},
    note={Numbering as in \href{https://arxiv.org/abs/1009.2397v3}{arXiv:1009.2397v3}}
}
\bib{BR}{article}{
    author={Beermann, Mareen},
    author={Reitzner, Matthias},
    title={Beyond the Efron-Buchta identities: distributional results for Poisson polytopes},
    date={2015}, journal={Discrete Comput. Geom.},
    volume={53}, pages={226--244},
    note={Numbering as in \href{https://arxiv.org/abs/1407.5792v2}{arXiv:1407.5792v2}}
}
\bib{Birch}{article}{
    author={Birch, B. J.},
    title={On $3N$ points in a plane},
    date={1959},
    journal={Proc. Cambridge Philos. Soc.},
    volume={55},
    pages={289--293}
}
\bib{BB}{misc}{
    author={Blagojevi{\'c}, Matija},
    author={Blagojevi{\'c}, Pavle V. M.},
    title={The number of Tverberg partitions beyond prime powers},
    date={2026},
    note={\href{https://arxiv.org/abs/2610.32086}{arXiv:2610.32086}}
}
\bib{Blu}{article}{
    author={Blumen, I.},
    title={A new bivariate sign test},
    date={1958}, journal={J. Amer. Statist. Assoc.},
    volume={53}, number={282}, pages={448--456},
    doi={10.1080/01621459.1958.10501451}
}
\bib{BF}{article}{
    author={Boros, Endre},
    author={F{\"u}redi, Zolt{\'a}n},
    title={The number of triangles covering the center of an $n$-set},
    date={1984},
    journal={Geom. Dedicata},
    volume={17},
    pages={69--77}
}
\bib{BLM}{book}{
    author={Boucheron, St{\'e}phane},
    author={Lugosi, G{\'a}bor},
    author={Massart, Pascal},
    title={Concentration inequalities: a nonasymptotic theory of independence},
    publisher={Oxford University Press, Oxford},
    date={2013}
}
\bib{BC}{article}{
    author={Brown, A. B.},
    author={Cairns, S. S.},
    title={Strengthening of Sperner's lemma applied to homology theory},
    date={1961}, journal={Proc. Natl. Acad. Sci. USA},
    volume={47}, pages={113--114}
}
\bib{Buck}{article}{
    author={Buck, R. C.},
    author={Buck, E. F.},
    title={Equipartition of convex sets},
    date={1949}, journal={Math. Mag.}, volume={22}, pages={195--198}
}
\bib{Bukh}{article}{
    author={Bukh, Boris},
    title={A point in many triangles},
    date={2006},
    journal={Electron. J. Combin.},
    volume={13},
    pages={N10}
}
\bib{BLN}{article}{
    author={Bukh, Boris},
    author={Loh, Po-Shen},
    author={Nivasch, Gabriel},
    title={Classifying unavoidable Tverberg partitions},
    date={2017}, journal={J. Comput. Geom.},
    volume={8}, number={1}, pages={174--205}
}
\bib{Ced}{article}{
    author={Ceder, J. G.},
    title={Generalized sixpartite problems},
    date={1964},
    journal={Bol. Soc. Mat. Mexicana (2)},
    volume={9},
    pages={28--32}
}
\bib{CFGV}{article}{
    author={Chow, Timothy Y.},
    author={Fan, C. Kenneth},
    author={Goemans, Michel X.},
    author={Vondr{\'a}k, Jan},
    title={Wide partitions, Latin tableaux, and Rota's basis conjecture},
    date={2003}, journal={Adv. in Appl. Math.}, volume={31}, pages={334--358}
}
\bib{CS}{article}{
    author={Clarkson, Kenneth L.},
    author={Shor, Peter W.},
    title={Applications of random sampling in computational geometry, II},
    date={1989},
    journal={Discrete Comput. Geom.},
    volume={4},
    pages={387--421}
}
\bib{Cor}{misc}{
    author={Correia, Tom{\'a}s},
    title={Four-part Tverberg partitions in the plane and in higher dimensions},
    date={2026},
    note={Zenodo preprint, version 2.0, \href{https://doi.org/10.5281/zenodo.25381968}{doi:10.5281/zenodo.25381968}}
}
\bib{Ego}{article}{
    author={Egorychev, G. P.},
    title={Proof of the van der Waerden conjecture for permanents},
    date={1981},
    journal={Siberian Math. J.},
    volume={22},
    pages={854--859}
}
\bib{Fal}{article}{
    author={Falikman, D. I.},
    title={Proof of the van der Waerden conjecture regarding the permanent of a doubly stochastic matrix},
    date={1981},
    journal={Math. Notes},
    volume={29},
    pages={475--479}
}
\bib{FGLNP}{article}{
    author={Fox, Jacob},
    author={Gromov, Mikhail},
    author={Lafforgue, Vincent},
    author={Naor, Assaf},
    author={Pach, J{\'a}nos},
    title={Overlap properties of geometric expanders},
    date={2012}, journal={J. Reine Angew. Math.},
    volume={671}, pages={49--83},
    doi={10.1515/CRELLE.2011.157}
}
\bib{Fri}{article}{
    author={Friedland, Shmuel},
    title={Positive diagonal scaling of a nonnegative tensor to one with prescribed slice sums},
    date={2011},
    journal={Linear Algebra Appl.},
    volume={434},
    pages={1615--1619}
}
\bib{GRS}{misc}{
    author={G{\"a}rtner, Bernd},
    author={Rasiti, Fatime},
    author={Schnider, Patrick},
    title={Computing enclosing depth},
    date={2024},
    note={Preprint, \href{https://arxiv.org/abs/2402.12371}{arXiv:2402.12371}}
}
\bib{HPZ}{inproceedings}{
    author={Har-Peled, Sariel},
    author={Zhou, Timothy},
    title={Improved approximation algorithms for Tverberg partitions},
    booktitle={29th Annual European Symposium on Algorithms (ESA 2021), LIPIcs, vol.~204, Schloss Dagstuhl},
    date={2021},
    pages={51:1--51:15},
    doi={10.4230/LIPIcs.ESA.2021.51}
}
\bib{HellPP}{article}{
    author={Hell, Stephan},
    title={On the number of Tverberg partitions in the prime power case},
    date={2007},
    journal={European J. Combin.},
    volume={28},
    pages={347--355}
}
\bib{HellBirch}{article}{
    author={Hell, Stephan},
    title={On the number of Birch partitions},
    date={2008},
    journal={Discrete Comput. Geom.},
    volume={40},
    pages={586--594}
}
\bib{Hell}{article}{
    author={Hell, Stephan},
    title={Tverberg's theorem with constraints},
    date={2008},
    journal={J. Combin. Theory Ser. A},
    volume={115},
    pages={1402--1416}
}
\bib{HellColor}{article}{
    author={Hell, Stephan},
    title={On the number of colored Birch and Tverberg partitions},
    date={2014},
    journal={Electron. J. Combin.},
    volume={21},
    pages={P3.23}
}
\bib{Helly}{article}{
    author={Helly, Eduard},
    title={{\"U}ber Mengen konvexer K{\"o}rper mit gemeinschaftlichen Punkten},
    date={1923},
    journal={Jahresber. Deutsch. Math.-Verein.},
    volume={32},
    pages={175--176}
}
\bib{KSV}{article}{
    author={Kam{\v{c}}ev, Nina},
    author={Sudakov, Benny},
    author={Volec, Jan},
    title={Bounded colorings of multipartite graphs and hypergraphs},
    date={2017},
    journal={European J. Combin.},
    volume={66},
    pages={235--249}
}
\bib{KSW}{article}{
    author={Kwan, Matthew},
    author={Safavi, Roodabeh},
    author={Wang, Yiting},
    title={Counting perfect matchings in Dirac hypergraphs},
    date={2026},
    journal={Combinatorica},
    volume={46},
    note={Paper No. 5}
}
\bib{LL}{book}{
    author={Lieb, Elliott H.},
    author={Loss, Michael},
    title={Analysis},
    edition={2},
    series={Graduate Studies in Mathematics},
    volume={14},
    publisher={American Mathematical Society, Providence, RI},
    date={2001}
}
\bib{LS}{misc}{
    author={Lopez, Aleksey},
    author={Sober{\'o}n, Pablo},
    title={Asymptotically sharp bounds for the number of Tverberg partitions},
    date={2026},
    note={\href{https://arxiv.org/abs/2612.22686}{arXiv:2612.22686}}
}
\bib{LuSz}{article}{
    author={Lu, Linyuan},
    author={Sz{\'e}kely, L{\'a}szl{\'o}},
    title={Using Lov{\'a}sz local lemma in the space of random injections},
    date={2007}, journal={Electron. J. Combin.},
    volume={14}, number={1}, pages={R63}
}
\bib{Viol}{article}{
    author={Matou{\v{s}}ek, Ji{\v{r}}{\'\i}},
    title={On geometric optimization with few violated constraints},
    date={1995},
    journal={Discrete Comput. Geom.},
    volume={14},
    pages={365--384}
}
\bib{Mat}{book}{
    author={Matou{\v{s}}ek, Ji{\v{r}}{\'\i}},
    title={Using the Borsuk--Ulam theorem},
    date={2003},
    publisher={Springer, Berlin}
}
\bib{MTW}{article}{
    author={Matou{\v{s}}ek, Ji{\v{r}}{\'\i}},
    author={Tancer, Martin},
    author={Wagner, Uli},
    title={A geometric proof of the colored Tverberg theorem},
    date={2012},
    journal={Discrete Comput. Geom.},
    volume={47},
    pages={245--265}
}
\bib{Mul}{article}{
    author={Mulmuley, Ketan},
    title={On levels in arrangements and Voronoi diagrams},
    date={1991}, journal={Discrete Comput. Geom.},
    volume={6}, pages={307--338},
    doi={10.1007/BF02574692}
}
\bib{Na}{misc}{
    author={Na, Sungsoo},
    title={Sierksma's conjecture for nine points in $\mathbb R^3$},
    date={2026},
    note={Zenodo preprint, version 1.0.0, \href{https://doi.org/10.5281/zenodo.23200113}{doi:10.5281/zenodo.23200113}}
}
\bib{NaPlane}{misc}{
    author={Na, Sungsoo},
    title={Sierksma's conjecture in the plane for at most nine parts},
    date={2026},
    note={Zenodo preprint, version 1.0.0, \href{https://doi.org/10.5281/zenodo.25575147}{doi:10.5281/zenodo.25575147}}
}
\bib{Pach}{article}{
    author={Pach, J{\'a}nos},
    title={A Tverberg-type result on multicolored simplices},
    date={1998},
    journal={Comput. Geom.},
    volume={10},
    pages={71--76}
}
\bib{PS}{incollection}{
    author={Pach, J{\'a}nos},
    author={Szegedy, Mario},
    title={The number of simplices embracing the origin},
    booktitle={Discrete Geometry: In Honor of W. Kuperberg's 60th Birthday (A. Bezdek, ed.), Marcel Dekker, New York},
    date={2003},
    pages={381--386},
    doi={10.1201/9780203911211-28}
}
\bib{Sch}{article}{
    author={Schnider, Patrick},
    title={Enclosing depth and other depth measures},
    date={2023},
    journal={Combinatorica},
    volume={43},
    pages={1007--1029}
}
\bib{SZ}{article}{
    author={Sch{\"o}neborn, Torsten},
    author={Ziegler, G{\"u}nter M.},
    title={The topological Tverberg theorem and winding numbers},
    date={2005},
    journal={J. Combin. Theory Ser. A},
    volume={112},
    pages={82--104}
}
\bib{SAA}{article}{
    author={Shanan, Ibrahim A. A.},
    author={Abd-Elfattah, Ehab F.},
    author={Abd El-Raheem, Abd El-Raheem M.},
    title={A new approach for approximating the $p$-value of a class of bivariate sign tests},
    date={2023}, journal={Sci. Rep.}, volume={13}, pages={19133},
    doi={10.1038/s41598-023-45975-7}
}
\bib{SA}{book}{
    author={Sharir, Micha},
    author={Agarwal, Pankaj K.},
    title={Davenport--Schinzel sequences and their geometric applications},
    date={1995},
    publisher={Cambridge University Press, Cambridge}
}
\bib{Sie}{misc}{
    author={Sierksma, Gerard},
    title={Convexity without linearity; the Dutch cheese problem},
    date={1979},
    note={Mimeographed notes}
}
\bib{Sob}{misc}{
    author={Sober{\'o}n, Pablo},
    title={An elementary proof of Sierksma's conjecture for seven points in the plane},
    date={2026},
    note={\href{https://arxiv.org/abs/2604.18485}{arXiv:2604.18485}}
}
\bib{Tve}{article}{
    author={Tverberg, Helge},
    title={A generalization of Radon's theorem},
    date={1966},
    journal={J. London Math. Soc.},
    volume={41},
    pages={123--128}
}
\bib{VZ}{article}{
    author={Vu{\v{c}}i{\'c}, Aleksandar},
    author={{\v{Z}}ivaljevi{\'c}, Rade T.},
    title={Note on a conjecture of Sierksma},
    date={1993},
    journal={Discrete Comput. Geom.},
    volume={9},
    pages={339--349}
}
\bib{White}{article}{
    author={White, Moshe J.},
    title={On Tverberg partitions},
    date={2017},
    journal={Israel J. Math.},
    volume={219},
    pages={549--553}
}
\end{biblist}
\end{bibdiv}
\end{document}